\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Pb}{\mathbb{P}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\sv}{\mathsf{v}}
\newcommand{\xs}{x^*}
\newcommand{\us}{u^*}
\newcommand{\rt}{\tilde r}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\smin}{s_{\min}}
\newcommand{\Kloc}{K_{\mathrm{loc}}}
\newcommand{\Kpd}{K_{\mathrm{pd}}}
\newcommand{\Gz}{G^\circ}
\allowdisplaybreaks
\title{Convergence and growth\\ in large random Lotka-Volterra communities}
\author{Sebastian Senge\\Independent Researcher}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We consider the Lotka-Volterra dynamics of $S$ species with self-regulation of strength 1 and Gaussian random interactions of variance $K^2/S$ between species, in which the two effects within a pair of species have correlation $\gamma\in(-1,1)$. For $K<\sqrt2/(1+\gamma)$ such a community has, with high probability for large $S$, exactly one equilibrium that no absent species can invade. We study when the dynamics converge to it, and what happens for larger $K$.

For $\gamma\le0$ the value $\sqrt2/(1+\gamma)$ separates two regimes for starts that are chosen independently of the interactions, with abundances between two positive constants. Below it the dynamics converge to the equilibrium with high probability. From this value on, the mean square abundance exceeds every level that is fixed before $S$, within a time that grows like the logarithm of the level. For larger $K$ the bound on this time does not depend on the level. This transition was predicted by calculations in statistical physics.

In detail, for every $\gamma\le0$, bounded growth rates whose mean square is bounded below, and every $K<\sqrt2/(1+\gamma)$, the dynamics converge to the equilibrium from every such start. The probability of failure is exponentially small in $S$, so the statement holds at the same time for exponentially many starts. The time needed to come close to the equilibrium does not depend on $S$. For $\gamma>0$ the same holds under an explicit condition on $K$ and the growth rates. For equal growth rates this condition is an upper bound on $K$. For $\gamma=0.3$ the bound is $0.963$, while $\sqrt2/(1+\gamma)=1.087$ (both rounded down). A weaker explicit condition is also sufficient. For the same kind of starts and growth rates, growth beyond every fixed level is proved for $\gamma\le0$ and all $K\ge\sqrt2/(1+\gamma)$, and for $\gamma>0$ and $K$ above a value $K_+(\gamma)$ with $\sqrt2/(1+\gamma)<K_+(\gamma)<\sqrt2$. The time bound that does not depend on the level holds for $\gamma\le0$, $K>\sqrt2/(1+\gamma)$ and for $\gamma>0$, $K>K_+(\gamma)$, also without a lower bound on the growth rates. The probability of failure is again exponentially small in $S$. We do not decide whether solutions cease to exist in finite time.

For all $\gamma\in(-1,1)$ and $K<\sqrt2/(1+\gamma)$ the equilibrium has a basin of attraction whose size grows in proportion to $S$, in the sense of the usual logarithmic Lyapunov function. The basin persists under all perturbations of the interaction matrix of small operator norm.

For equal growth rates and $\gamma\le0$, with high probability, the dynamics converge from every positive start for $K$ up to a threshold $\Kloc(\gamma)$ and slightly beyond it. The threshold is given by $2(1+\gamma)K^2\alpha=1$, where $\alpha$ is the limiting fraction of surviving species. Before, this was known for $K<1/\sqrt{2(1+\gamma)}$. For $\gamma=0$ the range grows from $0.707$ to $0.790$.

For equal growth rates, every $\gamma\in(-1,1)$ and $\Kloc(\gamma)<K<\sqrt2/(1+\gamma)$, with high probability no weighted logarithmic Lyapunov function decreases near the equilibrium.
\end{abstract}

\section{Introduction}

We study the Lotka-Volterra system
\begin{equation}\label{eq:lv}
 \dot x_i=x_i\bigl(r_i-x_i+K(Gx)_i\bigr),\qquad i=1,\dots,S,
\end{equation}
with growth rates $r_i\ge0$ and a centred Gaussian matrix $G$ with
\begin{equation}\label{eq:G}
 \operatorname{Var}G_{ij}=\tfrac1S,\quad\operatorname{Cov}(G_{ij},G_{ji})=\tfrac\gamma S\ (i\ne j),\quad\operatorname{Var}G_{ii}=\tfrac{1+\gamma}S,
\end{equation}
and all other pairs of entries independent. Models of this kind describe communities with many species whose interactions are not known in detail \cite{bunin,galla,review}. An equilibrium $\xs\ge0$ is \emph{uninvadable} if every absent species would decline when it is introduced in small numbers, that is, if
\begin{equation}\label{eq:fix}
 \xs=(r+KG\xs)_+ .
\end{equation}

For $\gamma\in(-1,1)$ and $K<\sqrt2/(1+\gamma)$ equation \eqref{eq:fix} has exactly one solution, with a probability that tends to 1 exponentially fast \cite{one}. The solution is locally stable, and its coordinates follow a truncated Gaussian law. These statements do not tell where a community goes that starts far from equilibrium. If $K<1/\sqrt{2(1+\gamma)}$, the symmetric part of $I-KG$ is positive definite with high probability, and a classical Lyapunov function shows convergence from every positive start \cite{review,clenet}. Beyond this range calculations with dynamical mean-field theory predict convergence up to $\sqrt2/(1+\gamma)$ \cite{bunin,galla}. This is also the picture in \cite{lsr}, from replica calculations and numerics. In these calculations the mean square abundance diverges as $K\to\sqrt2/(1+\gamma)$, and a phase of unbounded growth is described in \cite{bunin,lsr}. To our knowledge, neither convergence beyond $K<1/\sqrt{2(1+\gamma)}$ nor growth beyond every fixed level has been proved before. The question whether the equilibrium is globally stable is asked in the preprint of \cite{review}, Section 3.1.3.

Local stability and uniqueness together do not imply convergence. The matrix $I-KG$ is far from normal, so small disturbances can grow by a large factor before they decay, and cycles or chaotic motion at a distance from the equilibrium are not excluded. The results below exclude them for three classes of starts. They also show that for $\gamma\le0$ the behaviour from starts that do not depend on $G$ changes at $\sqrt2/(1+\gamma)$: from this value on the mean square abundance exceeds, with high probability, every fixed level at some time.

\paragraph{Notation.} For the solution $\xs$ let $A=\supp\xs$, and for $x\in(0,\infty)^S$ let
\begin{equation}\label{eq:V}
 V(x)=\sum_{i\in A}\Bigl(x_i-\xs_i-\xs_i\log\frac{x_i}{\xs_i}\Bigr)+\sum_{i\notin A}x_i\ \ge0 .
\end{equation}
This is the usual logarithmic Lyapunov function. $V(x)=0$ only for $x=\xs$. The empirical law of the growth rates is $\nu_S=S^{-1}\sum_i\delta_{r_i}$. Except in Theorem \ref{thm:time} and its proof, $\cK$ is a compact set of laws on $[0,\infty)$, for weak convergence with second moments, that does not contain the point mass at 0, and $r$ is deterministic with $\nu_S\in\cK$. Equal rates $r_i=1$ are the case $\cK=\{\delta_1\}$. Norms of matrices are operator norms, and $|\cdot|$ is the Euclidean norm.

\subsection*{A basin of attraction for every correlation}

\begin{theorem}\label{thm:basin}
Let $\gamma\in(-1,1)$ and $0<K<\sqrt2/(1+\gamma)$. There are $\varepsilon_*,r_*,C,c>0$ that depend only on $\gamma,K,\cK$ such that with probability at least $1-Ce^{-cS}$ the following holds for all real matrices $B$ and all $\rt\in\R^S$ with $\|B-KG\|\le\varepsilon_*$ and $|\rt-r|\le\varepsilon_*\sqrt S$ at once. The system
\begin{equation}\label{eq:B}
 \dot x_i=x_i\bigl(\rt_i-x_i+(Bx)_i\bigr)
\end{equation}
has an uninvadable equilibrium $\xs(B,\rt)$ with $|\xs(B,\rt)-\xs|\le C\sqrt S\,(\|B-KG\|+|\rt-r|/\sqrt S)$. Every solution of \eqref{eq:B} with $x(0)\in(0,\infty)^S$ and $V(x(0))\le r_*S$ is global and converges to it, and
\[\int_0^\infty|x(t)-\xs(B,\rt)|^2\dd t\le C\,V(x(0)),\qquad V(x(t))\le C\,V(x(0))\quad(t\ge0).\]
Here $V$ is formed with $\xs(B,\rt)$ in place of $\xs$. The start may depend on $G$ and $B$.
\end{theorem}

For $B=KG$, $\rt=r$ this is a basin of attraction of the equilibrium of \eqref{eq:lv}. A state in which each species has an abundance of order 1 has $V$ of order $S$, so $r_*S$ is the natural scale. The constant $r_*$ is not explicit, and it is very small. The function $V$ itself need not decrease along the solution, see Theorem \ref{thm:end}.

\subsection*{Starts that do not depend on the interactions}

For $K<\sqrt2/(1+\gamma)$ and a law $\nu$ of growth rates let $\alpha_*(\nu)=\E\Phi(\rho u_*(\nu))$, where $\rho$ has law $\nu$, $\Phi$ is the standard normal distribution function and $u_*(\nu)$ is from \cite[Lemma 15]{one}. By \cite[Theorem 3]{one} the fraction of species that survive in the equilibrium is close to $\alpha_*(\nu_S)$ with high probability. Let $z_*(\nu)$ be the number from (18) of \cite{one}; it satisfies $z_*^2-z_*+\gamma K^2\alpha_*=0$, and $z_*\ge1$ for $\gamma\le0$. Put $\delta(z)=\frac{1-z}{2(1+z)}$ for $0<z\le1$ and $\delta(z)=0$ for $z\ge1$.

\begin{theorem}\label{thm:typical}
Let $\gamma\in(-1,1)$, $0<K<\sqrt2/(1+\gamma)$, $0<a\le b$ and $R_0,m_0>0$, and suppose that
\begin{equation}\label{eq:H}
 (1+\gamma)^2K^2\bigl(\alpha_*(\nu)+\delta(z_*(\nu))\bigr)<1\qquad\text{for all laws $\nu$ on $[0,R_0]$ with }\textstyle\int\rho^2\dd\nu\ge m_0 .
\end{equation}
There are $\varepsilon_0,C,c>0$ that depend only on $\gamma,K,a,b,R_0,m_0$ such that for all $r\in[0,R_0]^S$ with $|r|^2\ge m_0S$ and all $x(0)\in[a,b]^S$, both deterministic, with probability at least $1-Ce^{-cS}$ the following holds for all $B,\rt$ and $X(0)\in(0,\infty)^S$ with
\begin{equation}\label{eq:data}
 \|B-KG\|\le\varepsilon_0,\quad|\rt-r|\le\varepsilon_0\sqrt S,\quad|X(0)-x(0)|+|\log X(0)-\log x(0)|\le\varepsilon_0\sqrt S
\end{equation}
at once. The solution $X$ of \eqref{eq:B} with start $X(0)$ is global and converges to $\xs(B,\rt)$, and for all $t\ge0$
\begin{equation}\label{eq:rate}
 V(X(t))+\int_t^\infty|X(s)-\xs(B,\rt)|^2\dd s\le\frac{C\,S}{\log(2+t)} .
\end{equation}
For $\gamma\in(-1,0]$ the condition \eqref{eq:H} holds for every $K<\sqrt2/(1+\gamma)$.
\end{theorem}

Here $\log$ acts on each coordinate, and $V$ is formed with $\xs(B,\rt)$. For $B=KG$, $\rt=r$, $X(0)=x(0)$ this is convergence for the system \eqref{eq:lv}. By \eqref{eq:rate} $V(X(t))\le\varepsilon S$ for all $t\ge e^{C/\varepsilon}$, a time that does not depend on $S$. We do not claim that the rate $1/\log t$ is optimal.

So for $\gamma\le0$ convergence from starts that do not depend on $G$ holds in the whole range in which the equilibrium is known to be unique. For $\gamma>0$ the proof uses \eqref{eq:H} only on a compact class of laws that contains $\nu_S$. As $\alpha_*$ and $z_*$ are continuous, it is enough that the left side of \eqref{eq:H} is at most $1-\varsigma$ at $\nu=\nu_S$ with a fixed $\varsigma>0$, and the constants then depend on $\varsigma$ too. For equal rates take $R_0=m_0=1$. Then $\delta_1$ is the only law in \eqref{eq:H}. The left side increases in $K$: $K^2\alpha_*$ does so by Lemma \ref{lem:Kloc}, $z_*$ is the larger root of its equation by \cite[Lemma 16]{one}, so for $\gamma>0$ it decreases in $K^2\alpha_*$, and $\delta$ is nonincreasing in $z$. As $K\to\sqrt2/(1+\gamma)$ we have $K^2\alpha_*\to(1+\gamma)^{-2}$. For $\gamma>0$ then $z_*\to1/(1+\gamma)$, and the left side tends to $2(1+\gamma)/(2+\gamma)>1$. Let $K_{\mathrm{typ}}(\gamma)$ be the value of $K$ at which it equals 1 if $\gamma>0$, and $K_{\mathrm{typ}}(\gamma)=\sqrt2/(1+\gamma)$ if $\gamma\le0$. So for equal rates \eqref{eq:H} is the condition $K<K_{\mathrm{typ}}(\gamma)$, see Table \ref{tab:K}.

\begin{corollary}\label{cor:typical}
In the setting of Theorem \ref{thm:typical}, for a set of at most $e^{cS/2}$ starts in $[a,b]^S$ that is fixed independently of $G$, with probability at least $1-Ce^{-cS/2}$ the conclusion holds for all of them at once.
\end{corollary}

Hence different histories of the same community, for example many fixed vectors of initial abundances, lead to the same final state.

\paragraph{A larger range for $\gamma>0$.} For a law $\nu$ of growth rates let $\rho$ have law $\nu$, let $\mathsf n,\mathsf n'$ be standard normal and $\rho,\mathsf n,\mathsf n'$ independent. Put $v_*=u_*(\nu)^{-2}$, $\mathsf Y=\rho+\sqrt{v_*}\,\mathsf n$, $\mathsf x=\mathsf Y_+/z_*(\nu)$, $\mathsf w=\mathsf Y_-$ and $m_{\mathsf x}=(\E\mathsf x^2)^{1/2}$. For $\ell>0$, $\tau\in[-1,1]$ let $\mathsf h=(1+\gamma)K\ell\,(\tau\mathsf n+\sqrt{1-\tau^2}\,\mathsf n')$, and for $\lambda>0$, $\mu\in\R$ let
\begin{equation}\label{eq:frakD}
\begin{gathered}
 \mathfrak D_{\lambda,\mu}(\nu,\ell,\tau)=-1+\frac\lambda2-\frac{\mu\tau m_{\mathsf x}}\ell+\frac1{\ell^2}\,\E\,\Psi_{\lambda,\mu}(\mathsf x,\mathsf w,\mathsf h),\\
 \Psi_{\lambda,\mu}(x,w,h)=\sup_{p\ge0}\Bigl[(p-x)(h-w+\mu x)-\frac\lambda2(p-x)^2\Bigr].
\end{gathered}
\end{equation}
The supremum is attained at $p=(x+(h-w+\mu x)/\lambda)_+$, so $\mathfrak D$ is an explicit Gaussian integral.

\begin{theorem}\label{thm:larger}
Theorem \ref{thm:typical} and Corollary \ref{cor:typical} hold with \eqref{eq:H} replaced by the following condition: for all laws $\nu$ on $[0,R_0]$ with $\int\rho^2\dd\nu\ge m_0$, all $\ell>0$ and all $\tau\in[-1,1]$ with $m_{\mathsf x}+\tau\ell\ge0$,
\begin{equation}\label{eq:S}
 \mathfrak D_{\lambda,\mu}(\nu,\ell,\tau)<0\qquad\text{for some }\lambda>0,\ \mu\in\R .
\end{equation}
The condition \eqref{eq:H} implies \eqref{eq:S}.
\end{theorem}

Table \ref{tab:S} compares the two conditions for equal rates. The values for \eqref{eq:S} come from a floating point evaluation on a grid of $(\ell,\tau)$ and are not proved. For $K<K_{\mathrm{typ}}$ the condition \eqref{eq:S} follows from \eqref{eq:H}. For larger $K$ it was evaluated only at the value given and at those of its multiples by $0.98$, $0.95$ and $0.92$ that exceed $K_{\mathrm{typ}}$. We do not prove that \eqref{eq:S} is monotone in $K$.

\begin{table}[ht]
\centering
\begin{tabular}{rcccc}
\toprule
$\gamma$ & \eqref{eq:H}: $K_{\mathrm{typ}}$ & \eqref{eq:S}, numerical & $\sqrt2/(1+\gamma)$ & $K_+$\\
\midrule
0.1 & 1.227 & 1.273 & 1.285 & 1.293\\
0.3 & 0.963 & 1.035 & 1.087 & 1.152\\
0.5 & 0.786 & 0.858 & 0.942 & 1.117\\
0.7 & 0.659 & 0.726 & 0.831 & 1.111\\
0.9 & 0.565 & 0.626 & 0.744 & 1.109\\
\bottomrule
\end{tabular}
\caption{The conditions \eqref{eq:H} and \eqref{eq:S} for $\gamma>0$ and equal growth rates: the end $K_{\mathrm{typ}}$ of the range of \eqref{eq:H}, the largest $K$ at which \eqref{eq:S} was found to hold in a floating point evaluation (not proved), the end of the range with a unique equilibrium, and the value $K_+$ of Theorem \ref{thm:growth}, above which typical solutions exceed every fixed level. All values are floating point values, those for $K_+$ rounded up and the others rounded down.}
\label{tab:S}
\end{table}

\subsection*{At and above the limit}

For $\gamma\in(-1,0]$ put $K_+(\gamma)=\sqrt2/(1+\gamma)$. For $\gamma\in(0,1)$ let $\mathsf n,\mathsf n'$ be independent standard normal variables, and let $\mathfrak F(\gamma)$ be the set of all $K\in(0,\sqrt2]$ for which there is a random variable $\mathsf p$ on the same probability space with
\begin{equation}\label{eq:F}
\begin{gathered}
 \mathsf p\ge K\mathsf n_+,\qquad\E\mathsf p^2\le1,\qquad\frac{\mathsf s}{\sqrt2}\ge K\Bigl(\frac12+\gamma\,(\E\mathsf p\,\mathsf g')_+\Bigr),\\
 \text{where }\ \mathsf s=\sqrt2\,\E\mathsf p\,\mathsf n_+,\qquad\mathsf g'=\frac{\mathsf s\,\mathsf n+\sqrt{1-\mathsf s^2}\,\mathsf n'}{\sqrt2} .
\end{gathered}
\end{equation}
Here $\mathsf s\in[0,1]$, since $\E\mathsf p^2\le1$ and $\E\mathsf n_+^2=\frac12$. By Lemma \ref{lem:Kplus} $\mathfrak F(\gamma)$ has a largest element, which we call $K_+(\gamma)$, and $\sqrt2/(1+\gamma)<K_+(\gamma)<\sqrt2$.

\begin{theorem}\label{thm:growth}
Let $0<a\le b$, $R_0,m_0>0$, and let $\gamma\in(-1,0]$ and $K\ge\sqrt2/(1+\gamma)$, or $\gamma\in(0,1)$ and $K>K_+(\gamma)$. There is $C_1>0$ that depends only on $\gamma,K,a,b,R_0,m_0$ such that the following holds for each $\Lambda\ge1$. For all $r\in[0,R_0]^S$ with $|r|^2\ge m_0S$ and all $x(0)\in[a,b]^S$, both deterministic, with probability at least $1-Ce^{-cS}$ the solution of \eqref{eq:lv} satisfies
\begin{equation}\label{eq:growth}
 \frac1S\sum_ix_i(t)^2>\Lambda\qquad\text{at some time }t\le C_1(1+\log\Lambda)
\end{equation}
before the end of its interval of existence. Here $C,c>0$ depend on $\Lambda$ and on $\gamma,K,a,b,R_0,m_0$.
\end{theorem}

So for $\gamma\le0$ Theorems \ref{thm:typical} and \ref{thm:growth} together cover all $K>0$. With high probability the solution from a start that does not depend on $G$ converges to the equilibrium for $K<\sqrt2/(1+\gamma)$, and for $K\ge\sqrt2/(1+\gamma)$ it leaves the ball $|x|^2\le\Lambda S$, for each fixed $\Lambda$. For $\gamma>0$ the range $\sqrt2/(1+\gamma)\le K\le K_+(\gamma)$ is not covered, see Table \ref{tab:S}.

For $K>K_+(\gamma)$ the bound on the time does not depend on the level, and the growth rates may be 0.

\begin{theorem}\label{thm:time}
Let $\gamma\in(-1,1)$, $K>K_+(\gamma)$, $0<a\le b$ and $R_0>0$. There is a time $T_0<\infty$ that depends only on $\gamma,K,a$ such that the following holds for each $\Lambda\ge1$. For all deterministic $r\in[0,R_0]^S$ and $x(0)\in[a,b]^S$, with probability at least $1-Ce^{-cS}$ the solution of \eqref{eq:lv} satisfies $|x(t)|^2>\Lambda S$ at some time $t<T_0$ before the end of its interval of existence. Here $C,c>0$ depend on $\Lambda$ and on $\gamma,K,a,b,R_0$.
\end{theorem}

The level $\Lambda$ is fixed before $S\to\infty$. The theorems do not say that solutions cease to exist in finite time, that $|x|^2$ stays large, or that a community with a fixed number of species is unbounded.

\subsection*{Every positive start}

Let $r_i=1$. Let $g$ be a standard normal variable with distribution function $\Phi$ and density $\varphi$, and let $u=u(\gamma,K)>0$ be the solution of
\begin{equation}\label{eq:u}
 \frac{\sqrt{F(u)}}{F(u)+\gamma\Phi(u)}=K,\qquad F(u)=\E(g+u)_+^2 .
\end{equation}
By \cite[Theorem 3]{one} the fraction of species that survive in the equilibrium is close to $\alpha=\Phi(u)$ with high probability. There is exactly one $\Kloc=\Kloc(\gamma)\in(0,\sqrt2/(1+\gamma))$ with
\begin{equation}\label{eq:Kloc}
 2(1+\gamma)K^2\alpha=1\qquad\text{at }K=\Kloc,
\end{equation}
and $\Kpd:=1/\sqrt{2(1+\gamma)}<\Kloc$ (Lemma \ref{lem:Kloc}). Since $2(1+\gamma)K^2=1$ at $\Kpd$, the condition \eqref{eq:Kloc} is the condition for the symmetric part of the interaction block of the survivors, instead of that of all species. Table \ref{tab:K} and Figure \ref{fig:K} give numerical values.

\begin{theorem}\label{thm:every}
Let $r_i=1$. There is an open set $\cU\subset\{(\gamma,K):|\gamma|<1,\ 0<K<\sqrt2/(1+\gamma)\}$ that contains all $(\gamma,K)$ with $\gamma\in(-1,0]$ and $0<K\le\Kloc(\gamma)$, such that for $(\gamma,K)\in\cU$, with probability at least $1-Ce^{-cS}$, all solutions of \eqref{eq:lv} with $x(0)\in(0,\infty)^S$ are global and converge to $\xs$. Here $C,c>0$ depend on $\gamma,K$. For $\gamma\le0$ and $K<\Kloc(\gamma)$ the function $V$ decreases along all of them.
\end{theorem}

So for each $\gamma\in(-1,0]$ convergence from every positive start extends to some value above $\Kloc(\gamma)$, which our proof does not make explicit. In this last part $V$ cannot serve as a Lyapunov function in the usual sense.

\begin{theorem}\label{thm:end}
Let $r_i=1$, $\gamma\in(-1,1)$ and $\Kloc(\gamma)<K<\sqrt2/(1+\gamma)$. With probability at least $1-Ce^{-cS}$ there are no weights $d\in(0,\infty)^S$, even depending on $G$, for which
\[V_d(x)=\sum_{i\in A}d_i\Bigl(x_i-\xs_i-\xs_i\log\frac{x_i}{\xs_i}\Bigr)+\sum_{i\notin A}d_ix_i\]
is nonincreasing along \eqref{eq:lv} in the intersection of $(0,\infty)^S$ with some neighbourhood of $\xs$. Here $C,c>0$ depend on $\gamma,K$.
\end{theorem}

\begin{table}[t]
\centering
\begin{tabular}{rrrrr}
\toprule
$\gamma$ & $\Kpd$ & $\Kloc$ & $K_{\mathrm{typ}}$ & $\sqrt2/(1+\gamma)$\\
\midrule
$-0.9$ & 2.2361 & 2.7290 & 14.14 & 14.14\\
$-0.5$ & 1.0000 & 1.1355 & 2.8284 & 2.8284\\
$0$ & 0.7071 & 0.7908 & 1.4142 & 1.4142\\
$0.5$ & 0.5774 & 0.6556 & 0.7861 & 0.9428\\
$0.9$ & 0.5130 & 0.6261 & 0.5651 & 0.7443\\
\bottomrule
\end{tabular}
\caption{The end of the positive definite range, the threshold \eqref{eq:Kloc}, the end $K_{\mathrm{typ}}$ of the range of Theorem \ref{thm:typical}, and the end of the range with a unique equilibrium. Equal growth rates, floating point values, rounded to the nearest value. For $\gamma$ near 1 we have $K_{\mathrm{typ}}<\Kloc$; Theorem \ref{thm:every} gives convergence up to $\Kloc$ for $\gamma\le0$ only.}
\label{tab:K}
\end{table}

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[width=10.5cm,height=6.4cm,xmin=-0.9,xmax=1,ymin=0,ymax=5.2,axis lines=left,font=\small,
 xlabel={correlation $\gamma$},ylabel={interaction strength $K$},
 legend style={draw=none,font=\small,at={(0.98,0.97)},anchor=north east},legend cell align=left]
\addplot[very thick,color={rgb,255:red,0;green,114;blue,178},domain=-0.9:1,samples=150,restrict y to domain=0:5.6] {sqrt(2)/(1+x)};
\addlegendentry{$\sqrt2/(1+\gamma)$: unique equilibrium, basin}
\addplot[very thick,densely dotted,color={rgb,255:red,0;green,158;blue,115}] table[x=g,y=K,row sep=\\] {g K \\ -0.9000 2.72895 \\ -0.8679 2.34322 \\ -0.8358 2.08000 \\ -0.8036 1.88626 \\ -0.7715 1.73629 \\ -0.7394 1.61595 \\ -0.7073 1.51675 \\ -0.6752 1.43324 \\ -0.6431 1.36174 \\ -0.6109 1.29967 \\ -0.5788 1.24517 \\ -0.5467 1.19685 \\ -0.5146 1.15365 \\ -0.4825 1.11474 \\ -0.4503 1.07947 \\ -0.4182 1.04734 \\ -0.3861 1.01791 \\ -0.3540 0.99083 \\ -0.3219 0.96583 \\ -0.2897 0.94267 \\ -0.2576 0.92113 \\ -0.2255 0.90105 \\ -0.1934 0.88227 \\ -0.1613 0.86468 \\ -0.1292 0.84816 \\ -0.0970 0.83262 \\ -0.0649 0.81797 \\ -0.0328 0.80415 \\ -0.0007 0.79107 \\ 0.0314 0.77870 \\ 0.0636 0.76697 \\ 0.0957 0.75585 \\ 0.1278 0.74529 \\ 0.1599 0.73527 \\ 0.1920 0.72573 \\ 0.2242 0.71668 \\ 0.2563 0.70806 \\ 0.2884 0.69988 \\ 0.3205 0.69210 \\ 0.3526 0.68471 \\ 0.3847 0.67771 \\ 0.4169 0.67107 \\ 0.4490 0.66480 \\ 0.4811 0.65889 \\ 0.5132 0.65334 \\ 0.5453 0.64815 \\ 0.5775 0.64333 \\ 0.6096 0.63890 \\ 0.6417 0.63487 \\ 0.6738 0.63127 \\ 0.7059 0.62815 \\ 0.7381 0.62557 \\ 0.7702 0.62361 \\ 0.8023 0.62240 \\ 0.8344 0.62213 \\ 0.8665 0.62311 \\ 0.8986 0.62589 \\ 0.9308 0.63158 \\ 0.9629 0.64306 \\ 0.9950 0.67678 \\};
\addlegendentry{$\Kloc$: every start for $\gamma\le0$}
\addplot[very thick,dashed,color={rgb,255:red,213;green,94;blue,0},domain=-0.9:1,samples=100] {1/sqrt(2*(1+x))};
\addlegendentry{$\Kpd$: every start, known before}
\end{axis}
\end{tikzpicture}
\caption{Below the solid curve the equilibrium is unique and has a basin of attraction of size of order $S$ (Theorem \ref{thm:basin}). For equal growth rates and $\gamma\le0$ all positive starts converge below the dotted curve and slightly above it (Theorem \ref{thm:every}). For equal growth rates, between the dotted and the solid curve no weighted logarithmic Lyapunov function decreases near the equilibrium (Theorem \ref{thm:end}). For $\gamma\le0$ typical solutions converge below the solid curve (Theorem \ref{thm:typical}), and on it and above it they exceed every fixed level (Theorem \ref{thm:growth}).}
\label{fig:K}
\end{figure}

\subsection*{Related work}
The law of the abundances at equilibrium was proved with approximate message passing in the positive definite range \cite{sym,elliptic}. The dynamical mean-field equations describe the limit $S\to\infty$ on finite intervals of time. Proofs of such limits are known for related models of random neural networks; recent results and a survey are given in \cite{touboul}. A limit on finite intervals does not decide convergence as $t\to\infty$ for finite $S$, since the two limits need not commute. Theorem \ref{thm:basin} provides the missing step for the starts treated here: once the solution has entered the basin at a time that does not depend on $S$, it stays close to the equilibrium for ever.

\subsection*{Ideas of the proofs}
\emph{Basin.} Near the equilibrium most species follow a linear equation. The exceptions are species with a very small or very large equilibrium abundance, or with an atypical start. They form a set $J$ of at most $\eta S$ species, with a small constant $\eta$. After a Fourier transform in time the other species can be eliminated, and $J$ feels itself through the matrix
\[\cS(\lambda)=KG_{JJ}+KG_{JN}(I+\lambda\diag(\xs_N)^{-1}-KG_{NN})^{-1}KG_{NJ},\]
where $N$ is the set of remaining survivors. We show that $\re\langle v,\cS(\lambda)v\rangle\le\frac{11}{16}|v|^2$ for all $\lambda$ with $\re\lambda\ge0$ and all small sets $J$ at once (Theorem \ref{thm:passive}). The species in $J$ then lose more through self-regulation than they gain through feedback, for any size of their deviation.

\emph{Typical starts.} We follow $G$ along the directions that the dynamics explore. In these directions it acts like $\mathsf L+\gamma\mathsf L\T$, where $\mathsf L$ is essentially triangular and has fresh Gaussian columns. For $\gamma\ne0$ the vector $Gx$ contains a memory of the past of the solution, but for $y=x-\xs$ the number $y\cdot Gy$ is simply $1+\gamma$ times a Gaussian term. A pointwise inequality then bounds $\dot V$ by $-\frac12(1-(1+\gamma)^2K^2\alpha)|y|^2$ for $\gamma\le0$, up to errors that are exponentially unlikely to be large, where $\alpha$ is the fraction of survivors. For $\gamma>0$ the number $\alpha$ is replaced by $\alpha+\delta(z_*)$. For $\gamma\le0$ the factor is positive in the whole range $K<\sqrt2/(1+\gamma)$. This brings the solution into the basin of Theorem \ref{thm:basin} at a time that does not depend on $S$. In addition the tails of $(Gx)_i$ have to be bounded. We bound the response of the community to one species by removing it: its deviations are damped at a rate equal to its abundance, and the feedback on them carries the same factor.

\emph{At and above the limit.} Suppose that the solution stays below a fixed level up to a large time $T$. Integration of the logarithms shows that its time mean $\xi\ge0$ satisfies $\xi\ge r+KG\xi$ up to a small error. We test this inequality with the positive part of the Gaussian component of $G\xi$. The rest of $G\xi$ is a memory term, which vanishes for $\gamma=0$. For $\gamma\le0$ it can be bounded without loss, and for $K\ge\sqrt2/(1+\gamma)$ the positive growth rates then give a contradiction. For $\gamma>0$ we use that the memory term is nonnegative, which leads to $K_+(\gamma)$. For $K>K_+(\gamma)$ the same test, applied to the integral of the solution instead of its time mean, shows that the mean logarithm of the abundances grows at least linearly with the integral. This is a differential inequality whose solutions become infinite in finite time, and it gives Theorem \ref{thm:time}.

\emph{Every start.} For equal rates $\dot V=-Q(x-\xs)$ with $Q(y)=|y|^2-K\,y\cdot Gy+w\cdot y$, where $w_i\ge0$ is the rate of decline of the absent species $i$. Only $y\ge-\xs$ matters. We condition $G$ on the equilibrium and bound the minimum of $Q$ over this set by a Gaussian comparison. The result is an explicit function of two variables, whose positivity we prove for $\gamma\le0$ up to $\Kloc$. At $\Kloc$ positivity is lost only at $y=0$. Slightly beyond it $V$ can grow only near the equilibrium, and there Theorem \ref{thm:basin} and its proof control the total gain.

\section{Preliminaries}\label{sec:pre}

\paragraph{Conventions.} $\gamma\in(-1,1)$, $0<K<\sqrt2/(1+\gamma)$ and $\cK$ are fixed, except in Section \ref{sec:growth}, where $K>0$ is arbitrary unless stated otherwise. $C,c>0$ depend only on them and may change from line to line. An event is \emph{exponentially likely} (e.l.) if its complement has probability at most $Ce^{-cS}$. A matrix is \emph{elliptic} of size $k\le S$ if it has the covariances \eqref{eq:G}, with variance scale $1/S$. For such a matrix $\|G\|\le5$ is e.l. We put $\us=r+KG\xs$, so $\xs=(\us)_+$, and $w=(\us)_-\ge0$. Almost surely $w_i>0$ for $i\notin A$. For a system \eqref{eq:B} with an uninvadable equilibrium $\xs$ these quantities are formed with $B,\rt$. With $y=x-\xs$ and $f=By$, a solution satisfies
\begin{equation}\label{eq:log}
 \dot x_i/x_i=-w_i-y_i+f_i .
\end{equation}
Let $V_i$ be the $i$-th term of $V$. Then
\begin{equation}\label{eq:Vi}
 \dot V_i=y_i(-y_i+f_i)-w_iy_i\le-y_i^2+y_if_i ,
\end{equation}
because $w_iy_i=w_ix_i\ge0$ for $i\notin A$ and $w_i=0$ for $i\in A$.

\paragraph{Results used from \cite{one}.} The numbers refer to that paper. By Theorem 1 the solution of \eqref{eq:fix} is unique, e.l. For $\nu\in\cK$ let $\rho$ have law $\nu$ and be independent of $g$, and let $u_*,\sigma_*>0$ be the cavity parameters, so that $X=\sigma_*(g+\rho u_*)_+$ is the limit law of the abundances. By Theorem 3 the empirical law of $(r_i,\xs_i)$ is $\varepsilon$-close in the Wasserstein distance $W_2$ to the law of $(\rho,X)$, e.l.\ for each $\varepsilon$. For $x\ge0$ with support $A$ put $k=|A|$, $u=\sqrt S/(K|x|)$, $a=x\cdot r/|x|^2$, $m=|r_A|^2/S$ and $\tau^2=|r_A|^2/|x|^2-a^2$. By Lemma \ref{lem:local1} below the expected number of solutions with atypical parameters is exponentially small.

\begin{lemma}[{\cite[Lemma 19]{one}, with a constant $\tau_{\min}$}]\label{lem:local1}
For $\varrho>0$ the expected number of solutions of \eqref{eq:fix} for which $(k/S,u,a,m)$ has distance at least $\varrho$ from its cavity value at $\nu_S$, or $\tau$ is smaller than a constant $\tau_{\min}>0$, is at most $C_\varrho e^{-c_\varrho S}$. For each $\eta>0$ there is $\varrho>0$ such that the expected number of all other solutions is at most $C_\eta e^{\eta S}$.
\end{lemma}

The cavity value at $\nu$ is $(\alpha_*,u_*,a_*,m_*)(\nu)$ from (18) of \cite{one}. There the bound on $\tau$ is exponentially small in $S$, and a constant bound follows: we have $\tau^2=K^2mu^2-a^2$, and at the cavity point this is $\E[\rho^2;X>0]/\E X^2-(\E[\rho X]/\E X^2)^2$. It is positive by the Cauchy-Schwarz inequality, because $X$ is not a multiple of $\rho$ on $\{X>0\}$. By continuity and compactness of $\cK$ there are $\tau_{\min},\varrho_0>0$ such that $\tau>\tau_{\min}$ whenever $(k/S,u,a,m)$ has distance less than $\varrho_0$ from its cavity value.

\paragraph{The matrix seen from the equilibrium.} Let $x\in[0,\infty)^S$ with support $A$, $k\ge2$, and $w\in[0,\infty)^S$ with $w=0$ on $A$ and $w>0$ off $A$. Let $\Pb_{x,w}$ be the law of $G$ given $KGx=x-r-w$. Put
\[e=x/|x|,\qquad P=I-ee\T,\qquad\bar c=(x-r-w)/|x| .\]

\begin{lemma}\label{lem:cond}
Under $\Pb_{x,w}$ there are an elliptic matrix $\Gz$ of size $S$ and an independent standard Gaussian vector $\zeta\in\R^S$ with
\begin{equation}\label{eq:rep}
 KG=\bar ce\T+e\,d\T+KP\Gz P,\qquad d=\gamma P\bar c+K\sqrt{1-\gamma^2}\,S^{-1/2}P\zeta .
\end{equation}
Consequently
\begin{equation}\label{eq:rank2}
 KG=K\Gz+e f_1\T+f_2e\T,\quad f_1=d-K(\Gz)\T e+K(e\cdot\Gz e)e,\quad f_2=\bar c-K\Gz e .
\end{equation}
\end{lemma}

\begin{proof}
For vectors $b,b'$ and $p,p',p''\perp e$ and further vectors $v,v'$, the covariances of an elliptic matrix are
\[\E(b\cdot Gv)(b'\cdot Gv')=S^{-1}\bigl[(v\cdot v')(b\cdot b')+\gamma(b\cdot v')(v\cdot b')\bigr].\]
So $\operatorname{Cov}(b\cdot Ge,e\cdot Gp)=\gamma(b\cdot p)/S$, and $p'\cdot Gp''$ is uncorrelated with $b\cdot Ge$ and $e\cdot Gp$. Given $Ge$, the variable $e\cdot Gp$ is Gaussian with mean $\gamma p\cdot Ge$ and covariances $(1-\gamma^2)(p\cdot p')/S$, and $PGP$ keeps its law. As $KGe=\bar c$, this is \eqref{eq:rep}. The second formula follows from $P\Gz P=\Gz-ee\T\Gz-\Gz ee\T+(e\cdot\Gz e)ee\T$.
\end{proof}

A pair $(x,w)$ is \emph{good}, with parameters $\varrho,\varepsilon',\eta',a_1,h\in(0,1)$, if
\begin{enumerate}
\item[(N1)] $(k/S,u,a,m)$ has distance less than $\varrho$ from its cavity value at $\nu_S$, $\tau>\tau_{\min}$, and $|x|^2+|w|^2+|r|^2\le CS$, $|x|^2\ge cS$;
\item[(N2)] $\sum_{i\in J}(x_i^2+r_i^2+w_i^2)\le\varepsilon'^2|x|^2$ for all $J$ with $|J|\le\eta'S$;
\item[(N3)] $x_i\le a_1$ or $x_i\ge1/a_1$ for at most $hS/2$ indices $i\in A$, and $w_i\le a_1$ for at most $hS/2$ indices $i\notin A$.
\end{enumerate}

\begin{lemma}\label{lem:transfer}
\begin{enumerate}
\item[(a)] For all $\varrho,\varepsilon',h$ there are $\eta',a_1$ such that $(\xs,w)$ is good, e.l.
\item[(b)] For all $C_1,c_1>0$ there is $\varrho>0$, independent of the other parameters, such that the following holds. If a Borel set $\mathsf B$ of triples satisfies $\Pb_{x,w}((G,x,w)\in\mathsf B)\le C_1e^{-c_1S}$ for all good $(x,w)$, then $\Pb((G,\xs,w)\in\mathsf B)\le Ce^{-cS}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix $A$ with $|A|=k\ge2$, and let $M_A=I-KG_{AA}$. A solution with support $A$ is $x_A=M_A^{-1}r_A>0$ with $v_i=r_i+K(Gx)_i\le0$ off $A$. As in the proofs of \cite[Lemma 5 and Theorem 4]{one}, for measurable $\mathcal F\ge0$, with the sum over solutions $x$,
\begin{equation}\label{eq:KR}
 \E\sum_{\supp x=A}\mathcal F(G,x,w)=\int_{x>0}p_{M_Ax}(r_A)\,\E_v\Bigl[1\{v\le0\}\,\E\bigl[\mathcal F\,|\det M_A|\,\big|\,M_Ax=r_A,v\bigr]\Bigr]\dd x ,
\end{equation}
where $p_{M_Ax}$ is the density of $M_Ax$, the $v_i$, $i\notin A$, are independent $N(r_i,\sigma^2)$ with $\sigma=K|x|/\sqrt S$ and independent of $G_{AA}$, and $w=-v$. Given $M_Ax=r_A$ and $v$, $G$ has the law $\Pb_{x,w}$.

(a) The parts of (N1) and (N2) that concern $x$ and $r$ hold e.l.\ by \cite[Theorem 3]{one}: the empirical law of $(r_i,\xs_i)$ is close in $W_2$ to the cavity law, and the set of cavity laws, $\nu\in\cK$, is compact in $W_2$, so its second moments are uniformly integrable. The Gaussian $g+\rho u_*$ has a bounded density, so $\Pb(0<X\le2a_1)\le Ca_1$. Together with the convergence of $k/S$ this gives the part of (N3) for $x$.

Given $x$ and $v\le0$, the $w_i$ are independent with density proportional to $\exp(-(w+r_i)^2/(2\sigma^2))$ on $w>0$. This density is at most $(1+r_i/\sigma)/\sigma$, so $\sum_i\Pb(w_i\le a_1)\le Ca_1S$, and Hoeffding's inequality gives (N3) for $w$ with conditional probability at least $1-e^{-ch^2S}$. By the monotone likelihood ratio $w_i$ is stochastically dominated by $\sigma|g|$. So for fixed small $\theta$ and $\varepsilon''>0$ there is $R$ with $\Pb(\sum w_i^21\{w_i>R\}>\varepsilon''S)\le e^{-\theta\varepsilon''S/2}$, and $\sum_{i\in J}w_i^2\le R^2|J|+\sum w_i^21\{w_i>R\}$. This gives (N2) and the bound on $|w|$. These conditional failure probabilities are at most $e^{-c''S}$. By \eqref{eq:KR} and Lemma \ref{lem:local1} with $\eta=c''/2$, the expected number of solutions for which they occur is at most $Ce^{-cS}$.

(b) For good $(x,w)$ and small $\varrho$ the parameters $(k,a,\tau)$ lie in the set $\mathcal D$ of \cite[Section 9]{one}. The matrix $G_{AA}$ is independent of $v$. As in the proof of (26) there, by the Cauchy-Schwarz inequality and a regularized determinant,
\[\E\bigl[1_{\mathsf B}|\det M_A|\,\big|\,M_Ax=r_A,v\bigr]\le Ce^{-c_1S/4}\,\E\bigl[|\det M_A|\,\big|\,M_Ax=r_A\bigr].\]
By \eqref{eq:KR} the expected number of solutions with good $(x,w)$ and $(G,x,w)\in\mathsf B$ is at most $Ce^{-c_1S/4}$ times the expected number of solutions that satisfy (N1). By Lemma \ref{lem:local1} with $\eta=c_1/8$ the latter is at most $Ce^{c_1S/8}$ if $\varrho$ is small. With (a) the claim follows.
\end{proof}

\section{Small sets of species are passive}\label{sec:passive}

\begin{theorem}\label{thm:passive}
There are $\eta_3,c_0>0$ such that the following is e.l.\ for the solution $\xs$ of \eqref{eq:fix} with support $A$. For all $J\subset[S]$ with $|J|\le\eta_3S$, $N=A\setminus J$, and all $\lambda$ with $\re\lambda\ge0$, let $D_\lambda=\diag(1+\lambda/\xs_i)_{i\in N}$ and
\[\cS(\lambda)=KG_{JJ}+KG_{JN}(D_\lambda-KG_{NN})^{-1}KG_{NJ}.\]
Then $\smin(D_\lambda-KG_{NN})\ge c_0$ and $\re\langle v,\cS(\lambda)v\rangle\le\frac{11}{16}|v|^2$ for all $v\in\C^J$.
\end{theorem}

Let $(x,w)$ be good, $J\subset[S]$, $N=A\setminus J$, $n=|N|$, $\re\lambda\ge0$ and $D=D_\lambda=\diag(1+\lambda/x_i)_{i\in N}$. Throughout, $\varrho$ is so small that $(k,a,\tau)\in\mathcal D$ for good $(x,w)$, with $\mathcal D$ from \cite[Section 9]{one}. All constants in this section are uniform in $S,r$, good $(x,w)$, $J$ and $\lambda$. Let $\beta=K^2k/S$ and $\beta_N=K^2n/S\le\beta$. By (N1) for small $\varrho$, $\beta\le\beta_1$ with a constant $\beta_1<(1+\gamma)^{-2}$. Let $\zeta_0(\beta)$ and $z(\beta)$ be as in \cite[Section 9]{one}: $z(\beta)$ is the larger root of $z^2-z+\gamma\beta=0$, $\zeta_0=z$ for $\gamma\ge0$ and $\zeta_0=1$ for $\gamma<0$. Then $\zeta_0\ge\frac12$, and $\zeta_0$ is nonincreasing in $\beta$. By \cite[Lemma 21]{one} there is $\eta\in\C$ with
\begin{equation}\label{eq:eta}
 \eta=\frac{\gamma K^2}S\sum_{i\in N}\frac1{D_i-\eta},\quad\re(1-\eta),\re(D_i-\eta)\ge\zeta_0(\beta_N)\ge\zeta_0(\beta),\quad\frac{K^2}S\sum_{i\in N}\frac1{|D_i-\eta|^2}\le q_1<1 .
\end{equation}

\begin{lemma}\label{lem:smin}
There are $\kappa,C,c>0$ such that each of the following holds with probability at least $1-Ce^{-cS}$:
\begin{enumerate}
\item[(a)] $\smin(D-KG_{NN})\ge\kappa$ under $\Pb_{x,w}$;
\item[(b)] $\smin(D-K\Gz_{NN})\ge\kappa$ for an elliptic matrix $\Gz$;
\item[(c)] $\smin(\diag(D,\theta)-KG^+)\ge\kappa$ for each fixed $\theta\in\C$ with $\re\theta\ge\frac9{16}$ and an elliptic matrix $G^+$ of size $n+1$.
\end{enumerate}
\end{lemma}

\begin{proof}
We follow \cite[Lemmas 22 and 23]{one} and give the changes.

(c) Let $\mathsf R=\diag((D_i-\eta)^{-1},(\theta-\eta)^{-1})$. As $\re\eta\le\frac12$, $\re(\theta-\eta)\ge\frac1{16}$, so $\|\mathsf R\|\le16$. For the free model $T_f$ of $\diag(D,\theta)-KG^+$ the factorization of \cite[Lemma 23]{one} reads
\[(1-K\mathsf L'\mathsf R)\,\mathsf R^{-1}(1-K\mathsf R\mathsf L)=T_f+\Delta,\qquad\Delta=K^2\E[G^+\mathsf RG^+]-\eta=\frac{\gamma K^2}S\tr\mathsf R-\eta+\frac{K^2}S\mathsf R .\]
Here we used $\E[G^+QG^+]=S^{-1}(\gamma\tr(Q)I+Q\T)$, and that $\mathsf R$ is diagonal. The added index changes the sums in \eqref{eq:eta} by at most $C/S$. So $\|\Delta\|\le C/S$, and $K^2\|\mathsf R\mathsf L\|^2$ and $K^2\|\mathsf L'\mathsf R\|^2$ are at most $q_1+C/S$. Hence $T_f^{-1}$ is bounded for large $S$, and the passage from the free model to the matrix is the one in \cite{one}, by the matrix concentration inequality of \cite{bbvh} and Gaussian concentration. (b) has the same proof without the last index.

(a) By \eqref{eq:rep}, $D-KG_{NN}$ is the compression to $\C^N$ of the matrix $\Lambda+A_0-KX$ of \cite[Section 9]{one}, where $\Lambda=\diag(\lambda/x_i)$. Let $\mathsf N$ be the compression of $\Lambda+A_0-\eta\Pi$ to $\C^N$, with $\Pi=I-\omega\omega\T$, $\omega=x_A/|x|$. For $v\in\C^N\subset\C^A$, $c_1=\langle\omega,v\rangle$ and $p=\Pi v$,
\[\re\langle v,\mathsf Nv\rangle\ge\zeta_0(\beta)|p|^2-(1+\gamma)\tau|c_1||p|+a|c_1|^2\ge c|v|^2\]
by (24) of \cite{one}. So $\mathsf R=\mathsf N^{-1}$, extended by 0 to $\C^A$, is bounded. The matrix $\mathsf N-\diag(D_i-\eta)$ has rank at most 2 and bounded norm. As in \cite[Lemma 22]{one}, $|\gamma K^2S^{-1}\tr(\Pi\mathsf R)-\eta|\le C/S$ and $K^2S^{-1}\|\mathsf R\|_{HS}^2\le q_1+CS^{-1/2}$. For $X_N=1_NX1_N$ and $Q$ on $\C^N$, $\E[X_NQX_N]=1_N\E[XQX]1_N$, and the same holds for $\E[X_N^*QX_N]$ and $\E[X_NQX_N^*]$. Compression does not increase norms. So the factorization and the concentration step hold as before.
\end{proof}

\begin{lemma}\label{lem:schur}
For each $s\in(0,1]$ there are $\varepsilon',\eta_4,C,c>0$, depending on $s$, such that, if $(x,w)$ is good with this $\varepsilon'$ and $|J|\le\min(\eta_4,\eta')S$, then with $\Pb_{x,w}$-probability at least $1-Ce^{-cS}$
\[\smin(D-KG_{NN})\ge\kappa,\qquad\re\langle v,\cS(\lambda)v\rangle\le(\tfrac9{16}+s)|v|^2\quad(v\in\C^J).\]
\end{lemma}

\begin{proof}
Let $H=(D-KG_{NN})^{-1}$ and $H^\circ=(D-K\Gz_{NN})^{-1}$ with $\Gz$ from \eqref{eq:rep}. By Lemma \ref{lem:smin} their norms are at most $1/\kappa$, e.l. In this proof the constants in ``e.l.'' may depend on $s$ and $\varepsilon'$, $C$ does not depend on them, and $\eta_4$ is chosen last.

\emph{Step 1: the vectors.} (N2) gives $|1_Je|,|1_J\bar c|\le C\varepsilon'$. The vectors $1_J\Gz e$, $1_J(\Gz)\T e$ and $S^{-1/2}1_J\zeta$ are Gaussian in at most $\eta_4S$ dimensions with covariance at most $2/S$. So their norms are at most $\varepsilon'$, e.l., if $\eta_4$ is small compared with $\varepsilon'^2$. Hence in \eqref{eq:rank2} $|f_1|,|f_2|\le C$ and $|1_Jf_1|,|1_Jf_2|\le C\varepsilon'$. For $F=ef_1\T+f_2e\T$ the blocks $F_{JJ},F_{JN},F_{NJ}$ have norm at most $C\varepsilon'$.

\emph{Step 2: $H$ is replaced by $H^\circ$.} We have $H-H^\circ=HF_{NN}H^\circ$ and $F_{NN}=e_Nf_{1,N}\T+f_{2,N}e_N\T$. The pair $(\Gz_{JN},\Gz_{NJ})$ is independent of $(\Gz_{NN},\zeta)$. If $p\in\C^N$ is a function of $(\Gz_{NN},\zeta)$ with $|p|\le C$, then given $p$ the vector $p\T\Gz_{NJ}$ is Gaussian in at most $\eta_4S$ dimensions with variances at most $|p|^2/S$, so $|p\T\Gz_{NJ}|\le\varepsilon'$, e.l. This applies to $p=(H^\circ)\T e_N$. Next,
\[f_{1,N}=p_1+s_1e_N-K(\Gz_{JN})\T e_J,\qquad p_1=\gamma(P\bar c)_N+K\sqrt{1-\gamma^2}\,S^{-1/2}\zeta_N-K(\Gz_{NN})\T e_N,\]
with a bounded scalar $s_1$, which contains the part of $(P\zeta)_N=\zeta_N-(e\cdot\zeta)e_N$ along $e_N$. The vector $p_1$ is a function of $(\Gz_{NN},\zeta)$, and the last term has norm at most $C\varepsilon'$, since $e$ vanishes off $N\cup J$. So $|f_{1,N}\T H^\circ\Gz_{NJ}|\le C\varepsilon'$ and $\|(H-H^\circ)\Gz_{NJ}\|\le C\varepsilon'$. With Step 1,
\[\bigl\|\cS(\lambda)-K\Gz_{JJ}-K^2\Gz_{JN}H^\circ\Gz_{NJ}\bigr\|\le C\varepsilon',\quad\text{e.l.}\]

\emph{Step 3: concentration.} For small $\eta_4$, $\|K\Gz_{JJ}\|\le s/8$, e.l. Let $v\in\C^J$ be a unit vector. Given $\Gz_{NN}$, $\langle v,\Gz_{JN}H^\circ\Gz_{NJ}v\rangle$ is a quadratic form in Gaussian variables with mean $\gamma S^{-1}\tr H^\circ$. Its matrix has Hilbert-Schmidt norm at most $C/\sqrt S$ and norm at most $C/S$. By the Hanson-Wright inequality \cite{vershynin} it is within $s/(32K^2)$ of its mean except with probability $Ce^{-cs^2S}$. A $\frac18$-net of the unit sphere of $\C^J$ has at most $17^{2|J|}$ points, and for a matrix $Z$ on $\C^J$ one has $\|Z\|\le4\max_v|\langle v,Zv\rangle|$, with $v$ in the net. So for small $\eta_4$, e.l.,
\[\|K^2\Gz_{JN}H^\circ\Gz_{NJ}-m_\circ I_J\|\le s/8,\qquad m_\circ=\gamma K^2S^{-1}\tr H^\circ .\]

\emph{Step 4: $\re m_\circ<\frac9{16}$, e.l.} We have $|m_\circ|\le K^2/\kappa$. Let $\Theta$ be a finite $\kappa/4$-net of $\{\theta:\re\theta\ge\frac9{16},|\theta|\le K^2/\kappa\}$ in this set. Border $\Gz_{NN}$ by an independent Gaussian row $\sv\T$, column $\sv'$ and corner $\sv_0$ to an elliptic matrix $G^+$ of size $n+1$. By Lemma \ref{lem:smin}, for all $\theta\in\Theta$ the inverse of $\diag(D,\theta)-KG^+$ has norm at most $1/\kappa$, e.l. Its corner entry is the inverse of the Schur complement, so
\[\bigl|\theta-K\sv_0-K^2\sv\T H^\circ\sv'\bigr|\ge\kappa .\]
By the Hanson-Wright inequality $|K^2\sv\T H^\circ\sv'-m_\circ|\le\kappa/4$, e.l., and $|K\sv_0|\le\kappa/4$, e.l. So $|\theta-m_\circ|\ge\kappa/2$ for all $\theta\in\Theta$. If $\re m_\circ\ge\frac9{16}$, some $\theta\in\Theta$ has distance at most $\kappa/4$ from $m_\circ$, a contradiction.

Together $\re\langle v,\cS(\lambda)v\rangle\le(\frac9{16}+\frac s4+C\varepsilon')|v|^2$. Take $\varepsilon'$ small.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:passive}]
Constants are chosen in the following order. Lemma \ref{lem:schur} with $s=\frac1{16}$ gives $\varepsilon'$ and a rate $c_7$ of its probability bound. Let $c_8=\min(c_7/2,c_G)$, where $c_G$ is the rate for $\|KG\|\le C_G$. Then $\varrho$ is taken from Lemma \ref{lem:transfer}(b) for the rate $c_8$ and small enough for this section, then $\eta'$ and $a_1$ from Lemma \ref{lem:transfer}(a) with $h=1$, and last $\eta_3\le\min(\eta_4,\eta')$ such that $\sum_{j\le\eta_3S}\binom Sj\le Se^{c_7S/4}$.

Fix a good pair $(x,w)$. By the proof of \cite[Lemma 24]{one}, for each $\delta\in(0,\frac12]$ there is a set of at most $C_\delta S$ points $\lambda'$, depending on $x$ and $\delta$ only, such that each $\lambda$ with $\re\lambda\ge0$ has a $\lambda'$ with $|(1+\lambda/x_i)^{-1}-(1+\lambda'/x_i)^{-1}|\le2\delta$ for all $i\in A$. With $\Pb_{x,w}$-probability at least $1-Ce^{-c_8S}$ we have $\|KG\|\le C_G$, and the conclusion of Lemma \ref{lem:schur} holds for all $J$ with $|J|\le\eta_3S$ and all $\lambda'$.

Let $E_\lambda=D_\lambda^{-1}$, so $\|E_\lambda\|\le1$ and $D_\lambda-KG_{NN}=D_\lambda(I-E_\lambda KG_{NN})$. Then $\smin(D_\lambda-KG_{NN})\ge\smin(I-E_\lambda KG_{NN})$, and from $(I-E_{\lambda'}KG_{NN})^{-1}=I+(D_{\lambda'}-KG_{NN})^{-1}KG_{NN}$ we get $\smin(I-E_{\lambda'}KG_{NN})\ge\kappa':=(1+C_G/\kappa)^{-1}$. For $2\delta C_G\le\kappa'/2$ it follows that
\begin{equation}\label{eq:c0}
 \smin(I-E_\lambda KG_{NN})\ge\kappa'/2=:2c_0\quad\text{for all }\lambda .
\end{equation}
As $(D_\lambda-KG_{NN})^{-1}=(I-E_\lambda KG_{NN})^{-1}E_\lambda$, we have $\|\cS(\lambda)-\cS(\lambda')\|\le C\delta\le\frac1{16}$ for small $\delta$. So $\re\langle v,\cS(\lambda)v\rangle\le(\frac9{16}+\frac2{16})|v|^2$ for all $\lambda$ and $J$. The exceptional set is Borel, since its complement is given by closed conditions. Lemma \ref{lem:transfer} gives the theorem.
\end{proof}

\section{Neighbouring systems}\label{sec:neigh}

In this section $\xs,\us,A,w$ belong to $(KG,r)$. By (N3) and Lemma \ref{lem:transfer}(a), for each $h>0$ there is $a_1$ such that $|\{i:|\us_i|\le2a_1\text{ or }\us_i\ge1/(2a_1)\}|\le hS$, e.l.

\begin{lemma}\label{lem:neigh}
For each $h_0\in(0,\eta_3/2]$ there are $a_1,\varepsilon_*,\varrho_1>0$ such that the following is e.l.\ for all $(B,\rt)$ with $\|B-KG\|\le\varepsilon_*$, $|\rt-r|\le\varepsilon_*\sqrt S$ at once. The system \eqref{eq:B} has exactly one uninvadable equilibrium $\tilde x$ with $|\tilde x-\xs|\le\varrho_1\sqrt S$. With $\tilde u=\rt+B\tilde x$
\begin{equation}\label{eq:close}
 |\tilde u-\us|,|\tilde x-\xs|\le C\sqrt S\,\bigl(\|B-KG\|+|\rt-r|/\sqrt S\bigr).
\end{equation}
There is a set $J_0$, $|J_0|\le h_0S$, such that with $\tilde A=\supp\tilde x$ and $\tilde w=\tilde u_-$
\begin{enumerate}
\item[(H1)] $\|B\|\le C$;
\item[(H2)] $\tilde x_i\in[a_1,1/a_1]$ for $i\in\tilde A\setminus J_0$, and $\tilde w_i\ge a_1$ for $i\notin\tilde A\cup J_0$;
\item[(H3)] for all $J\supset J_0$ with $|J|\le\eta_3S$, $N=\tilde A\setminus J$, all $\lambda$ with $\re\lambda\ge0$ and $D=\diag(1+\lambda/\tilde x_i)_{i\in N}$: $\smin(D-B_{NN})\ge c_0$ and $\re\langle v,(B_{JJ}+B_{JN}(D-B_{NN})^{-1}B_{NJ})v\rangle\le\frac34|v|^2$ for $v\in\C^J$.
\end{enumerate}
\end{lemma}

\begin{proof}
We work on the event of Theorem \ref{thm:passive}, with \eqref{eq:c0}.

\emph{A local estimate.} Let $D'$ be diagonal with entries in $[0,1]$, equal to $1_A$ off a set $J$ with $|J|\le\eta_3S$. We claim $\|(I-D'B)^{-1}\|\le C$ for small $\varepsilon_*$. It suffices to treat $B=KG$. Let $y=D'KGy+f$ with real $y,f$, and let $N=A\setminus J$, $R=[S]\setminus(N\cup J)$. Then $y_R=f_R$ and $y_N=(I-KG_{NN})^{-1}(KG_{NJ}y_J+KG_{NR}f_R+f_N)$, so
$y_J=D'_J(\cS(0)y_J+\hat f)+f_J$ with $|\hat f|\le C|f|$. Let $p=y_J-f_J=D'_Jq$ with $q=\cS(0)y_J+\hat f$. As $0\le D'\le1$,
\[|p|^2\le p\cdot q=p\cdot\cS(0)p+p\cdot(\cS(0)f_J+\hat f)\le\tfrac{11}{16}|p|^2+C|p||f| .\]
So $|p|\le C|f|$, and $|y|\le C|f|$.

\emph{Existence.} Let $\Psi(\bar u)=\bar u-\rt-B\bar u_+$. For $|\bar u-\us|,|\bar u'-\us|\le\varrho_0\sqrt S$ we have $\bar u_+-\bar u'_+=D'(\bar u-\bar u')$ with $D'$ as above and $J=\{|\us_i|\le s\}\cup\{|\bar u_i-\us_i|>s\}\cup\{|\bar u'_i-\us_i|>s\}$. Off $J$ the numbers $\bar u_i,\bar u'_i$ and $\us_i$ have the same sign, so $D'=1_A$ there. As $|J|\le|\{i:|\us_i|\le s\}|+2\varrho_0^2S/s^2$, we have $|J|\le\eta_3S$ if first $s$ and then $\varrho_0$ is small. As $(I-BD')^{-1}=I+B(I-D'B)^{-1}D'$, $|\Psi(\bar u)-\Psi(\bar u')|\ge c'|\bar u-\bar u'|$ on this ball. So $\Psi$ is injective on the ball, and by invariance of domain it maps the ball onto a set that contains the ball of radius $c'\varrho_0\sqrt S$ around $\Psi(\us)=r-\rt+(KG-B)\xs$. The norm of $\Psi(\us)$ is at most $C\sqrt S(\|B-KG\|+|\rt-r|/\sqrt S)$. So for small $\varepsilon_*$ there is exactly one zero $\tilde u$ in the ball, it satisfies \eqref{eq:close}, and $\tilde x=\tilde u_+$. If $x'$ is an uninvadable equilibrium with $|x'-\xs|\le\varrho_1\sqrt S$, then $u'=\rt+Bx'$ is a zero of $\Psi$ with $|u'-\us|\le C(\varrho_1+\varepsilon_*)\sqrt S$. For small $\varrho_1$ and $\varepsilon_*$ this gives $u'=\tilde u$.

\emph{The set $J_0$.} Let $\delta_2\in(0,\frac12]$ and
\[J_0=\{i:|\us_i|\le2a_1\text{ or }\us_i\ge1/(2a_1)\}\cup\{i:|\tilde u_i-\us_i|>a_1\delta_2/2\}.\]
Choose $a_1$ and then $\varepsilon_*$ so small that $|J_0|\le h_0S$. Off $J_0$ the signs of $\tilde u_i$ and $\us_i$ agree, (H2) holds, and $|\log(\tilde x_i/\xs_i)|\le\delta_2$ for $i\in A\setminus J_0=\tilde A\setminus J_0$. For $J\supset J_0$ the numbers $(1+\lambda/\tilde x_i)^{-1}$ and $(1+\lambda/\xs_i)^{-1}$, $i\in N$, differ by at most $\delta_2/2$. So the matrices in (H3) differ from those in Theorem \ref{thm:passive} by at most $C(\delta_2+\varepsilon_*)$, by the argument after \eqref{eq:c0}. Fix $\delta_2$ and $\varepsilon_*$ small.
\end{proof}

\section{The energy inequality and the basin}\label{sec:energy}

\begin{lemma}\label{lem:energy}
There are $C_2,c_1,r_1,h_0>0$ such that on the event of Lemma \ref{lem:neigh} with this $h_0$ the following holds for all $(B,\rt)$ there, every solution of \eqref{eq:B} and every interval $[t_1,t_2]$ in its interval of existence. Let $\xs=\xs(B,\rt)$, $y=x-\xs$, $V$ the function \eqref{eq:V} for this $\xs$, $Y^2=\int_{t_1}^{t_2}|y|^2\dd t$ and $\sv=\min(|y(t_1)|^2,V(t_1))$. If $Y^2\le r_1S$ and $\sv\le r_1S$, then
\begin{enumerate}
\item[(i)] $Y^2\le C_2V(t_1)$;
\item[(ii)] $V(t_2)\le V(t_1)-c_1Y^2+C_2\bigl(\sv+|y(t_2)|^2\bigr)$.
\end{enumerate}
\end{lemma}

The constants do not depend on the length of the interval, and $V(t_1)$ may be much larger than $S$.

\begin{proof}
Write $\xs,A,w$ for the quantities of $(B,\rt)$. Let $\|\cdot\|$ be the norm of $L^2([t_1,t_2])$, $f=By$ and $\psi_i=\log(x_i/\xs_i)$ for $i\in A$. Let $h_0=\eta_3/4$, which fixes $a_1$. The number $\delta_1\in(0,\frac14]$ is fixed below, depending on $C$ only. $C_a$ denotes constants that also depend on $a_1$ and $\delta_1$. Let $J$ be the union of $J_0$, of the $i\in A\setminus J_0$ with $|\psi_i(t_1)|>\delta_1$ or $\|f_i\|>\delta_1\sqrt{a_1}$, and of the $i\notin A\cup J_0$ with $x_i(t_1)>1$ or $\|f_i\|>\delta_1\sqrt{a_1}$. If $\xs_i\ge a_1$ and $|\psi_i(t_1)|>\delta_1$, then $|y_i(t_1)|\ge a_1\delta_1/2$ and $V_i(t_1)\ge a_1\delta_1^2/4$. If $i\notin A$ and $x_i(t_1)>1$, then $y_i(t_1)^2>1$ and $V_i(t_1)>1$. So at most $C_a\sv$ indices are added because of $\psi_i(t_1)$ or $x_i(t_1)$. Since $\|f\|\le CY$, at most $C_aY^2$ are added because of $f_i$. Hence $|J|\le(h_0+C_ar_1)S\le\eta_3S$ for small $r_1$. Let $N=A\setminus J$ and $Q=[S]\setminus(A\cup J)$.

\emph{Absent species.} For $i\in Q$, \eqref{eq:log} and $w_i\ge a_1$ give $x_i(t)\le x_i(t_1)\exp(-a_1(t-t_1)+\sqrt{t-t_1}\,\delta_1\sqrt{a_1})\le2x_i(t_1)e^{-a_1(t-t_1)/2}$. As $x_i(t_1)\le1$, $x_i(t_1)^2\le\min(y_i(t_1)^2,V_i(t_1))$. So $\|y_Q\|^2\le C_a\sv$.

\emph{Typical survivors.} Let $i\in N$. While $|\psi_i|\le1$,
\[(\psi_i^2)^{\cdot}=-2\xs_i\psi_i(e^{\psi_i}-1)+2\psi_if_i\le-a_1\psi_i^2+2\psi_if_i\le f_i^2/a_1 .\]
So $\psi_i^2\le2\delta_1^2$ on $[t_1,t_2]$, and the condition $|\psi_i|\le1$ persists. The deviation $y_i=\xs_i(e^{\psi_i}-1)$ satisfies
$\dot y_i/\xs_i=-y_i+f_i+g_i$ with $g_i=(e^{\psi_i}-1)(-y_i+f_i)$ and $\|g_N\|\le C\delta_1Y$. Also $|y_N(t_1)|^2\le C_a\sv$.

\emph{Fourier transform.} Shift $t_1$ to 0, and extend $y_J,y_Q,g_N$ by 0 outside the interval to functions $p_J,p_Q,g$. Let $\mathsf D=\diag(\xs_N)$, and let $\tilde y$ solve
\[\mathsf D^{-1}\dot{\tilde y}=-\tilde y+B_{NN}\tilde y+B_{NJ}p_J+B_{NQ}p_Q+g\quad\text{on }[0,\infty),\qquad\tilde y(0)=y_N(t_1).\]
On the interval $\tilde y=y_N$. By (H3) all eigenvalues of $-\mathsf D(I-B_{NN})$ have negative real part, so $\tilde y\in L^2$. With $\mathcal R(\omega)=(I+i\omega\mathsf D^{-1}-B_{NN})^{-1}$,
\[\hat y=\mathcal R(\omega)\bigl[B_{NJ}\hat p_J+B_{NQ}\hat p_Q+\hat g+\mathsf D^{-1}y_N(t_1)\bigr],\]
where $\|\mathcal R(\omega)\|\le1/c_0$, and $\|\mathcal R(\omega)\|\le(a_1|\omega|-C)^{-1}$ for $a_1|\omega|>C$. So the last term has $L^2$ norm at most $C_a\sqrt{\sv}$.

\emph{Exceptional species.} We have $y_J\cdot f_J=p_J\cdot(B_{JJ}p_J+B_{JN}\tilde y+B_{JQ}p_Q)$. By Plancherel's theorem and (H3) at $\lambda=i\omega$
\begin{equation}\label{eq:yJ}
 \int_{t_1}^{t_2}y_J\cdot f_J\dd t\le\tfrac34\|y_J\|^2+\|y_J\|\bigl(C\delta_1Y+C_a\sqrt{\sv}\bigr).
\end{equation}
The same formula gives $Y^2=\|y_J\|^2+\|y_N\|^2+\|y_Q\|^2\le C\|y_J\|^2+C\delta_1^2Y^2+C_a\sv$. For $\delta_1$ with $C\delta_1^2\le\frac12$
\begin{equation}\label{eq:Y}
 Y^2\le C\|y_J\|^2+C_a\sv .
\end{equation}
Let $V_J=\sum_{i\in J}V_i$, and define $V_N$ and $V_Q$ in the same way. Integrate \eqref{eq:Vi} over $J$ and use \eqref{eq:yJ}, \eqref{eq:Y}. After decreasing $\delta_1$ once more, depending on $C$ only,
\begin{equation}\label{eq:VJ}
 V_J(t_2)-V_J(t_1)\le-\tfrac14\|y_J\|^2+C\delta_1\|y_J\|Y+C_a\|y_J\|\sqrt{\sv}\le-3c_1Y^2+C_a\sv .
\end{equation}
(i) follows, since $V_J(t_2)\ge0$, $V_J(t_1)\le V(t_1)$ and $\sv\le V(t_1)$. For (ii), $V_Q(t_2)-V_Q(t_1)\le\int y_Q\cdot f_Q\le C\|y_Q\|Y\le c_1Y^2+C_a\sv$. For $i\in N$, $|\psi_i(t_2)|\le1$ gives $V_i(t_2)\le\xs_i\psi_i^2\le Cy_i(t_2)^2/\xs_i$, so $V_N(t_2)-V_N(t_1)\le C_a|y(t_2)|^2$. Add the three bounds. Now $\delta_1$ is fixed, and $C_a$ is a constant $C_2$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:basin}]
Lemma \ref{lem:neigh} gives $\xs(B,\rt)$. Let $r_*=r_1/(2C_2+2)$ and $V(x(0))\le r_*S$. While $Y^2=\int_0^t|y|^2\le r_1S$, Lemma \ref{lem:energy}(i) on $[0,t]$ gives $Y^2\le C_2V(x(0))\le r_1S/2$. By continuity this holds on the whole interval of existence. By \eqref{eq:Vi} $\dot V\le C|y|^2$, so $V(x(t))\le V(x(0))+CY^2\le CV(x(0))$. As $V$ bounds $x$, the solution is global, $\int_0^\infty|y|^2\dd t\le C_2V(x(0))$, and $\dot y$ is bounded. Hence $y\to0$.
\end{proof}

The next lemma turns a bound on $\int|y|^2$ into a time after which $V$ is small. This time does not depend on $S$.

\begin{lemma}\label{lem:time}
On the event of Lemma \ref{lem:neigh}, let $x$ solve \eqref{eq:B}, let $\xs=\xs(B,\rt)$, $y=x-\xs$ and $V$ be formed with this $\xs$, and suppose that $\sum_i(\log x_i(t_0))^2\le C_0S$ and $\int_{t_0}^\infty|y|^2\dd t\le C_0S$. For each $\varepsilon>0$ there is $T$, depending only on $\varepsilon,C_0,\gamma,K,\cK$, with $V(x(t))\le\varepsilon S$ for all $t\ge t_0+T$ and $\int_{t_0+T}^\infty|y|^2\dd t\le\varepsilon S$.
\end{lemma}

\begin{proof}
Let $t_0=0$. \emph{A bound for $V$.} If $i\notin A$, $V_i=|y_i|$. Let $i\in A$ and $\xi=x_i/\xs_i$. If $\xi\ge\frac12$, then $\log\xi\ge1-1/\xi$ gives $V_i\le\xs_i(\xi-1)^2/\xi\le|y_i|$. If $\xi<\frac12$, then $|y_i|\ge\xs_i/2$ and
\[V_i\le\xs_i\log(\xs_i/x_i)\le2|y_i|\bigl(\xs_i+|\log x_i(0)|+|L_i(t)|\bigr),\qquad L_i(t)=\log x_i(t)-\log x_i(0).\]
By \eqref{eq:log} $L_i(t)=\int_0^t(-y_i+f_i)\dd s$ for $i\in A$, so $\sum_{i\in A}L_i(t)^2\le Ct\int_0^t|y|^2\dd s\le CC_0tS$. By the Cauchy-Schwarz inequality $V(x(t))\le C'|y(t)|\sqrt S(1+t)^{1/2}$, where $C'$ depends on $C_0$.

\emph{Choice of a time.} Let $e_j=S^{-1}\int_{2^j}^{2^{j+1}}|y|^2\dd t$, so $\sum_je_j\le C_0$. For $m\ge1$ some $j\le m$ has $e_j\le C_0/m$, and there is $t\in[2^j,2^{j+1}]$ with $|y(t)|^2\le Se_j2^{-j}$. Then $V(x(t))\le C'S\sqrt{e_j2^{-j}(1+2^{j+1})}\le C''Sm^{-1/2}$. For large $m$ this is at most $\min(r_*,\varepsilon/C)S$, with $C\geq 1$ from Theorem \ref{thm:basin}, and that theorem applies from the time $t\le2^{m+1}$ on.
\end{proof}

\section{Starts that do not depend on the interactions}\label{sec:typical}

We prove Theorem \ref{thm:typical}. In this section $\gamma\in(-1,1)$, $0<K<\sqrt2/(1+\gamma)$, and $0<a\le b$, $R_0,m_0>0$ are fixed. $\cK$ is the set of laws $\nu$ on $[0,R_0]$ with $\int\rho^2\dd\nu\ge m_0$. It is compact and does not contain $\delta_0$. We assume \eqref{eq:H}. The proof uses only that $\cK$ is compact, does not contain $\delta_0$, contains $\nu_S$, and that \eqref{eq:H} holds on $\cK$. So $\cK$ may be replaced by its subset on which the left side of \eqref{eq:H} is at most $1-\varsigma$, which is closed because $\alpha_*$ and $z_*$ are continuous. The rates $r\in[0,R_0]^S$ with $|r|^2\ge m_0S$ and the start $x(0)\in[a,b]^S$ are deterministic. $C,c>0$ depend only on $\gamma,K,a,b,R_0,m_0$, never on $S,r,x(0)$. If an event depends on further fixed parameters, the constants in ``e.l.'' may depend on them. $V^0$ is the function \eqref{eq:V} for the equilibrium $\xs$ of $(KG,r)$, and $V$ the one for $\xs(B,\rt)$.

\paragraph{The cavity point.} Put $\bar\gamma=1+\gamma$. For $\nu\in\cK$ let $\rho$ have law $\nu$, let $\mathsf n$ be an independent standard normal variable, and put
\[F_\nu(v)=\E(\rho+\sqrt v\,\mathsf n)_+^2,\qquad\phi_\nu(v)=\E\Phi(\rho/\sqrt v).\]
In the notation of \cite{one}, $F_\nu(v)$ is $v$ times the function $F_\nu$ there at $v^{-1/2}$. By \cite[Theorem 3, (18) and Lemma 16]{one} the limit law of the abundances is that of $X=\mathsf Y_+/z_*$ with $\mathsf Y=\rho+\sqrt{v_*}\,\mathsf n$, $v_*=u_*^{-2}=K^2\E X^2$ and $\alpha_*=\Pb(\mathsf Y>0)=\phi_\nu(v_*)$, where $z_*>0$ satisfies
\begin{equation}\label{eq:zstar}
 z_*-1=-\gamma\,\frac{K^2\alpha_*}{z_*} .
\end{equation}
So $z_*\ge1$ for $\gamma\le0$ and $z_*\le1$ for $\gamma\ge0$. The numbers $v_*,z_*,\alpha_*$ lie in a compact subset of $(0,\infty)$ and are continuous in $\nu\in\cK$ \cite[Lemma 15 and (18)]{one}. By \cite[Lemma 16]{one} $\max_{\nu\in\cK}\bar\gamma^2K^2\alpha_*(\nu)<1$ for every $\gamma\in(-1,1)$. For $\gamma\le0$ we have $\delta(z_*)=0$, so \eqref{eq:H} holds. This is the last claim of Theorem \ref{thm:typical}.

\paragraph{The idea.} Let $y=x-\xs$ along the solution. For $\gamma\ne0$ the vector $Gy$ contains a memory of the past of the solution, since $G_{ji}$ is correlated with $G_{ij}$. This memory is not small. In the energy balance, however, its total effect is a factor $1+\gamma$ in front of a Gaussian term, see \eqref{eq:ygy}. In addition the tails of $(Gx)_i$ have to be bounded. For this we need a bound on the response of the community to one species.

\subsection{Empirical laws}
For $a_1,\dots,a_S\in\R^d$ let $\operatorname{emp}(a_i)=S^{-1}\sum_i\delta_{a_i}$.

\begin{lemma}\label{lem:emp}
Let $\mathcal C$ be a $W_2$-compact set of laws on $\R^d$.
\begin{enumerate}
\item[(a)] For $\varepsilon>0$ there are bounded Lipschitz functions $h_1,\dots,h_N$ and $\varepsilon'>0$ such that $W_2(\mu',\mu)\le\varepsilon$ for all $\mu\in\mathcal C$ and all laws $\mu'$ with $|\int h_j\dd(\mu'-\mu)|\le\varepsilon'$, $j\le N$, and $|\int|z|^2\dd(\mu'-\mu)|\le\varepsilon'$.
\item[(b)] For $\varepsilon>0$ and $n$ there are $\varepsilon',C,c>0$ such that for $\mu\in\mathcal C$, deterministic $a_i$ with $W_2(\operatorname{emp}(a_i),\mu)\le\varepsilon'$ and independent $N(0,I_n)$ vectors $\xi_i$, $\Pb\bigl(W_2(\operatorname{emp}(a_i,\xi_i),\mu\otimes N(0,I_n))>\varepsilon\bigr)\le Ce^{-cS}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Take a countable family of bounded Lipschitz functions that determines weak convergence of tight sequences. If the claim fails, there are $\mu_n\in\mathcal C$ and $\mu_n'$ that violate it with the first $n$ functions and $\varepsilon'=1/n$. Along a subsequence $\mu_n\to\mu$ in $W_2$. Then $\mu_n'\to\mu$ weakly and with second moments, so $W_2(\mu_n',\mu_n)\to0$, a contradiction.

(b) The set of the laws $\mu\otimes N(0,I_n)$ is compact, so we can use (a). For a bounded function $h$ with Lipschitz constant $L$, Hoeffding's inequality shows that $S^{-1}\sum_ih(a_i,\xi_i)$ is e.l.\ within $\varepsilon'$ of $S^{-1}\sum_iH(a_i)$, $H(a)=\E h(a,\xi_1)$. As $H$ is $L$-Lipschitz, this is within $L\varepsilon'$ of $\int H\dd\mu$. For the second moments use Bernstein's inequality for the $|\xi_i|^2$, and $W_2(\operatorname{emp}(a_i),\mu)\le\varepsilon'$ for the $|a_i|^2$.
\end{proof}

\begin{lemma}\label{lem:ustar}
Let $v_S=K^2|\xs|^2/S$, $\mathsf Y_i=z_*\xs_i-w_i$ and $\hat g_i=(\mathsf Y_i-r_i)/\sqrt{v_S}$, with $z_*$ taken at $\nu_S$. For each $\varepsilon>0$ it is e.l.\ that $|v_S-v_*|\le\varepsilon$ and $W_2(\operatorname{emp}(r_i,\hat g_i),\nu_S\otimes N(0,1))\le\varepsilon$.
\end{lemma}

\begin{proof}
The first claim follows from \cite[Theorem 3]{one}. As $\mathsf Y_i=r_i+\sqrt{v_S}\,\hat g_i$, it suffices to show that $\operatorname{emp}(r_i,\mathsf Y_i)$ is close to the law of $(\rho,\mathsf Y)$, and by Lemma \ref{lem:emp}(a) we may test with bounded Lipschitz functions $h$ and with the square of the second coordinate.

\emph{Present species.} By \cite[Theorem 3]{one}, for each $\varepsilon''$ it is e.l.\ that $\operatorname{emp}(r_i,z_*\xs_i)$ is $\varepsilon''$-close to the law of $(\rho,\mathsf Y_+)$ and $|A|/S$ to $\Pb(\mathsf Y>0)$. For $a_1\in(0,1]$ let $\omega_1(s)=\min(s/a_1,1)$. The density of $\mathsf Y$ is bounded, so at most $C(a_1+\varepsilon''/a_1)S$ species have $0<z_*\xs_i<a_1$. Hence $S^{-1}\sum_{i\in A}h(r_i,z_*\xs_i)$ differs by at most $C_h(a_1+\varepsilon''/a_1)$ from $S^{-1}\sum_i(h\omega_1)(r_i,z_*\xs_i)$, and this in turn from $\E[h(\rho,\mathsf Y);\mathsf Y>0]$. Choose $a_1$ and then $\varepsilon''$. For the square of the second coordinate the sum over $A$ is the second moment of $\operatorname{emp}(z_*\xs_i)$, which is close to $\E\mathsf Y_+^2$. In the same way $S^{-1}\sum_{i\notin A}H(r_i)$ is close to $\E[H(\rho);\mathsf Y\le0]$ for Lipschitz functions $H$ on $[0,R_0]$.

\emph{Absent species.} By \eqref{eq:KR}, given a solution $x$ with support $A$, the numbers $\mathsf Y_i=-w_i$, $i\notin A$, are, for every $\gamma$, independent with the law of $r_i+\sqrt{v_S}\,\mathsf n$ given that this is at most 0. The function $H_v(s)=\E[h(s,s+\sqrt v\,\mathsf n)\mid s+\sqrt v\,\mathsf n\le0]$ is Lipschitz in $s\in[0,R_0]$ and in $v$ near $v_*$, and the conditioned variables have uniformly Gaussian tails. By the inequalities of Hoeffding and Bernstein, $S^{-1}\sum_{i\notin A}(h(r_i,\mathsf Y_i)-H_{v_S}(r_i))$ is small except with conditional probability $Ce^{-c''S}$. The sum of the $H_{v_S}(r_i)/S$ is close to $\E[H_{v_*}(\rho);\mathsf Y\le0]=\E[h(\rho,\mathsf Y);\mathsf Y\le0]$. The passage from conditional probabilities to the solution $\xs$ is that in the proof of Lemma \ref{lem:transfer}(a).
\end{proof}

For a pair $(x,w)$ we put $v_S=K^2|x|^2/S$ and $\hat g=(z_*x-w-r)/\sqrt{v_S}$. Let $\cN(\varepsilon')$ be the set of pairs $(x,w)$ that satisfy (N1), with a radius $\varrho\le\varepsilon'$, and for which the two bounds of Lemma \ref{lem:ustar} hold with $\varepsilon'$. By Lemmas \ref{lem:ustar} and \ref{lem:transfer}, $(\xs,w)\in\cN(\varepsilon')$, e.l., and Lemma \ref{lem:transfer}(b) holds with ``good'' replaced by ``in $\cN(\varepsilon')$'' if $\varrho$ is small, depending on $c_1$. Indeed, apply Lemma \ref{lem:transfer}(b) to the set of the triples in $\mathsf B$ with $(x,w)\in\cN(\varepsilon')$. For pairs outside $\cN(\varepsilon')$ it is empty. The rates of the probabilities below do not change if $\varrho$ is decreased further.

\subsection{The matrix along adapted vectors}

Let $(x,w)\in\cN(\varepsilon')$, let $g^*=Ge=(x-r-w)/(K|x|)$, which is fixed under $\Pb_{x,w}$, and put
\[\theta^0=g^*-\frac{\gamma}{\bar\gamma}(e\cdot g^*)e,\qquad\text{so }e\cdot\theta^0=\frac{e\cdot g^*}{\bar\gamma}\ \text{ and }\ g^*=\theta^0+\gamma(\theta^0\cdot e)e .\]

\begin{lemma}\label{lem:theta0}
For $\varepsilon>0$ we have $|\theta^0-S^{-1/2}\hat g|\le\varepsilon$ if $\varepsilon'$ is small.
\end{lemma}

\begin{proof}
As $x-r-w=\sqrt{v_S}\,\hat g-(z_*-1)x$, we have $g^*=S^{-1/2}\hat g-\frac{z_*-1}Ke$. Since $x\cdot w=0$, $e\cdot g^*=(1-a_x)/K$ with $a_x=x\cdot r/|x|^2$, and $a_x$ is close to its cavity value $\E\rho X/\E X^2$. By integration by parts $\E\mathsf Y_+^2=\E\rho\mathsf Y_++v_*\alpha_*$, so this value is $z_*-K^2\alpha_*/z_*$, and by \eqref{eq:zstar} $1-a_x$ is close to $\bar\gamma K^2\alpha_*/z_*$. So $\frac\gamma{\bar\gamma}\,e\cdot g^*$ is close to $\gamma K\alpha_*/z_*=-(z_*-1)/K$, and the two multiples of $e$ in $\theta^0$ cancel up to a small error.
\end{proof}

\paragraph{Adapted vectors.} Fix $n\in\mathbb N$ and $R>0$. Let $p^1,\dots,p^n$ be random vectors in $\R^S$ with $|p^j|\le R\sqrt S$ such that $p^j$ is a Borel function of $Gp^1,\dots,Gp^{j-1}$ and of the fixed data $x,w,r,x(0)$. Put $\mathsf e^0=e$ and define orthonormal vectors $\mathsf e^1,\dots,\mathsf e^n\perp e$ step by step: $\mathsf e^j$ is the normalized component of $p^j$ orthogonal to $\mathsf e^0,\dots,\mathsf e^{j-1}$. If this component is 0, take instead the normalized component of the first coordinate vector that is not in the span of $\mathsf e^0,\dots,\mathsf e^{j-1}$. So $p^j\in\operatorname{span}(\mathsf e^0,\dots,\mathsf e^j)$. As $Ge$ is fixed, by induction $\mathsf e^j$ is a function of the data and of $G\mathsf e^1,\dots,G\mathsf e^{j-1}$.

\begin{lemma}\label{lem:adaptedcorr}
Let $S\ge n+3$. On an extension of the probability space there are vectors $\theta^1,\dots,\theta^n$ such that $\sqrt S\theta^1,\dots,\sqrt S\theta^n$ are independent $N(0,I_S)$ vectors and such that for each $\varepsilon>0$, with $\Pb_{x,w}$-probability at least $1-Ce^{-cS}$, for $1\le j\le n$
\begin{align}
 &\Bigl|G\mathsf e^j-\theta^j-\gamma\sum_{l=0}^{j-1}(\theta^l\cdot\mathsf e^j)\mathsf e^l\Bigr|\le\varepsilon,\label{eq:Gej}\\
 &|\theta^j\cdot\mathsf e^l|\le\varepsilon\qquad(0\le l\le j).\label{eq:orth}
\end{align}
Here $C,c$ depend also on $n,\varepsilon$.
\end{lemma}

\begin{proof}
By \eqref{eq:rep}, under $\Pb_{x,w}$ $G=g^*e\T+e\hat d\T+H$ with $H=P\Gz P$ and $\hat d=\gamma Pg^*+((1-\gamma^2)/S)^{1/2}P\zeta$. Let $\mathcal F_j$ be generated by $G\mathsf e^1,\dots,G\mathsf e^j$. As $G\mathsf e^l=(\hat d\cdot\mathsf e^l)e+H\mathsf e^l$ and $H\mathsf e^l\perp e$, it is generated by $H\mathsf e^l$ and $\zeta\cdot\mathsf e^l$, $l\le j$. Let $P_j$ be the projector on the complement of $\operatorname{span}(\mathsf e^0,\dots,\mathsf e^j)$.

\emph{Claim.} Given $\mathcal F_j$: (i) $P_jHP_j$ has the law of $P_jH'P_j$ with a fresh elliptic matrix $H'$; (ii) $P_jH\T\mathsf e^l=\gamma P_jH\mathsf e^l+((1-\gamma^2)/S)^{1/2}P_j\mathsf n^l$ for $1\le l\le j$, with $N(0,I)$ vectors $\mathsf n^l$; (iii) $P_j\zeta$ has the law of $P_j\zeta'$ with a fresh $N(0,I)$ vector $\zeta'$; and the matrix in (i), the $P_j\mathsf n^l$ and $P_j\zeta$ are independent.

For $j=0$ this is clear. For the step from $j$ to $j+1$ write $\mathsf e=\mathsf e^{j+1}$. It is fixed given $\mathcal F_j$ and lies in the range of $P_j$. The law of an elliptic matrix is invariant under orthogonal conjugation. So in an orthonormal basis of the range of $P_j$ that starts with $\mathsf e$ the pairs of transposed entries of $P_jHP_j$ are independent, and $P_{j+1}H\T\mathsf e=\gamma P_{j+1}H\mathsf e+((1-\gamma^2)/S)^{1/2}P_{j+1}\mathsf n^{j+1}$ with $\mathsf n^{j+1}$ independent of $P_jH\mathsf e$ and of $P_{j+1}HP_{j+1}$. The new information $G\mathsf e$ is a function of $P_jH\mathsf e$, of the numbers $\mathsf e^l\cdot H\mathsf e=(P_jH\T\mathsf e^l)\cdot\mathsf e$, hence of the $\mathsf n^l\cdot\mathsf e$, and of $\zeta\cdot\mathsf e$. These are independent of $P_{j+1}HP_{j+1}$, of $P_{j+1}\mathsf n^l$, $l\le j+1$, and of $P_{j+1}\zeta$, and the joint law of the latter does not change. This proves the claim.

\emph{The vectors $\theta^j$.} Given $\mathcal F_j$, $P_jH\mathsf e$ is a centred Gaussian vector with covariance $(P_j+\gamma\mathsf e\mathsf e\T)/S$. With a fresh $N(0,I)$ vector $\mathsf m^{j+1}$ put
\[\theta^{j+1}=P_jH\mathsf e-\bigl(1-\bar\gamma^{-1/2}\bigr)(\mathsf e\cdot H\mathsf e)\mathsf e+S^{-1/2}(I-P_j)\mathsf m^{j+1}.\]
Given $\mathcal F_j$ and $\mathsf m^1,\dots,\mathsf m^j$, the vector $\sqrt S\theta^{j+1}$ is $N(0,I)$, and $\theta^1,\dots,\theta^j$ are functions of these variables. This gives the independence, and \eqref{eq:orth} since $\theta^{j+1}\cdot\mathsf e^l\sim N(0,1/S)$ for $l\le j+1$.

\emph{Proof of \eqref{eq:Gej}.} All bounds are e.l., and $C_n$ depends on $n$. The range of $I-P_j$ has dimension $j+1$, so $|\theta^{j+1}-P_jH\mathsf e|\le\varepsilon$. For $1\le l\le j$, (ii) gives $|\mathsf e^l\cdot H\mathsf e-\gamma H\mathsf e^l\cdot\mathsf e|\le\varepsilon$. Moreover $e\cdot G\mathsf e=\hat d\cdot\mathsf e$ is within $\varepsilon$ of $\gamma g^*\cdot\mathsf e=\gamma\theta^0\cdot\mathsf e$. So up to an error $C_n\varepsilon$
\[G\mathsf e=\theta^{j+1}+\gamma(\theta^0\cdot\mathsf e)e+\gamma\sum_{l=1}^j(H\mathsf e^l\cdot\mathsf e)\mathsf e^l .\]
By induction $H\mathsf e^l=PG\mathsf e^l$ is $\theta^l$ plus a combination of $\mathsf e^0,\dots,\mathsf e^{l-1}$, up to $C_n\varepsilon$, so $|H\mathsf e^l\cdot\mathsf e-\theta^l\cdot\mathsf e|\le C_n\varepsilon$. Start with a smaller $\varepsilon$.
\end{proof}

\begin{lemma}\label{lem:memory}
Fix $n,R,\varepsilon$, and let $\varepsilon'$ be small. With $\Pb_{x,w}$-probability at least $1-Ce^{-cS}$ there is for each $j\le n$ and $y=p^j-x$ a vector $\zeta_y$ with
\begin{gather}
 |y\cdot Gy-(1+\gamma)\,y\cdot\zeta_y|\le\varepsilon S,\label{eq:ygy}\\
 W_2\bigl(\operatorname{emp}(r_i,\hat g_i,(\zeta_y)_i),\ \nu_S\otimes N(0,\Sigma)\bigr)\le\varepsilon,\quad\Sigma_{11}=1,\ \Sigma_{12}=\frac{e\cdot y}{\sqrt S},\ \Sigma_{22}=\frac{|y|^2}S .\label{eq:zetalaw}
\end{gather}
\end{lemma}

\begin{proof}
Let $y=\sum_{l=0}^jc_l\mathsf e^l$, so $\sum_lc_l^2=|y|^2\le CS$, and put $\zeta_y=\sum_lc_l\theta^l$. By \eqref{eq:Gej} and $Ge=\theta^0+\gamma(\theta^0\cdot e)e$, up to an error of norm $C_n\varepsilon\sqrt S$,
\[Gy=\zeta_y+\gamma\Bigl[c_0(\theta^0\cdot e)e+\sum_{i\ge1}c_i\sum_{l<i}(\theta^l\cdot\mathsf e^i)\mathsf e^l\Bigr].\]
So up to $C_n\varepsilon S$ we have $y\cdot Gy=y\cdot\zeta_y+\gamma\mathsf s$ with $\mathsf s=c_0^2\,\theta^0\cdot e+\sum_{l<i}c_ic_l\,\theta^l\cdot\mathsf e^i$. On the other hand $y\cdot\zeta_y=\sum_{i,l}c_ic_l\,\theta^l\cdot\mathsf e^i$, and by \eqref{eq:orth} the terms with $l\ge i$, $l\ge1$, are at most $C_n\varepsilon S$ in total. So $y\cdot\zeta_y=\mathsf s$ up to $C_n\varepsilon S$, and \eqref{eq:ygy} follows after a change of $\varepsilon$.

By Lemma \ref{lem:emp}(b) the empirical law of $(r_i,\hat g_i,\sqrt S\theta^1_i,\dots,\sqrt S\theta^n_i)$ is e.l.\ close to $\nu_S\otimes N(0,I_{n+1})$. By Lemma \ref{lem:theta0} $\zeta_y$ is close to $S^{-1/2}(c_0\hat g+\sum_{l\ge1}c_l\sqrt S\theta^l)$, which is one linear map for all $i$, with bounded coefficients $c_l/\sqrt S$, and $\sum_lc_l^2/S=|y|^2/S$. It maps $\nu_S\otimes N(0,I_{n+1})$ to $\nu_S\otimes N(0,\Sigma)$ in the coordinates $(r_i,\hat g_i,(\zeta_y)_i)$. This gives \eqref{eq:zetalaw}. The coefficients are random; no limit of $\Sigma$ is needed.
\end{proof}

In other words, in the orthonormal system of the $\mathsf e^l$ the matrix $G$ acts like $\mathsf L+\gamma\mathsf L\T$ with a matrix $\mathsf L$ that is essentially triangular, and $y\cdot(\mathsf L+\gamma\mathsf L\T)y=(1+\gamma)\,y\cdot\mathsf Ly$.

\subsection{The energy inequality for a capped system}

For $M\ge1$ let $x^M$ solve
\begin{equation}\label{eq:cap}
 \dot x_i=x_i\bigl(r_i-x_i+K\min((Gx)_i,M)\bigr),\qquad x^M(0)=x(0).
\end{equation}
Then $0<x_i^M\le R_M:=b+1+R_0+KM$. In logarithmic coordinates the right side is Lipschitz on this set, so $x^M$ is global.

Let $y=x^M-\xs$ and $E_M=S^{-1/2}|(Gx^M-M)_+|$, with the positive part taken in each coordinate.

\paragraph{The grid scheme.} Let $\vartheta>0$, $T/\vartheta\in\mathbb N$ and $t_m=m\vartheta$. Let $\hat x$ solve the capped system with the input $G\hat x$ frozen at the last grid time, so on $[t_m,t_{m+1}]$ each $\hat x_i$ follows a logistic equation with the constant rate $r_i+K\min((G\hat x(t_m))_i,M)$. Then $0<\hat x_i\le R_M$, and $\hat x(t_{m+1})$ is a function of $\hat x(t_m)$ and $G\hat x(t_m)$. So the vectors $\hat x(t_m)$, $0\le m\le T/\vartheta$, are adapted. Let $\|G\|\le3$, which is e.l.: with $p_\gamma=\frac12(\sqrt{1+\gamma}+\sqrt{1-\gamma})$, $q_\gamma=\frac12(\sqrt{1+\gamma}-\sqrt{1-\gamma})$ and a matrix $\Gamma$ with independent $N(0,1/S)$ entries we can write
\begin{equation}\label{eq:pq}
 G=p_\gamma\Gamma+q_\gamma\Gamma\T,\qquad|p_\gamma|+|q_\gamma|\le\sqrt2,
\end{equation}
and $\|\Gamma\|\le2.1$, e.l. As $|\min(s,M)|\le|s|$, the speeds of $\hat x$ and $x^M$ are at most $C_M\sqrt S$. For $\Delta=\log x^M-\log\hat x$ we have $|x^M-\hat x|\le R_M|\Delta|$ and $|\Delta|^{\cdot}\le(1+3K)R_M|\Delta|+3KC_M\vartheta\sqrt S$. So
\begin{equation}\label{eq:grid}
 |x^M(t)-\hat x(t_m)|\le C_{M,T}\vartheta\sqrt S\qquad(t\in[t_m,t_{m+1}],\ t\le T).
\end{equation}

\begin{lemma}\label{lem:J}
For real $U,U'$ let $\mathsf Q(U',U)=(U'_+)^2+(U_+)^2-2U'U_+$.
\begin{enumerate}
\item[(a)] $(s-U_+)(U'-s)\le-\frac12(s-U_+)^2+\frac12\mathsf Q(U',U)$ for $s\ge0$.
\item[(b)] Let $(g_1,g_1')$ be centred Gaussian and independent of $\rho$, with variances $v>0$ and $v'\ge0$. Then $\E\,\mathsf Q(\rho+g_1',\rho+g_1)\le\phi_\nu(v)\,\E(g_1-g_1')^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\frac12(s-U_+)^2+\frac12\mathsf Q-(s-U_+)(U'-U_+)=\frac12(s^2+U'^2_+-2sU')\ge\frac12(s-U'_+)^2\ge0$, and $(s-U_+)(U'-s)=(s-U_+)(U'-U_+)-(s-U_+)^2$.

(b) Let $U=\rho+g_1$, $U'=\rho+g_1'$, $q_1=\E g_1g_1'$. Given $\rho$, integration by parts gives $\E U'U_+=\rho\,\E U_++q_1\Phi(\rho/\sqrt v)$ and $\E U_+^2=\rho\,\E U_++v\Phi(\rho/\sqrt v)$. So $\E\,\mathsf Q=F_\nu(v')-F_\nu(v)+2\phi_\nu(v)(v-q_1)$. For fixed $\rho\ge0$ the derivative of $v\mapsto\E(\rho+\sqrt v\,\mathsf n)_+^2$ is $\Phi(\rho/\sqrt v)$, which is nonincreasing in $v$. So $F_\nu$ is concave with $F_\nu'=\phi_\nu$, and $\E\,\mathsf Q\le\phi_\nu(v)(v'-v+2v-2q_1)$.
\end{proof}

For $z>0$ let $s_z(\mathsf y)=\mathsf y/z$ for $\mathsf y>0$ and $s_z(\mathsf y)=\mathsf y$ for $\mathsf y\le0$. So $\xs_i-w_i=s_{z_*}(\mathsf Y_i)$. Recall $\delta(z)=\frac{1-z}{2(1+z)}$ for $z\le1$ and $\delta(z)=0$ for $z\ge1$.

\begin{lemma}\label{lem:Jz}
Let $(g_1,h)$ be centred Gaussian and independent of $\rho\sim\nu\in\cK$, with $\operatorname{Var}g_1=v>0$, and let $\mathsf Y=\rho+g_1$, $z>0$. Then $\E\,\mathsf Q(s_z(\mathsf Y)+h,s_z(\mathsf Y))\le(\phi_\nu(v)+\delta(z))\,\E h^2$.
\end{lemma}

\begin{proof}
By Lemma \ref{lem:J}(b) $\E\,\mathsf Q(\mathsf Y+h,\mathsf Y)\le\phi_\nu(v)\E h^2$. For $\mathsf Y\le0$ the two integrands agree. For $s>0$ we have $\mathsf Q(s+h,s)=h^2-(s+h)_-^2$. So for $\mathsf Y>0$ the difference of the integrands is
\[\mathsf Q(\mathsf Y/z+h,\mathsf Y/z)-\mathsf Q(\mathsf Y+h,\mathsf Y)=(\mathsf Y+h)_-^2-(\mathsf Y/z+h)_-^2 .\]
It is at most 0 for $z\ge1$. Let $z<1$. The difference is 0 if $h\ge-\mathsf Y$. If $h<-\mathsf Y$, put $\mathsf t=\mathsf Y/|h|\in(0,1)$. The difference is $h^2[(1-\mathsf t)^2-(1-\mathsf t/z)_+^2]$. For $\mathsf t\le z$ the bracket is $\mathsf t(\frac1z-1)(2-\mathsf t(1+\frac1z))$, with maximum $\frac{1-z}{1+z}$ at $\mathsf t=\frac z{1+z}$. For $\mathsf t\ge z$ it is at most $(1-z)^2\le\frac{1-z}{1+z}$. So the difference is at most $2\delta(z)h^21\{h<0\}$, and $\E h^21\{h<0\}=\frac12\E h^2$.
\end{proof}

\begin{lemma}\label{lem:decay}
Let $\kappa=\frac14\min_{\nu\in\cK}\bigl(1-(1+\gamma)^2K^2(\alpha_*+\delta(z_*))\bigr)>0$. For fixed $M,T$ and $\varepsilon\in(0,1]$ it is e.l.\ that for all $t\le T$, with $C$ independent of $M,T,\varepsilon$,
\begin{equation}\label{eq:decay}
 \frac1S\frac{\mathrm d}{\mathrm dt}V^0(x^M)\le-\kappa\frac{|y|^2}S+CE_M+\varepsilon,\qquad\frac1S\frac{\mathrm d}{\mathrm dt}V^0(x^M)\le-\frac\kappa2\,\frac{|y|^2}S+C .
\end{equation}
\end{lemma}

\begin{proof}
For $p\in[0,\infty)^S$ let $\mathsf H(p)=(p-\xs)\cdot\bigl(-(p-\xs)-w+KG(p-\xs)\bigr)$. By \eqref{eq:log} and $-y_i\le\xs_i$,
\[\frac{\mathrm d}{\mathrm dt}V^0(x^M)\le\mathsf H(x^M)+K\sum_i\xs_i\bigl((Gx^M)_i-M\bigr)_+,\]
and the last sum is at most $CE_MS$. It remains to bound $\mathsf H$.

The constants are chosen in this order: $\vartheta$, depending on $M,T,\varepsilon$; then $n=T/\vartheta+1$ and $R=R_M$ for the grid vectors; then the error in Lemma \ref{lem:memory}; then $\varepsilon'$, which fixes the rate $c_1$; and last $\varrho$.

\emph{Under $\Pb_{x,w}$.} Form $\mathsf H$ with $(x,w)\in\cN(\varepsilon')$ in place of $(\xs,w)$, let $p$ be one of the grid vectors, $y=p-x$ and $h=(1+\gamma)K\zeta_y$. By \eqref{eq:ygy}, up to $C\varepsilon S$,
\[\mathsf H(p)=\sum_iy_i(-y_i-w_i+h_i)=\sum_i(p_i-x_i)(U'_i-p_i),\qquad U_i=x_i-w_i,\quad U'_i=U_i+h_i .\]
As $x_i=(U_i)_+$ and $p_i\ge0$, Lemma \ref{lem:J}(a) gives $\mathsf H(p)\le-\frac12|y|^2+\frac12\sum_i\mathsf Q(U'_i,U_i)+C\varepsilon S$. This inequality holds for each species separately, so the joint law of $\zeta_y$ and $p$ is not needed. Here $U_i=s_{z_*}(r_i+\sqrt{v_S}\,\hat g_i)$. So $S^{-1}\sum_i\mathsf Q(U'_i,U_i)$ is by \eqref{eq:zetalaw} close to its value for the Gaussian law, since $\mathsf Q$ grows quadratically and is locally Lipschitz with a linearly growing constant, where $\E h^2=(1+\gamma)^2K^2|y|^2/S$. By Lemma \ref{lem:Jz}
\[\frac{\mathsf H(p)}S\le-\frac12\Bigl(1-(1+\gamma)^2K^2\bigl(\phi_{\nu_S}(v_S)+\delta(z_*)\bigr)\Bigr)\frac{|y|^2}S+\varepsilon ,\]
and $\phi_{\nu_S}(v_S)$ is close to $\alpha_*$. So for small $\varepsilon'$ the right side is at most $-\frac32\kappa|y|^2/S+\varepsilon$, with $\Pb_{x,w}$-probability at least $1-C_1e^{-c_1S}$.

\emph{Transfer.} The event that $\|G\|\le3$ and this inequality fails for some grid vector is a Borel set of triples $(G,x,w)$. The auxiliary variables of Lemma \ref{lem:adaptedcorr} do not occur in it. By Lemma \ref{lem:transfer}(b) the inequality holds e.l.\ for $(\xs,w)$. As $\|G\|\le3$ is e.l.\ and $\mathsf h$ and $|\cdot-\xs|^2$ are Lipschitz with constant $C_M\sqrt S$ on the relevant set, \eqref{eq:grid} with a small $\vartheta$ extends it to all $t\le T$. This is the first bound in \eqref{eq:decay}. For the second, $E_M\le3|x^M|/\sqrt S\le3|y|/\sqrt S+C$.
\end{proof}

\subsection{The tail bound}

\begin{lemma}\label{lem:tail}
For all $T\ge1$ and $\lambda\ge1$ there is $C(T,\lambda)$, independent of $M$, such that for each fixed $M\ge1$ it is e.l.\ that $\sup_{t\le T}E_M(t)^2\le C(T,\lambda)e^{-\lambda M}$.
\end{lemma}

The proof takes the rest of this subsection. We remove species $i$. Then $(Gx)_i$ is a Gaussian term plus a memory term $\gamma K\int R(t,s)x_i(s)\dd s$, where $R$ is the mean linear response of the community. We bound $R$ independently of $M$ through a closed inequality for $R$ itself. Two observations make this work. The response of a single species is damped at the rate $x_i$, and the memory force on it carries the same factor $x_i$, so it is bounded for every path, however large $x_i$ is. And $x_i(t)$ enters $R$ only through its mean over the species, which the energy inequality controls. The condition \eqref{eq:H} is used only through Lemma \ref{lem:decay}.

\paragraph{The smoothed system.} Fix $T,M\ge1$ and $\varpi\in(0,1]$. Let $\chi$ be the convolution of $\min(\cdot,M)$ with a smooth even probability density supported in $[-\varpi,\varpi]$. Then $0\le\chi'\le1$, $|\chi''|\le C/\varpi$, $|\chi-\min(\cdot,M)|\le\varpi$, and $\chi\le\min(\cdot,M)$ because $\min(\cdot,M)$ is concave. Let $x$ solve
\begin{equation}\label{eq:smooth}
 \dot x_i=x_i\bigl(r_i-x_i+K\chi((Gx)_i)\bigr)
\end{equation}
with the given start. Then $0<x_i\le R_M$. Put $g_i=(Gx)_i$ and $\chi'_i(t)=\chi'(g_i(t))$.

We write $C_M$ for constants that may depend on $M,T,\varpi$, and $C_T$ for constants that may depend on $T$, but not on $M,\varpi$; both may depend on the fixed parameters. The symbol $o(1)$ is a quantity that tends to 0 as $S\to\infty$ for fixed $T,M,\varpi$, uniformly in $r,x(0)$, in $i$ and in times up to $T$. Let $\mathcal G=\{\|G\|\le3\}$. It is e.l.\ by \eqref{eq:pq}. We write $\E[Z;\mathcal G]=\E[Z1_{\mathcal G}]$. On $\mathcal G$ we have $|x|\le R_M\sqrt S$ and $|\dot x|\le C_M\sqrt S$.

\begin{lemma}\label{lem:apriori}
There are $\bar D\ge1$ of the type $C_T$ and $\varpi_0(M,T)>0$ such that for $\varpi\le\varpi_0$ and $S\ge S_0(M,T,\varpi)$
\begin{equation}\label{eq:apriori}
 \sup_{t\le T}\E\Bigl[\frac1S\sum_ix_i(t);\mathcal G\Bigr]\le \bar D,\qquad\int_0^T\E\Bigl[\frac{|x(t)|^2}S;\mathcal G\Bigr]\dd t\le \bar D .
\end{equation}
Also $|x-x^M|\le C'\varpi\sqrt S$ on $\mathcal G$ for $t\le T$, where $C'$ depends on $M,T$ but not on $\varpi$.
\end{lemma}

\begin{proof}
For $\Delta=\log x-\log x^M$ we have $|\Delta|^{\cdot}\le(1+3K)R_M|\Delta|+K\varpi\sqrt S$ and $|x-x^M|\le R_M|\Delta|$. This gives the last claim. E.l.\ $V^0(x(0))\le CS$, since its terms are at most $b+\xs_i(\xs_i+|\log a|+|\log b|)$. By the second bound in \eqref{eq:decay}, e.l.\ $S^{-1}V^0(x^M(t))+\frac\kappa2S^{-1}\int_0^t|x^M-\xs|^2\le C(1+T)$ for $t\le T$. Each term of $V^0$ is at least $\frac12x^M_i-\xs_i\log2$, and $|\xs|^2\le CS$, e.l. So e.l.\ $S^{-1}\sum_ix^M_i$ and $S^{-1}\int_0^T|x^M|^2$ are at most $C(1+T)$. Choose $\varpi_0$ with $C'\varpi_0\le1$. The exceptional event contributes at most $C_Me^{-cS}=o(1)$.
\end{proof}

From now on $\varpi\le\varpi_0(M,T)$.

\paragraph{Response and removal.} For a vector $p$ let $D_p$ be the diagonal matrix with diagonal $p$. Let $U(t,s)$, $s\le t$, be the propagator of $L(t)=-D_{x(t)}+KD_{\chi'(t)}GD_{x(t)}$, that is, $\partial_tU=L(t)U$ and $U(s,s)=I$. It is the linearization of \eqref{eq:smooth} in the variables $\log x_i$. Put
\[Q(t,s)=D_{x(t)}U(t,s)D_{\chi'(s)},\qquad R(t,s)=S^{-1}\tr Q(t,s),\qquad\bar R(t,s)=\E[R(t,s);\mathcal G].\]
Let $G^{(i)}$ be $G$ without row and column $i$, let $x^{(i)}$ solve \eqref{eq:smooth} on $[S]\setminus\{i\}$ with $G^{(i)}$ and the same rates and starts, and let $\chi'^{(i)},L^{(i)},U^{(i)},Q^{(i)}$ and $R^{(i)}=S^{-1}\tr Q^{(i)}$ be the corresponding objects. Let $\mathsf r=(G_{ij})_{j\ne i}$ and $\mathsf c=(G_{ji})_{j\ne i}$ be row and column $i$. The pair $(\mathsf r,\mathsf c)$ is independent of $G^{(i)}$, and the pairs $(\mathsf r_j,\mathsf c_j)$ are independent with variances $1/S$ and covariance $\gamma/S$. On $\mathcal G$ all of $\|G^{(i)}\|,|\mathsf r|,|\mathsf c|$ are at most 3, and $\|L\|,\|U\|\le C_M$.

\begin{lemma}\label{lem:bilinear}
Let $p(t)\in[0,R_M]^{S-1}$ and $m(t)\in[0,1]^{S-1}$ be continuous in $t$. They may depend on all of $G$. Suppose that
\begin{equation}\label{eq:pm}
 |p(t)-x^{(i)}(t)|+|m(t)-\chi'^{(i)}(t)|\le C_M\quad\text{on }\mathcal G,\ t\le T,
\end{equation}
and let $\hat U$ be the propagator of $-D_p+KD_mG^{(i)}D_p$. Then
\[\sup_{s\le t\le T}\bigl|\mathsf r\T D_{p(t)}\hat U(t,s)D_{m(s)}\mathsf c-\gamma R^{(i)}(t,s)\bigr|1_{\mathcal G}\]
is at most $C_M$ and tends to 0 in $L^2$, at a rate that depends only on $C_M$ and the constant in \eqref{eq:pm}.
\end{lemma}

\begin{proof}
The first bound is clear. We have $\E\max_j(\mathsf r_j^2+\mathsf c_j^2)\le C\log S/S$. Let $\mathsf w^1(u,s)=U^{(i)}(u,s)D_{\chi'^{(i)}(s)}\mathsf c$ and $\mathsf w^2=G^{(i)}D_{x^{(i)}(u)}\mathsf w^1$. Given $G^{(i)}$ with $\|G^{(i)}\|\le3$, for fixed $(u,s)$ their coordinates are centred Gaussian with variance at most $C_M/S$, and they are Lipschitz in $(u,s)$ with constant $C_M\sqrt S|\mathsf c|$. A mesh of width $S^{-2}$ gives $\E\sup_{u,s}(|\mathsf w^1|_\infty^2+|\mathsf w^2|_\infty^2)\le C_M\log S/S$, where $|\cdot|_\infty$ is the maximum norm.

\emph{Replacement of $p$ and $m$.} Let $\mathsf p=p-x^{(i)}$ and $\mathsf m=m-\chi'^{(i)}$. We have $|D_{\mathsf p(t)}\mathsf r|\le C_M|\mathsf r|_\infty$ and $|D_{\mathsf m(s)}\mathsf c|\le C_M|\mathsf c|_\infty$. So we may replace the outer factors $D_{p(t)}$ and $D_{m(s)}$ by $D_{x^{(i)}(t)}$ and $D_{\chi'^{(i)}(s)}$. Next $\hat U-U^{(i)}=\int_s^t\hat U(t,u)\Delta L(u)U^{(i)}(u,s)\dd u$ with
\[\Delta L=-D_{\mathsf p}+KD_mG^{(i)}D_{\mathsf p}+KD_{\mathsf m}G^{(i)}D_{x^{(i)}},\]
so $|\Delta L\,U^{(i)}D_{\chi'^{(i)}(s)}\mathsf c|\le C_M(|\mathsf w^1|_\infty+|\mathsf w^2|_\infty)$. The total error tends to 0 in $L^2$.

\emph{The quadratic form.} Given $G^{(i)}$, $\mathsf r\T Q^{(i)}\mathsf c$ has mean $\gamma S^{-1}\tr Q^{(i)}=\gamma R^{(i)}$. It is a quadratic form in independent standard Gaussian variables with a matrix of norm at most $C_M/S$. By the Hanson-Wright inequality \cite{vershynin} it deviates from its mean by more than $\epsilon$ with probability at most $2\exp(-c_M\min(\epsilon,\epsilon^2)S)$. Both sides are Lipschitz in $(t,s)$ with constant $C_M\sqrt S(1+|\mathsf r||\mathsf c|)$. A mesh of width $S^{-2}$ gives the uniform statement in probability, and boundedness gives it in $L^2$.
\end{proof}

\begin{lemma}\label{lem:concR}
$\sup_{s\le t\le T}\bigl(|R-\bar R|+|R^{(i)}-\bar R|\bigr)(t,s)\,1_{\mathcal G}\to0$ in $L^2$, uniformly in $i$. Moreover, on $\mathcal G$ for $t\le T$
\begin{equation}\label{eq:remove}
 \Bigl(\sum_{j\ne i}|x_j-x_j^{(i)}|^2\Bigr)^{1/2}+\Bigl(\sum_{j\ne i}|\chi'_j-\chi'^{(i)}_j|^2\Bigr)^{1/2}\le C_M .
\end{equation}
\end{lemma}

\begin{proof}
Let $G_1,G_2\in\mathcal G$, with solutions $x_1,x_2$. Let $\Theta$ be the supremum over $t\le T$ of $|x_1-x_2|$ plus the norm of the difference of the vectors $\chi'$. Then
\begin{equation}\label{eq:nuclear}
 |R_{G_1}-R_{G_2}|\le C_M\bigl(S^{-1/2}\Theta+S^{-1}\|G_1-G_2\|_*\bigr)
\end{equation}
with the nuclear norm $\|\cdot\|_*$. For $U_{G_1}-U_{G_2}=\int U_{G_1}(L_{G_1}-L_{G_2})U_{G_2}$, and $L_{G_1}-L_{G_2}$ is a sum of terms $K_1D_vK_2$, where $v$ is one of the two differences, and $K_1(G_1-G_2)K_2$, with $\|K_1\|\|K_2\|\le C_M$. We have $|\tr(K_1D_vK_2)|\le C_M\sum_j|v_j|\le C_M\sqrt S|v|$. The outer factors are treated in the same way.

\emph{Concentration.} By Gronwall's lemma $\Theta\le C_M\sqrt S\|G_1-G_2\|_F$, and $\|\cdot\|_*\le\sqrt S\|\cdot\|_F$ with the Frobenius norm. So $R(t,s)$ is Lipschitz on $\mathcal G$ with constant $C_M$ in the Frobenius norm. Let $\tilde R$ be a bounded extension to all matrices with the same constant. Then $|\E\tilde R-\bar R|\le C_M\Pb(\mathcal G^c)=o(1)$. As $G$ is a linear image of a standard Gaussian vector under a map of norm at most $C/\sqrt S$, Gaussian concentration gives $\Pb(|\tilde R-\E\tilde R|>\epsilon)\le2e^{-c_M\epsilon^2S}$. All functions are Lipschitz in $(t,s)$ with constant $C_M\sqrt S$, so a mesh gives the uniform statement.

\emph{Removal.} Let $G_2$ be $G_1=G$ with row and column $i$ replaced by 0. Its solution is $x^{(i)}$ on $[S]\setminus\{i\}$, and $|R_{G_2}-R^{(i)}|\le C_M/S$. The matrix $G_1-G_2$ has rank at most 2, so its nuclear norm is at most 12. For $j\ne i$ the difference of the inputs is $(G^{(i)}(x-x^{(i)}))_j+\mathsf c_jx_i$ with $|\mathsf cx_i|\le3R_M$. Gronwall's lemma gives \eqref{eq:remove}. The coordinates $i$ of the two differences are at most $R_M+1$. So $\Theta\le C_M$, and $|R-R^{(i)}|\le C_MS^{-1/2}$ on $\mathcal G$ by \eqref{eq:nuclear}.
\end{proof}

\paragraph{One species.} Let $N_i(t)=\sum_{j\ne i}G_{ij}x_j^{(i)}(t)$. Given $G^{(i)}$, $N_i$ is a centred Gaussian process with variance $\sigma_i(t)^2=|x^{(i)}(t)|^2/S$. For fixed $s$ let $\eta_i(t)=U_{ii}(t,s)$.

\begin{lemma}\label{lem:onespecies}
There are random variables $\epsilon_i\in[0,C_M]$ on $\mathcal G$ with $\max_i\E[\epsilon_i^2;\mathcal G]\to0$ such that on $\mathcal G$, for all $s\le t\le T$ and with functions $|e_i|,|e'_i|\le\epsilon_i$,
\begin{align}
 g_i(t)&=N_i(t)+G_{ii}x_i(t)+K\int_0^t\bigl(\gamma\bar R(t,u)+e_i(t,u)\bigr)x_i(u)\dd u,\label{eq:memory}\\
 \partial_t\eta_i&=-x_i\eta_i+K\chi'_iG_{ii}x_i\eta_i+K^2\chi'_i\int_s^t\bigl(\gamma\bar R(t,u)+e'_i(t,u)\bigr)x_i(u)\eta_i(u)\dd u .\label{eq:etai}
\end{align}
\end{lemma}

\begin{proof}
For $j\ne i$ let $\delta_j=\log x_j-\log x_j^{(i)}$, $p_j=\int_0^1x_j^{(i)}e^{\theta\delta_j}\dd\theta$ and $m_j=\int_0^1\chi'\bigl((1-\theta)(G^{(i)}x^{(i)})_j+\theta g_j\bigr)\dd\theta$. So $x_j-x_j^{(i)}=p_j\delta_j$, and the difference of the capped inputs is $m_j[(G^{(i)}D_p\delta)_j+\mathsf c_jx_i]$. Hence
\[\dot\delta=(-D_p+KD_mG^{(i)}D_p)\delta+KD_m\mathsf c\,x_i,\qquad D_{p(t)}\delta(t)=K\int_0^tD_{p(t)}\hat U(t,u)D_{m(u)}\mathsf c\,x_i(u)\dd u .\]
As $p_j$ lies between $x_j^{(i)}$ and $x_j$, and $|m_j-\chi'^{(i)}_j|\le(C/\varpi)|g_j-(G^{(i)}x^{(i)})_j|$, \eqref{eq:pm} follows as \eqref{eq:remove}. Since $g_i=N_i+G_{ii}x_i+\mathsf r\T D_p\delta$, Lemmas \ref{lem:bilinear} and \ref{lem:concR} give \eqref{eq:memory}.

For \eqref{eq:etai}, column $i$ of $U(\cdot,s)$ has the entries $\eta_i$ and $\eta_j$, $j\ne i$, with $\eta_j(s)=0$. The vector $(\eta_j)_{j\ne i}$ solves the linear equation above with $p=(x_j)$, $m=(\chi'_j)$ and the source $KD_m\mathsf c\,x_i\eta_i$, and $\partial_t\eta_i=-x_i\eta_i+K\chi'_i(G_{ii}x_i\eta_i+\mathsf r\T D_p(\eta_j)_j)$. Now \eqref{eq:pm} is \eqref{eq:remove}. The supremum over $s$ in Lemma \ref{lem:bilinear} makes $\epsilon_i$ independent of $s$.
\end{proof}

\begin{lemma}\label{lem:response}
There is $\hat C$, depending on $K,T,\bar D$ only, such that $|\bar R(t,s)|\le\hat C$ for all $0\le s\le t\le T$ and $S\ge S_0(M,T,\varpi)$.
\end{lemma}

\begin{proof}
Call $i$ \emph{regular} on $\mathcal G$ if $\epsilon_i\le\frac12$ and $K|G_{ii}|\le\frac12$. The probability that $\mathcal G$ holds and $i$ is not regular is $o(1)$. By \eqref{eq:etai}, for regular $i$ and almost all $t$
\begin{equation}\label{eq:etabound}
 |\eta_i|^{\cdot}\le-\tfrac12x_i|\eta_i|+K^2\int_s^t\bigl(|\bar R(t,u)|+\tfrac12\bigr)x_i|\eta_i|(u)\dd u,\qquad|\eta_i(s)|=1 .
\end{equation}
Let $\tau=T/n$ with $64K^2\tau \bar D\le1$, where $n$ depends on $K,T,\bar D$. For $d\ge1$ let $\Pi_d$ be the supremum of $|\bar R(t,s)|$ over $t-s\le d\tau$, which is finite for each $S$, and $\tilde\Pi_d=\Pi_d+\frac12$.

\emph{One species.} Given $s$, let $I_j=[s+j\tau,s+(j+1)\tau]\cap[0,T]$, let $\mu_j$ be the supremum of $|\eta_i|$ on $I_0\cup\dots\cup I_j$, $\mu_{-1}=1$, and $A_j=\int_{I_j}x_i|\eta_i|$. We integrate \eqref{eq:etabound} from the start of $I_j$ to $t\in I_j$. The left side becomes $|\eta_i(t)|+\frac12\int x_i|\eta_i|$, and for $t\in I_j$, $u\in I_l$ we have $t-u\le(j-l+1)\tau$. So
\begin{equation}\label{eq:window}
 \mu_j\le B_j,\qquad A_j\le2B_j,\qquad B_j:=\mu_{j-1}+K^2\tau\sum_{l=0}^j\tilde\Pi_{j-l+1}A_l .
\end{equation}

\emph{From one species to $\bar R$.} We have $|R(t,s)|\le S^{-1}\sum_ix_i(t)|U_{ii}(t,s)|$. If $|U_{ii}(t,s)|\le\hat\mu_{d-1}$ for all regular $i$ on $\mathcal G$ and all $t-s\le d\tau$, with a deterministic number $\hat\mu_{d-1}$, then by \eqref{eq:apriori}
\begin{equation}\label{eq:Pd}
 \Pi_d\le \bar D\hat\mu_{d-1}+\tfrac12\qquad(S\ge S_0).
\end{equation}
Here $S_0$ is chosen once, so that $C_M\Pb(\mathcal G,\ i\text{ not regular})\le\frac12$ for all $i$. It serves all $d$.

\emph{The first window.} For $\tau'\in[0,\tau]$ let $\pi(\tau')$ be the supremum of $|\bar R(t,s)|$ over $t-s\le\tau'$. It is continuous and $\pi(0)\le \bar D$. As long as $\pi(\tau')\le3\bar D$, \eqref{eq:window} with $\tau'$ in place of $\tau$ gives $B_0\le1+K^2\tau\cdot4\bar D\cdot2B_0\le1+\frac18B_0$. So $B_0\le\frac87$, and by \eqref{eq:Pd} $\pi(\tau')\le\frac87\bar D+\frac12<2\bar D$. By continuity $\Pi_1\le2\bar D$, and we take $\hat\mu_0=\frac87$, $\hat A_0=\frac{16}7$.

\emph{The next windows.} Let $d\ge2$, and suppose that $\Pi_l$, $l<d$, and $\mu_j\le\hat\mu_j$, $A_j\le\hat A_j$, $j\le d-2$, are bounded by numbers that depend on $K,T,\bar D$ only. Put $H_d=\hat\mu_{d-2}+K^2\tau\sum_{l=1}^{d-2}\tilde\Pi_{d-l}\hat A_l$. By \eqref{eq:window}
\[B_{d-1}\le H_d+\tfrac{16}7K^2\tau\tilde\Pi_d+2K^2\tau\tilde\Pi_1B_{d-1}\le H_d+\tfrac{16}7K^2\tau\tilde\Pi_d+\tfrac18B_{d-1},\]
so $B_{d-1}\le\frac87H_d+\frac{128}{49}K^2\tau\tilde\Pi_d=:\hat\mu_{d-1}$. With \eqref{eq:Pd} and $K^2\tau\bar D\le\frac1{64}$ we get $\Pi_d\le\frac87\bar DH_d+\frac12+\frac1{24}(\Pi_d+\frac12)$, hence $\Pi_d\le2\bar DH_d+1$. This bounds $\Pi_d$, and then $\hat\mu_{d-1}$ and $\hat A_{d-1}=2\hat\mu_{d-1}$. After $n$ steps the claim follows with $\hat C=\Pi_n$.
\end{proof}

\begin{lemma}\label{lem:good}
Call $i$ \emph{tame} on $\mathcal G$ if $\epsilon_i\le1$ and $(1+K)|G_{ii}|R_M\le1$. For $S\ge S_0$, on $\mathcal G$, for tame $i$ and $t\le T$
\begin{equation}\label{eq:tame}
 g_i(t)\le|N_i(t)|+C_T(1+Z_i),\qquad Z_i=\int_0^T|N_i(s)|\dd s .
\end{equation}
There is $\bar Y_T\ge1$ of the type $C_T$ with $\E[|x(t)|^2/S;\mathcal G]\le\bar Y_T$ for $t\le T$, $S\ge S_0$, and the probability that $\|G^{(i)}\|\le3$ and $\sup_{t\le T}\sigma_i(t)^2>2\bar Y_T$ is $o(1)$.
\end{lemma}

\begin{proof}
Let $\mathsf X_i(t)=\int_0^tx_i$. By \eqref{eq:memory} and Lemma \ref{lem:response} $|g_i(t)|\le|N_i(t)|+1+K(\hat C+1)\mathsf X_i(t)$. As $\chi(s)\le s_++1$,
\[\log x_i(t)+\mathsf X_i(t)\le|\log b|+(R_0+2K)T+KZ_i+K^2(\hat C+1)\int_0^tX_i=:\Psi(t),\]
and $\Psi$ is nondecreasing. If $x_i(t)\ge1$, then $\mathsf X_i(t)\le\Psi(t)$. If $x_i(t)<1$, let $s<t$ be the last time with $x_i(s)=1$. Then $\mathsf X_i(t)\le \mathsf X_i(s)+T\le\Psi(t)+T$. If there is no such $s$, $\mathsf X_i(t)\le T$. Gronwall's lemma gives $\mathsf X_i\le C_T(1+Z_i)$, and \eqref{eq:tame} follows.

Let $\mathsf y=|x|^2/S$ and $\bar{\mathsf y}(t)=\E[\mathsf y(t);\mathcal G]$. On $\mathcal G$ the function $\mathsf y$ is Lipschitz with constant $C_M$ in the Frobenius norm and in $t$, so $\sup_t|\mathsf y-\bar{\mathsf y}|1_{\mathcal G}\to0$ in $L^2$ as in the proof of Lemma \ref{lem:concR}, and $|\sigma_i^2-\mathsf y|\le C_MS^{-1/2}$ on $\mathcal G$ by \eqref{eq:remove}. As $\sigma_i\le R_M$ and $\mathcal G$ is e.l.,
\begin{equation}\label{eq:sigma}
 \sup_{t\le T}|\sigma_i^2-\bar{\mathsf y}|\,1\{\|G^{(i)}\|\le3\}\to0\quad\text{in every }L^p,\ p<\infty,\text{ uniformly in }i .
\end{equation}
So the last claim follows from the bound on $\bar{\mathsf y}$. Since $2s^2(k-s)\le k^3$ for $s,k\ge0$,
\[\dot{\mathsf y}\le2(R_0+K)\mathsf y+\frac{K^3}S\sum_{i\text{ tame}}(g_i)_+^3+\frac{C_M}S\#\{i\text{ not tame}\}.\]
Given $G^{(i)}$, $N_i$ is Gaussian, and $1_{\mathcal G}\le1\{\|G^{(i)}\|\le3\}$. By \eqref{eq:sigma} $\E[|N_i(t)|^3;\mathcal G]\le C\bar{\mathsf y}(t)^{3/2}+o(1)$, and by Minkowski's inequality and \eqref{eq:apriori} $\E[Z_i^3;\mathcal G]^{1/3}\le C(T\bar D)^{1/2}+o(1)$. With \eqref{eq:tame}, $\dot{\bar{\mathsf y}}\le C_T(1+\bar{\mathsf y}^{3/2})$ for $S\ge S_0$, so $(\log(1+\bar{\mathsf y}))^{\cdot}\le C_T(1+(1+\bar{\mathsf y})^{1/2})$. By \eqref{eq:apriori} the integral of the right side over $[0,T]$ is bounded by a constant of the type $C_T$. As $\bar{\mathsf y}(0)\le b^2$, the claim follows.
\end{proof}

\begin{proof}[Proof of Lemma \ref{lem:tail}]
We now call $i$ tame if in addition $\sup_{t\le T}\sigma_i(t)^2\le2\bar Y_T$. The probability that $\mathcal G$ holds and $i$ is not tame is still $o(1)$.

\emph{The mean.} The added condition depends on $G^{(i)}$ only, and given $G^{(i)}$ the process $N_i$ is Gaussian. By \eqref{eq:tame} and the inequalities of Cauchy-Schwarz and Jensen
\[\E\bigl[e^{\lambda g_i(t)}1\{i\text{ tame}\};\mathcal G\bigr]\le C_1(T,\lambda),\]
independent of $M,\varpi$. As $(s-M)_+^2\le2\lambda^{-2}e^{\lambda(s-M)}$, the contribution of the tame species to $\E[S^{-1}\sum_i(g_i-M)_+^2;\mathcal G]$ is at most $2C_1(T,\lambda)e^{-\lambda M}$. On $\mathcal G$ we have $|g_i|\le|N_i|+C_M$ by \eqref{eq:memory}, so $g_i$ has a fourth moment of at most $C_M$ there, and the other species contribute $o(1)$. Let $\mathsf F(t)=S^{-1/2}|(Gx(t)-M)_+|$. For $S\ge S_0$ we have $\E[\mathsf F(t)^2;\mathcal G]\le3C_1(T,\lambda)e^{-\lambda M}$ for $t\le T$.

\emph{Concentration.} On $\mathcal G$ the function $\mathsf F(t)$ is Lipschitz with constant $C_M$ in the Frobenius norm and in $t$. Gaussian concentration with deviation $\frac14e^{-\lambda M/2}$, for an extension as in the proof of Lemma \ref{lem:concR}, and a finite mesh of $[0,T]$ give, e.l.,
\[\sup_{t\le T}\mathsf F(t)\le\bigl((3C_1(T,\lambda))^{1/2}+1\bigr)e^{-\lambda M/2} .\]

\emph{Return to $x^M$.} By Lemma \ref{lem:apriori} $E_M(t)\le\mathsf F(t)+3C'\varpi$ on $\mathcal G$. Choose $\varpi$, depending on $M,T,\lambda$, with $3C'\varpi\le e^{-\lambda M/2}$.
\end{proof}

\subsection{From the capped system to the true one}

\begin{lemma}\label{lem:T1}
For $\delta_1\in(0,1]$ there are $T_1\ge1$ and $M_0$, depending on $\delta_1$, such that for each fixed $M\ge M_0$ e.l.\ $V^0(x^M(T_1))\le\delta_1 S$, $V^0(x^M(t))+\sum_ix_i^M(t)\le CS$ for $t\le T_1$, and $\int_0^{T_1}|x^M|^2\dd t\le C_{T_1}S$.
\end{lemma}

\begin{proof}
Let $T\ge1$. Take $M_0(T,\delta_1)$ large and then $\varepsilon$ small, so that by Lemma \ref{lem:tail} with $\lambda=1$, for each $M\ge M_0$ e.l.\ $T(C\sup_{t\le T}E_M+\varepsilon)\le\delta_1/2$ and $T\sup_{t\le T}E_M^2\le1$. E.l.\ $V^0(x(0))\le C_1S$. By \eqref{eq:decay} $V^0(x^M(t))\le V^0(x^M(s))+\delta_1 S/2$ for $s\le t\le T$, and $\int_0^T|y|^2\le C_2'S$ with $C_2'=(C_1+1)/\kappa$, which does not depend on $T,M$. For $i\in A$, $(\log x^M_i)^{\cdot}=-y_i+K(Gy)_i-K((Gx^M)_i-M)_+$. So $L_i(t)=\log x_i^M(t)-\log x_i(0)$ satisfies $\sum_{i\in A}L_i(t)^2\le CtS$. As in the proof of Lemma \ref{lem:time}
\[V^0(x^M(t))\le C\sqrt S\,|y(t)|(1+t)^{1/2}\qquad(t\le T).\]
Let $T=2^{j_0+1}$. One of the intervals $[2^j,2^{j+1}]$, $0\le j\le j_0$, has $\int|y|^2\le C_2'S/(j_0+1)$ and contains a $t$ with $|y(t)|^2\le C_2'S2^{-j}/(j_0+1)$. So $V^0(x^M(t))\le C'(j_0+1)^{-1/2}S$ with $C'$ independent of $T,M$. Choose $j_0$ with $C'(j_0+1)^{-1/2}\le\delta_1/2$ and $T_1=2^{j_0+1}$. The bound for $\sum_ix_i^M$ follows from that for $V^0$.
\end{proof}

\begin{lemma}\label{lem:compare}
Let $\delta_1$ and $T=T_1(\delta_1)$ be as in Lemma \ref{lem:T1}, and $\varepsilon>0$. There are $M\ge M_0$ and $\varepsilon_0>0$, depending on $\delta_1,\varepsilon$, such that e.l.\ for all $(B,\rt,X(0))$ with \eqref{eq:data} the solution $X$ of \eqref{eq:B} from $X(0)$ exists on $[0,T]$, and for $t\le T$
\[|V^0(X(t))-V^0(x^M(t))|\le\varepsilon S,\qquad|\log X(t)|^2\le C_TS,\qquad\sum_iX_i(t)\le C_TS .\]
\end{lemma}

\begin{proof}
E.l.\ $\|G\|\le3$, and there is $\eta=\eta(K)>0$ with $\|KG_{JJ}\|\le\frac18$ for all $|J|\le\eta S$. This follows from \eqref{eq:pq}, $\E\|\Gamma_{JJ}\|\le2\sqrt{|J|/S}$, Gaussian concentration and a union bound. For $\varepsilon_0\le\frac18$ then $\|B_{JJ}\|\le\frac14$ and $\|B\|\le C$. Put $\bar x=x^M$, $\mathsf d_i=X_i-\bar x_i$, $\ell_i=\log(X_i/\bar x_i)$ and $\beta_i=\bar x_i(e^{\ell_i}-1-\ell_i)\ge0$. Then
\begin{equation}\label{eq:rel}
 \dot\ell=-\mathsf d+B\mathsf d+\mathsf q,\quad\mathsf q=K(G\bar x-M)_++(B-KG)\bar x+\rt-r,\quad\dot\beta_i=\mathsf d_i\dot\ell_i+\frac{\dot{\bar x}_i}{\bar x_i}\beta_i,\quad\frac{\dot{\bar x}_i}{\bar x_i}\le R_0+KM .
\end{equation}
By Lemma \ref{lem:T1} $\int_0^T|\mathsf q|^2\le C(T\sup_{t\le T}E_M^2+C_T\varepsilon_0^2)S$. As $\beta_i\le \mathsf d_i\ell_i$, $\sum_i\beta_i(0)\le\varepsilon_0^2S$. The constants $C,C_3$ below do not depend on $M$ and $T$.

Let $X$ exist on $[0,t]$, let $J=\{i:\sup_{s\le t}\ell_i(s)\ge1\}$, $J^c=[S]\setminus J$, and suppose $|J|\le\eta S$. For $s\le t$, \eqref{eq:rel} and $|\mathsf d_J\cdot B_{JJ}\mathsf d_J|\le\frac14|\mathsf d_J|^2$ give
\begin{align*}
 \Bigl(\sum_{i\in J}\beta_i\Bigr)^{\cdot}&\le-\tfrac12|\mathsf d_J|^2+C|\mathsf d_{J^c}|^2+C|\mathsf q|^2+(R_0+KM)\sum_{i\in J}\beta_i,\\
 \Bigl(\sum_{i\in J^c}\beta_i\Bigr)^{\cdot}&\le\tfrac18|\mathsf d_J|^2+C|\mathsf d_{J^c}|^2+C|\mathsf q|^2+(R_0+KM)\sum_{i\in J^c}\beta_i .
\end{align*}
For $\ell\le1$ we have $(e^\ell-1)^2\le5(e^\ell-1-\ell)$, so $|\mathsf d_{J^c}|^2\le5R_M\mathsf b$ with $\mathsf b=\sum_i\beta_i$. Adding the two bounds, $\dot{\mathsf b}\le-\frac38|\mathsf d_J|^2+C_3M\mathsf b+C_3|\mathsf q|^2$, and
\begin{equation}\label{eq:gron}
 \sup_{s\le t}\mathsf b+\int_0^t|\mathsf d|^2\dd s\le\mathcal P:=C(1+T)M\,e^{C_3MT}\Bigl(\varepsilon_0^2S+\int_0^T|\mathsf q|^2\dd s\Bigr).
\end{equation}
Here $\mathcal P/S\le C_TMe^{C_3MT}\sup_{t\le T}E_M^2+C_{M,T}\varepsilon_0^2$. By Lemma \ref{lem:tail} with $\lambda=2C_3T+1$ the first term is e.l.\ at most $C_TC(T,\lambda)Me^{-C_3MT-M}$. It tends to 0 as $M\to\infty$, because neither $C_3$ nor $C(T,\lambda)$ depends on $M$. So $\mathcal P/S$ is as small as we like if first $M$ is large and then $\varepsilon_0$ is small.

While $\ell_i>0$, $\dot\ell_i\le|(B\mathsf d)_i|+|\mathsf q_i|$. So $\sum_i\sup_{s\le t}(\ell_i^+)^2\le2\varepsilon_0^2S+CT(\mathcal P+\int_0^T|\mathsf q|^2)$, and the number of $i$ with $\sup_{s\le t}\ell_i\ge\frac12$ is at most $\eta S/2$. By continuity the condition $|J|\le\eta S$, which holds at $t=0$, persists as long as $X$ exists. By \eqref{eq:gron} $\mathsf b$ bounds $X$, so $X$ exists on $[0,T]$ and \eqref{eq:gron} holds with $t=T$.

Finally $\beta_i\ge\mathsf d_i^2/(2\max(X_i,\bar x_i))$, so $(\sum|\mathsf d_i|)^2\le2\mathsf b(\sum|\mathsf d_i|+\sum\bar x_i)$ with $\sum\bar x_i\le CS$. Also $|\ell(t)|^2\le2\varepsilon_0^2S+CT(\int|\mathsf d|^2+\int|\mathsf q|^2)$, and $V^0(X)-V^0(\bar x)=\sum_i\mathsf d_i-\sum_{i\in A}\xs_i\ell_i$. This gives the first and the third bound. The second follows from $\int_0^T|X|^2\le C_TS$ and $\log X(t)-\log X(0)=\int_0^t(\rt-X+BX)\dd s$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:typical}]
Let $r_*,\varepsilon_*$ be the constants of Theorem \ref{thm:basin}, and $C_6\ge1$ the constant $C$ in its bounds. Let $r_1'=r_*/C_6$, $\delta_1=r_1'/4$, $T_1=T_1(\delta_1)$, and take $M$ and $\varepsilon_0\le\varepsilon_*$ from Lemma \ref{lem:compare} with $\varepsilon=r_1'/4$. Then e.l.\ $V^0(X(T_1))\le r_1'S/2$ for all data \eqref{eq:data}.

\emph{Change of the equilibrium.} Let $\tilde x^*=\xs(B,\rt)$. For $h(\xi,s)=\xi-s-s\log(\xi/s)$ and $h(\xi,0)=\xi$, with $0\log0=0$, so that species which change between present and absent are included,
\[h(\xi,s')-h(\xi,s)=(s-s')(1+\log\xi)+s'\log s'-s\log s,\quad|s'\log s'-s\log s|\le C|s'-s|^{1/2}(1+s+s').\]
By Theorem \ref{thm:basin} $|\tilde x^*-\xs|\le C\varepsilon_0\sqrt S$. With Lemma \ref{lem:compare} and the Cauchy-Schwarz inequality, for $t\le T_1$,
\[|V(X(t))-V^0(X(t))|\le|\tilde x^*-\xs|\bigl(\sqrt S+|\log X(t)|\bigr)+C\bigl(\sqrt S|\tilde x^*-\xs|\bigr)^{1/2}\sqrt S\le C_{T_1}\bigl(\varepsilon_0+\varepsilon_0^{1/2}\bigr)S .\]
After decreasing $\varepsilon_0$ this is at most $r_1'S/2$. So $V(X(T_1))\le r_1'S$. By Theorem \ref{thm:basin} the solution is global and converges to $\tilde x^*$, and $V(X(s))\le r_*S$ for all $s\ge T_1$. The numbers $T_1,M,\varepsilon_0$ are now fixed. Let $\mathsf f(s)=V(X(s))/S$, $y=X-\tilde x^*$ and $\mathsf I(s)=S^{-1}\int_s^\infty|y|^2$. Theorem \ref{thm:basin} gives
\begin{equation}\label{eq:fI}
 \mathsf I(s)\le C_6\mathsf f(s),\qquad\mathsf f(t)\le C_6\mathsf f(s)\qquad(t\ge s\ge T_1).
\end{equation}

\emph{The rate.} The first part of the proof of Lemma \ref{lem:time}, started at $T_1$, whose assumptions hold because $|\log X(T_1)|^2\le CS$ by Lemma \ref{lem:compare} and $\mathsf I(T_1)\le C$ by \eqref{eq:fI}, gives $\mathsf f(s)^2\le C(1+s)|y(s)|^2/S$ for $s\ge T_1$. So $-\mathsf I'(s)=|y(s)|^2/S\ge c\,\mathsf f(s)^2/(1+s)\ge c\,\mathsf I(s)^2/(1+s)$, and $\mathsf I(s)\le C/\log\frac{1+s}{1+T_1}$. For $\sqrt t\ge(2+T_1)^2$, \eqref{eq:fI} gives
\[c\,\mathsf f(t)^2\int_{\sqrt t}^t\frac{\mathrm ds}{1+s}\le\int_{\sqrt t}^t\frac{C\,\mathsf f(s)^2}{1+s}\dd s\le C\,\mathsf I(\sqrt t)\le\frac C{\log t} .\]
The integral on the left is at least $c\log t$, so $\mathsf f(t)\le C/\log t$. For smaller $t$ all quantities are at most $CS$, by Lemmas \ref{lem:T1} and \ref{lem:compare} for $t\le T_1$ and by \eqref{eq:fI} for $t\ge T_1$. With $\mathsf I\le C_6\mathsf f$ from \eqref{eq:fI} this is \eqref{eq:rate}. Finitely many e.l.\ events were used. They depend on $G,r,x(0)$ only.
\end{proof}

Corollary \ref{cor:typical} follows from Theorem \ref{thm:typical} and the union bound.

\subsection{Proof of Theorem \ref{thm:larger}}

In this subsection we do not assume \eqref{eq:H}, and $\cK$ is the set of all laws on $[0,R_0]$ with $\int\rho^2\dd\nu\ge m_0$. The condition \eqref{eq:H} was used only through Lemma \ref{lem:decay}. So it suffices to prove \eqref{eq:decay} under \eqref{eq:S}, with some $\kappa>0$ that depends only on $\gamma,K,R_0,m_0$. The variables $\mathsf x,\mathsf w,\mathsf h$ and the number $m_{\mathsf x}$ are those before Theorem \ref{thm:larger}, and $C,c$ do not depend on $\ell,\tau$. Let $\beta_*=K^2\alpha_*$ and $\mathsf t=\mathsf h-\mathsf w+\mu\mathsf x$. Then
\begin{equation}\label{eq:Psi}
 \Psi_{\lambda,\mu}(\mathsf x,\mathsf w,\mathsf h)=\frac{\mathsf t^2-(\mathsf t+\lambda\mathsf x)_-^2}{2\lambda}\ \text{ if }\mathsf x>0,\qquad \Psi_{\lambda,\mu}(\mathsf x,\mathsf w,\mathsf h)=\frac{(\mathsf h-\mathsf w)_+^2}{2\lambda}\ \text{ if }\mathsf x=0 .
\end{equation}

\begin{lemma}\label{lem:ends}
Let $0<K<\sqrt2/(1+\gamma)$. There are $0<\ell_0<\ell_1$ and $c_1>0$ such that $\mathfrak D_{\lambda,0}(\nu,\ell,\tau)\le-c_1$ for all $\nu\in\cK$ and $\tau\in[-1,1]$, with $\lambda=\bar\gamma\sqrt{\beta_*(\nu)}$ if $\ell\le\ell_0$ and with $\lambda=\bar\gamma K/\sqrt2$ if $\ell\ge\ell_1$.
\end{lemma}

\begin{proof}
Write $\mathsf h=\bar\gamma K\ell\,\mathsf m$ with $\mathsf m=\tau\mathsf n+\sqrt{1-\tau^2}\,\mathsf n'$.

\emph{Small $\ell$.} By \eqref{eq:Psi} $\Psi_{\lambda,0}\le\mathsf h^2/(2\lambda)$ if $\mathsf Y>0$, and $\Psi_{\lambda,0}\le\mathsf h^21\{\mathsf w<\mathsf h\}/(2\lambda)$ if $\mathsf Y\le0$. For $s\ge0$ we have $\E[(\mathsf n^2-1)1\{\mathsf n>-s\}]=-s\varphi(s)\le0$ with the normal density $\varphi$. So $\E[\mathsf m^21\{\mathsf Y>0\}]=\alpha_*+\tau^2\E[(\mathsf n^2-1)1\{\mathsf Y>0\}]\le\alpha_*$. For $N>0$
\[\E[\mathsf m^21\{\mathsf Y\le0,\ \mathsf w<\mathsf h\}]\le N^2\,\Pb(|\mathsf Y|\le\bar\gamma K\ell N)+\E[\mathsf m^21\{|\mathsf m|>N\}] .\]
The density of $\mathsf Y$ is at most $(2\pi v_*)^{-1/2}\le C$, so the right side tends to 0, uniformly, if first $\ell\to0$ and then $N\to\infty$. Hence $\mathfrak D_{\lambda,0}\le-1+\frac\lambda2+\frac{\bar\gamma^2\beta_*}{2\lambda}+o(1)=-1+\bar\gamma\sqrt{\beta_*}+o(1)$, and $\max_{\cK}\bar\gamma^2\beta_*<1$ by \cite[Lemma 16]{one}.

\emph{Large $\ell$.} For $\mathsf x>0$ we have $\mathsf h^2-(\mathsf h+\lambda\mathsf x)_-^2\le\mathsf h_+^2+2\lambda\mathsf x\mathsf h_-$. So $\E\Psi_{\lambda,0}\le\E\mathsf h_+^2/(2\lambda)+\E\mathsf x|\mathsf h|\le\bar\gamma^2K^2\ell^2/(4\lambda)+C\ell$, and $\mathfrak D_{\lambda,0}\le-1+\frac\lambda2+\frac{\bar\gamma^2K^2}{4\lambda}+\frac C\ell=-1+\frac{\bar\gamma K}{\sqrt2}+\frac C\ell$.
\end{proof}

\begin{lemma}\label{lem:finite}
Under \eqref{eq:S} there are $\kappa>0$ and a finite set $\mathcal L$ of pairs $(\lambda,\mu)$ such that
\[\min_{\mathcal L}\mathfrak D_{\lambda,\mu}(\nu,\ell,\tau)\le-4\kappa\]
for all $\nu\in\cK$, $\ell>0$ and $\tau\in[-1,1]$ with $m_{\mathsf x}+\tau\ell\ge0$.
\end{lemma}

\begin{proof}
For $\ell\notin(\ell_0,\ell_1)$ use Lemma \ref{lem:ends}. Finitely many $\lambda$ suffice, because the values of $\lambda$ there lie in a compact subset of $(0,\infty)$, and for such $\lambda$ the function $\lambda\mapsto\mathfrak D_{\lambda,0}$ is Lipschitz with a constant that does not depend on $(\nu,\ell,\tau)$: the maximizer $p$ in \eqref{eq:frakD} for $\mu=0$ satisfies $|p-\mathsf x|\le|\mathsf h|/\lambda$. The set of the remaining $(\nu,\ell,\tau)$ is compact, and for fixed $(\lambda,\mu)$ the function $\mathfrak D_{\lambda,\mu}$ is continuous there. So finitely many further pairs suffice.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:larger}]
\emph{\eqref{eq:H} implies \eqref{eq:S}.} Take $\lambda=1$ and $\mu=0$. By \eqref{eq:Psi} $\Psi_{1,0}(\mathsf x,\mathsf w,\mathsf h)=\frac12\mathsf Q(\mathsf x-\mathsf w+\mathsf h,\mathsf x-\mathsf w)$, and $\mathsf x-\mathsf w=s_{z_*}(\mathsf Y)$. So Lemma \ref{lem:Jz} gives $\mathfrak D_{1,0}\le-\frac12(1-\bar\gamma^2K^2(\alpha_*+\delta(z_*)))<0$.

\emph{The energy inequality.} We follow the proof of Lemma \ref{lem:decay} up to the definition of $\mathsf H(p)$ and $h=\bar\gamma K\zeta_y$, for a grid vector $p$, $y=p-x$ and a pair $(x,w)\in\cN(\varepsilon')$. Let $\ell=|y|/\sqrt S$ and $\tau=e\cdot y/|y|$, with $\tau=0$ if $y=0$. This $\tau$ is not the parameter in (N1). Then $y\cdot x=\tau\ell\sqrt S|x|$ and $\tau\ell+|x|/\sqrt S=e\cdot p/\sqrt S\ge0$. By \eqref{eq:ygy} and the definition of $\Psi_{\lambda,\mu}$, for each $(\lambda,\mu)\in\mathcal L$, up to $C\varepsilon S$,
\[\mathsf H(p)=\sum_iy_i(h_i-w_i)-|y|^2\le\sum_i\Psi_{\lambda,\mu}(x_i,w_i,h_i)+\frac\lambda2|y|^2-\mu\,y\cdot x-|y|^2 .\]
Here $x_i-w_i=s_{z_*}(r_i+\sqrt{v_S}\,\hat g_i)$. By \eqref{eq:zetalaw} the empirical law of $(r_i,\hat g_i,(\zeta_y)_i)$ is close to the law of $(\rho,\mathsf n,\mathsf h/(\bar\gamma K))$ for $\nu=\nu_S$. The function $\Psi_{\lambda,\mu}$ is locally Lipschitz with a linearly growing constant, $\mathcal L$ is finite, and $|x|/\sqrt S$ is close to $m_{\mathsf x}$. So for each $\ell_2>0$, uniformly for $\ell_2\le\ell\le C_M$,
\[S^{-1}\mathsf H(p)\le\ell^2\min_{\mathcal L}\mathfrak D_{\lambda,\mu}(\nu_S,\ell,\tau)+\varepsilon\le-3\kappa\ell^2+\varepsilon\]
if $\varepsilon'$ is small. The condition $m_{\mathsf x}+\tau\ell\ge0$ can fail here by a small amount only, and then the last bound holds by continuity. For $\ell<\ell_2$ we have $\mathsf H(p)\le|y||h|+C\varepsilon S\le C(\ell_2^2+\varepsilon)S$, because $w\cdot y=w\cdot p\ge0$. With $\ell_2$ small, depending on $\varepsilon$, and after a change of $\varepsilon$, $S^{-1}\mathsf H(p)\le-3\kappa\ell^2+\varepsilon$ holds for all $\ell$. The transfer to $(\xs,w)$, the extension to all $t\le T$ and the second bound follow as in the proof of Lemma \ref{lem:decay}. The rest of the proof of Theorem \ref{thm:typical} does not change.
\end{proof}

\section{At and above the limit}\label{sec:growth}

We prove Theorems \ref{thm:growth} and \ref{thm:time}. In this section $\gamma\in(-1,1)$, $K>0$ is arbitrary unless stated otherwise, and $0<a\le b$, $R_0,m_0>0$ are fixed. We may decrease $a$, so let $a\le1$. The rates $r\in[0,R_0]^S$ with $|r|^2\ge m_0S$ and the start $x(0)\in[a,b]^S$ are deterministic, and $\bar\gamma=1+\gamma$. The constants $C,c>0$ depend on $\gamma,K,a,b,R_0,m_0$ only. The constants in ``e.l.'' may also depend on further fixed parameters, but never on $S,r,x(0)$. The matrix $G$ is not conditioned on an equilibrium.

For $\Lambda,T\ge1$ let $\mathcal E=\mathcal E(\Lambda,T)$ be the event that the solution $x$ of \eqref{eq:lv} exists on $[0,T]$ and satisfies $|x(t)|^2\le\Lambda S$ for all $t\le T$. A solution that ceases to exist at a finite time $T^*$ satisfies $|x(t)|\to\infty$ as $t\to T^*$. So outside $\mathcal E$ there is a time $t\le T$ before the end of the solution with $|x(t)|^2>\Lambda S$, and it suffices to show that $\Pb(\mathcal E)\le Ce^{-cS}$ for $T=C_1(1+\log\Lambda)$.

\paragraph{The idea.} On $\mathcal E$ the time mean $\xi=T^{-1}\int_0^Tx\dd t$ satisfies $\xi\ge r+KG\xi$ up to a small error, and $\xi\ge0$. We test this inequality with the vector $\mathsf k=(\zeta_\xi)_+$, where $\zeta_\xi$ is the Gaussian part of $G\xi$. The memory part of $G\xi$ then enters through $\gamma\,\xi\cdot\zeta_{\mathsf k}$. As $\xi\ge0$ and $\zeta_{\mathsf k}$ is Gaussian, $\xi\cdot\zeta_{\mathsf k}\le|\xi|^2/2$ up to a small error. For $\gamma\le0$ this bounds the memory part from below, and the bound is just good enough.

\subsection{The threshold for positive correlation}

\begin{lemma}\label{lem:Kplus}
For $\gamma\in(0,1)$ the set $\mathfrak F(\gamma)$ from \eqref{eq:F} has a largest element $K_+(\gamma)$, and
\[\frac{\sqrt2}{1+\gamma}<\max_{\pi/4\le\beta\le\pi/2}\frac{\sqrt2}{1/\sin\beta+\gamma(\sin\beta-\cos\beta)}\le K_+(\gamma)<\sqrt2 .\]
\end{lemma}

\begin{proof}
\emph{Closedness.} Let $K_j\in\mathfrak F(\gamma)$, $K_j\to K\in(0,\sqrt2]$, with random variables $\mathsf p_j$. We may replace $\mathsf p_j$ by its conditional expectation given $(\mathsf n,\mathsf n')$, since all relations in \eqref{eq:F} persist. Along a subsequence $\mathsf p_j$ converges weakly in $L^2$ and $\mathsf s_j$ converges. Then $\mathsf g'_j$ converges in $L^2$, and \eqref{eq:F} passes to the limit.

\emph{Upper bound.} If $K=\sqrt2$, then $\E(\sqrt2\,\mathsf n_+)^2=1$ forces $\mathsf p=\sqrt2\,\mathsf n_+$. So $\mathsf s=1$, $\E\mathsf p\,\mathsf g'=\E\mathsf n_+^2=\frac12$, and \eqref{eq:F} reads $\frac1{\sqrt2}\ge\sqrt2\,\frac{1+\gamma}2$, which is false.

\emph{Lower bound.} For $\beta\in[\pi/4,\pi/2]$ let $\mathsf p=\sqrt2(\sin\beta\,\mathsf n_++\cos\beta\,\mathsf n_-)$. Then $\E\mathsf p^2=1$, $\E\mathsf p\,\mathsf n_+=\sin\beta/\sqrt2$, so $\mathsf s=\sin\beta$, and $\E\mathsf p\,\mathsf g'=\frac12\sin\beta(\sin\beta-\cos\beta)\ge0$. So \eqref{eq:F} holds if $K\le\sqrt2\sin\beta$ and $K\le\sqrt2/D(\beta)$ with $D(\beta)=1/\sin\beta+\gamma(\sin\beta-\cos\beta)$. The second condition implies the first. As $D(\pi/2)=1+\gamma$ and $D'(\pi/2)=\gamma>0$, we have $D(\beta)<1+\gamma$ for $\beta$ slightly below $\pi/2$.
\end{proof}

\subsection{Reduction to an adapted scheme}

For $M\ge1$ and $\varpi\in(0,1]$ let $\chi$ be the smoothed cap from \eqref{eq:smooth}: $0\le\chi'\le1$ and $\min(\cdot,M)-\varpi\le\chi\le\min(\cdot,M)$. For $\xi\ge0$, $h\in\R$ let $\mathsf l_\vartheta(\xi,h)$ be the value at time $\vartheta$ of the solution of $\dot{\mathsf y}=\mathsf y(h-\mathsf y)$, $\mathsf y(0)=\xi$. For $T/\vartheta\in\mathbb N$ and $t_m=m\vartheta$ let
\begin{equation}\label{eq:scheme}
 \hat x(0)=x(0),\qquad\hat x_i(t_{m+1})=\mathsf l_\vartheta\bigl(\hat x_i(t_m),\,r_i+K\chi((G\hat x(t_m))_i)\bigr),\qquad\hat\xi=\frac\vartheta T\sum_{0\le m<T/\vartheta}\hat x(t_m).
\end{equation}
Then $0<\hat x_i\le R_M$, and $\hat x(t_m)$ is a function of $x(0),r$ and $G\hat x(t_0),\dots,G\hat x(t_{m-1})$.

\begin{lemma}\label{lem:reduction}
For $\Lambda,T\ge1$ and $\varepsilon>0$ there are $M,\varpi,\vartheta$, which do not depend on $S,r,x(0)$, such that the event that $\mathcal E(\Lambda,T)$ occurs and $|\xi-\hat\xi|>\varepsilon\sqrt S$ has probability at most $Ce^{-cS}$. Here $C,c$ depend also on $\Lambda,T,\varepsilon$.
\end{lemma}

\begin{proof}
Let $\mathcal G=\{\|G\|\le3\}$, which holds e.l.\ by \eqref{eq:pq}, and $R=\sqrt\Lambda+b+1$. In this proof $C_T$ denotes constants that may depend on $T$ and $\Lambda$, but not on $M,\varpi$, and $C_M$ constants that may depend on $M,\varpi$ too.

\emph{An auxiliary system.} For a function $\varkappa$ of time with values in $\{1,2+3K\}$ let
\begin{equation}\label{eq:aux}
 \dot{\tilde x}_i=\tilde x_i\bigl(r_i-\varkappa(t)\tilde x_i+K\chi((G\tilde x)_i)\bigr),\qquad\tilde x(0)=x(0).
\end{equation}
As $\varkappa\ge1$, $0<\tilde x_i\le R_M$. Take a finite mesh of $[0,T]$, so fine, depending on $M$, that $|\tilde x|^2/S$ changes by at most 1 on $\mathcal G$ within each mesh interval. Let $\mathsf Y(t)=\E[|\tilde x(t)|^2/S;\mathcal G]$. Put $\varkappa=1$ up to the first mesh time $\tau$ with $\mathsf Y(\tau)>2R^2$, and $\varkappa=2+3K$ after $\tau$. If there is no such mesh time, $\tau=T$. As $\mathsf Y(0)\le b^2$, $\tau>0$. So $\varkappa$ and $\tau$ are deterministic. They depend on $S,r,x(0),M,\varpi$.

\emph{A priori bound.} As $\chi(s)\le s$, on $\mathcal G$ we have $(\sum_i\tilde x_i)^{\cdot}\le R_0\sum_i\tilde x_i-(\varkappa-3K)|\tilde x|^2$. Before $\tau$ $\mathsf Y\le2R^2+1$, and after $\tau$ $\varkappa-3K=2$. So the function $\mathsf E(t)=\E[S^{-1}\sum_i\tilde x_i(t);\mathcal G]$ satisfies $\dot{\mathsf E}\le R_0\mathsf E+3K(2R^2+1)$, and $\dot{\mathsf E}\le R_0\mathsf E-2\mathsf Y$ after $\tau$. Hence
\begin{equation}\label{eq:apriori2}
 \sup_{t\le T}\E\Bigl[\frac1S\sum_i\tilde x_i(t);\mathcal G\Bigr]\le\bar D,\qquad\int_0^T\E\Bigl[\frac{|\tilde x(t)|^2}S;\mathcal G\Bigr]\dd t\le\bar D
\end{equation}
with a constant $\bar D\ge1$ of the type $C_T$. This is \eqref{eq:apriori} for the system \eqref{eq:aux}.

\emph{Tail bound.} For each $\lambda\ge1$ there is $C(\lambda)$ of the type $C_T$ such that for fixed $M,\varpi$, e.l.,
\begin{equation}\label{eq:tail2}
 \sup_{t\le T}S^{-1}\bigl|(G\tilde x(t)-M)_+\bigr|^2\le C(\lambda)e^{-\lambda M}.
\end{equation}
This follows from the proof of Lemma \ref{lem:tail}. There the assumptions $K<\sqrt2/(1+\gamma)$ and \eqref{eq:H}, and the condition $\varpi\le\varpi_0$, enter only through \eqref{eq:apriori}, for which we now have \eqref{eq:apriori2}, and through the return to $x^M$, which is not needed. The coefficient $\varkappa$ is deterministic, so it is the same for all matrices and for the systems with one species removed. It changes the following. In $L(t)$ the term $-D_x$ becomes $-\varkappa D_x$, and the same change occurs in $\hat U$, in $\Delta L$ and in the equation for $\delta$ in the proof of Lemma \ref{lem:onespecies}. The norms of these matrices are still at most $C_M$, and a jump of $\varkappa$ does no harm, since all functions stay Lipschitz in time. In \eqref{eq:etai} the first term becomes $-\varkappa x_i\eta_i$, and \eqref{eq:etabound} remains true because $\varkappa\ge1$. In the proof of Lemma \ref{lem:good} we use $\int x_i\le\int\varkappa x_i$ and $-\varkappa x_i^3\le-x_i^3$.

\emph{Comparison up to $\tau$.} On $\mathcal E\cap\mathcal G$ let $\mathsf d=x-\tilde x$, $\ell_i=\log(x_i/\tilde x_i)$, $\mathsf b=\sum_i\tilde x_i(e^{\ell_i}-1-\ell_i)\ge0$ and $\mathsf q=G\tilde x-\chi(G\tilde x)$. Then $0\le\mathsf q_i\le((G\tilde x)_i-M)_++\varpi$. For $t\le\tau$ we have $\varkappa=1$ and $\dot\ell=-\mathsf d+KG\mathsf d+K\mathsf q$, and as in \eqref{eq:rel}
\[\dot{\mathsf b}\le-|\mathsf d|^2+K\mathsf d\cdot G\mathsf d+K\mathsf d\cdot\mathsf q+(R_0+KM)\mathsf b .\]
By Gaussian concentration, as in the proof of Lemma \ref{lem:tail}, e.l.\ $\bigl||\tilde x(t)|^2/S-\mathsf Y(t)\bigr|\le\frac1{10}$ for all $t\le T$. So $|\tilde x|^2\le(2R^2+2)S$ up to $\tau$. Let $\eta_0$ be the number $\eta$ from the proof of Lemma \ref{lem:compare}: e.l.\ $\|KG_{JJ}\|\le\frac18$ for all $|J|\le\eta_0 S$. This holds for every $K>0$. For $N\ge1$ let $J$ be the set of all $i$ with $x_i>N$ or $\tilde x_i>N$ at the given time. Then $|J|\le(\Lambda+2R^2+2)S/N^2\le\eta_0 S$ if $N$, depending on $\Lambda$, is large. For $i\notin J$ the $i$-th term of $\mathsf b$ is at least $\mathsf d_i^2/(2N)$. Hence
\[K\mathsf d\cdot G\mathsf d\le\tfrac18|\mathsf d_J|^2+6K|\mathsf d_J||\mathsf d_{J^c}|+3K|\mathsf d_{J^c}|^2\le\tfrac14|\mathsf d|^2+C_N\mathsf b .\]
With $K\mathsf d\cdot\mathsf q\le\frac14|\mathsf d|^2+K^2|\mathsf q|^2$, $\mathsf b(0)=0$, \eqref{eq:tail2} for $\lambda=KT+1$ and Gronwall's lemma, e.l.\ on $\mathcal E$ for $t\le\tau$
\begin{equation}\label{eq:cmp2}
 \mathsf b(t)+\tfrac12\int_0^t|\mathsf d|^2\dd s\le2K^2T\,e^{(C_N+R_0+KM)T}\bigl(C(\lambda)e^{-\lambda M}+\varpi^2\bigr)S\le\frac{c_2S}{1+M} .
\end{equation}
Here $c_2>0$ is given, and the last bound holds if first $M$ is large and then $\varpi$ is small, because $C_N$ and $C(\lambda)$ do not depend on $M,\varpi$.

\emph{The case $\tau<T$.} Suppose that $\mathcal E$ and the e.l.\ events above occur for some $G$. As $\mathsf Y(\tau)>2R^2$ and $R\ge1$, $|\tilde x(\tau)|^2\ge1.9R^2S$. As $(|\tilde x|^2)^{\cdot}\le2(R_0+KM)|\tilde x|^2$ and $|\tilde x(0)|^2\le R^2S$, there is a constant $c_3>0$, which depends on $K,R_0$ only, with $|\tilde x|^2\ge1.8R^2S$ on $[\tau-\frac{c_3}{1+M},\tau]\subset[0,\tau]$. There $|\mathsf d|\ge(\sqrt{1.8}-1)R\sqrt S\ge0.3R\sqrt S$, because $|x|\le R\sqrt S$. So $\int_0^\tau|\mathsf d|^2\ge0.09\,c_3S/(1+M)$. This contradicts \eqref{eq:cmp2} if $2c_2<0.09\,c_3$. So in this case $\mathcal E$ lies in the union of the exceptional events, and $\Pb(\mathcal E)\le Ce^{-cS}$.

\emph{The case $\tau=T$.} Now $\varkappa=1$ on $[0,T]$, and \eqref{eq:cmp2} holds up to $T$. As in \eqref{eq:grid}, $|\tilde x(t)-\hat x(t_m)|\le C_M\vartheta\sqrt S$ on $\mathcal G$ for $t\in[t_m,t_{m+1}]$. By the Cauchy-Schwarz inequality, e.l.\ on $\mathcal E$,
\[|\xi-\hat\xi|\le\Bigl(\frac1T\int_0^T|\mathsf d|^2\dd t\Bigr)^{1/2}+C_M\vartheta\sqrt S\le\bigl(\sqrt{2c_2}+C_M\vartheta\bigr)\sqrt S .\]
Choose $c_2$, then $M$, then $\varpi$, and then $\vartheta$. All constants are uniform in $S,r,x(0)$.
\end{proof}

\subsection{Adapted vectors without conditioning}

Fix $n\in\mathbb N$ and $R>0$. Let $p^1,\dots,p^n$ be random vectors in $\R^S$ with $|p^j|\le R\sqrt S$ such that $p^j$ is a Borel function of $r,x(0)$, of $Gp^1,\dots,Gp^{j-1}$ and of auxiliary random variables that are independent of $G$. Define orthonormal vectors $\mathsf e^1,\dots,\mathsf e^n$ from $p^1,\dots,p^n$ as before Lemma \ref{lem:adaptedcorr}, now without $\mathsf e^0$.

\begin{lemma}\label{lem:free}
Let $S\ge n+2$. On an extension of the probability space there are vectors $\theta^1,\dots,\theta^n$ such that $\sqrt S\theta^1,\dots,\sqrt S\theta^n$ are independent $N(0,I_S)$ vectors, $\theta^j$ is a function of $G\mathsf e^1,\dots,G\mathsf e^j$ and of auxiliary variables independent of $G$, and for each $\varepsilon>0$ e.l.\ for $1\le j\le n$
\begin{equation}\label{eq:free}
 \Bigl|G\mathsf e^j-\theta^j-\gamma\sum_{l<j}(\theta^l\cdot\mathsf e^j)\mathsf e^l\Bigr|\le\varepsilon,\qquad|\theta^j\cdot\mathsf e^l|\le\varepsilon\quad(1\le l\le j).
\end{equation}
\end{lemma}

\begin{proof}
This is the proof of Lemma \ref{lem:adaptedcorr} without the terms that come from $e$ and $\zeta$. Let $\mathcal F_j$ be generated by $G\mathsf e^1,\dots,G\mathsf e^j$ and the auxiliary variables used so far, and let $P_j$ be the projector on the complement of $\operatorname{span}(\mathsf e^1,\dots,\mathsf e^j)$. Given $\mathcal F_j$, the matrix $P_jGP_j$ has the law of $P_jG'P_j$ with a fresh elliptic matrix $G'$, and $P_jG\T\mathsf e^l=\gamma P_jG\mathsf e^l+((1-\gamma^2)/S)^{1/2}P_j\mathsf n^l$ for $l\le j$, with $N(0,I)$ vectors $\mathsf n^l$, where the matrix and the $P_j\mathsf n^l$ are independent. For $j=0$ this is clear. For the step let $\mathsf e=\mathsf e^{j+1}$, which is fixed given $\mathcal F_j$ and lies in the range of $P_j$. The new information $G\mathsf e$ is a function of $P_jG\mathsf e$ and of the numbers $\mathsf e^l\cdot G\mathsf e=(P_jG\T\mathsf e^l)\cdot\mathsf e$, $l\le j$, and the step is the same as there. Given $\mathcal F_j$, $P_jG\mathsf e$ is centred Gaussian with covariance $(P_j+\gamma\mathsf e\mathsf e\T)/S$. With a fresh $N(0,I)$ vector $\mathsf m^{j+1}$ put
\[\theta^{j+1}=P_jG\mathsf e-\bigl(1-\bar\gamma^{-1/2}\bigr)(\mathsf e\cdot G\mathsf e)\mathsf e+S^{-1/2}(I-P_j)\mathsf m^{j+1}.\]
Given $\mathcal F_j$, $\sqrt S\theta^{j+1}$ is $N(0,I)$. This gives the independence and the second bound in \eqref{eq:free}. Up to small errors, e.l., $P_jG\mathsf e$ is $\theta^{j+1}$, $\mathsf e^l\cdot G\mathsf e$ is $\gamma G\mathsf e^l\cdot\mathsf e$, and by induction $G\mathsf e^l\cdot\mathsf e$ is $\theta^l\cdot\mathsf e$, since $G\mathsf e^l$ is $\theta^l$ plus a combination of $\mathsf e^1,\dots,\mathsf e^{l-1}$. As $G\mathsf e=P_jG\mathsf e+\sum_{l\le j}(\mathsf e^l\cdot G\mathsf e)\mathsf e^l$, this is the first bound.
\end{proof}

For $p\in\operatorname{span}(\mathsf e^1,\dots,\mathsf e^n)$ put
\[\zeta_p=\sum_l(p\cdot\mathsf e^l)\theta^l,\qquad\mathsf{mem}_p=\sum_l(p\cdot\theta^l)\mathsf e^l .\]
Both are linear in $p$.

\begin{lemma}\label{lem:pair}
For each $\varepsilon>0$ it is e.l.\ that for all $p,p'\in\operatorname{span}(\mathsf e^1,\dots,\mathsf e^n)$ of norm at most $R\sqrt S$
\begin{gather}
 |Gp-\zeta_p-\gamma\,\mathsf{mem}_p|\le\varepsilon\sqrt S,\qquad p'\cdot\mathsf{mem}_p=p\cdot\zeta_{p'},\label{eq:pair}\\
 W_2\bigl(\operatorname{emp}(r_i,x_i(0),(\zeta_p)_i,(\zeta_{p'})_i),\ \operatorname{emp}(r_i,x_i(0))\otimes N(0,\Sigma)\bigr)\le\varepsilon,\label{eq:pairlaw}
\end{gather}
where $\Sigma$ is the Gram matrix of $(p,p')$ divided by $S$. The same holds for any fixed number of vectors in place of two.
\end{lemma}

\begin{proof}
Let $p=\sum_jc_j\mathsf e^j$. By \eqref{eq:free}, up to $C_n\varepsilon\sqrt S$, $Gp=\zeta_p+\gamma\sum_l\sum_{j>l}c_j(\theta^l\cdot\mathsf e^j)\mathsf e^l$, and the terms with $j\le l$, which are missing in comparison with $\mathsf{mem}_p$, are small by the second bound in \eqref{eq:free}. The second relation in \eqref{eq:pair} is an identity: $p'\cdot\mathsf{mem}_p=\sum_l(p\cdot\theta^l)(p'\cdot\mathsf e^l)=p\cdot\zeta_{p'}$. By Lemma \ref{lem:emp}(b), applied to the compact set of all laws on $[0,R_0]\times[a,b]$, the empirical law of $(r_i,x_i(0),\sqrt S\theta^1_i,\dots,\sqrt S\theta^n_i)$ is e.l.\ close to $\operatorname{emp}(r_i,x_i(0))\otimes N(0,I_n)$. The vectors in \eqref{eq:pairlaw} are images of it under linear maps with bounded coefficients $(p\cdot\mathsf e^l)/\sqrt S$. Start with a smaller $\varepsilon$.
\end{proof}

\begin{lemma}\label{lem:positive}
Let $\gamma\ge0$, let $M,\varpi,\vartheta,T$ be fixed, and let the vectors $\hat x_k=\hat x(t_k)$, $0\le k<T/\vartheta$, be the first of the vectors $p^j$. For each $\varepsilon>0$ it is e.l.\ that there are numbers $b_{kj}\ge0$ with $|\mathsf{mem}_{\hat x_k}-\sum_{j<k}b_{kj}\hat x_j|\le\varepsilon\sqrt S$ for all $k$. Consequently there is a vector $\mathsf z\ge0$ with $|\mathsf{mem}_{\hat\xi}-\mathsf z|\le\varepsilon\sqrt S$.
\end{lemma}

\begin{proof}
All statements are e.l., and $\approx$ denotes equality up to an error of norm $\varepsilon\sqrt S$, with a small $\varepsilon$ that changes from step to step. Let the claim hold for all $j<k$, with bounded $b_{jl}$. By \eqref{eq:scheme} and \eqref{eq:pair} $G\hat x_j\approx\zeta_{\hat x_j}+\gamma\sum_{l<j}b_{jl}\hat x_l$. The map $\mathsf l_\vartheta$ is $C^1$. Its derivatives are nonnegative, and they are bounded for $\xi\in[0,R_M]$ and $h\le R_0+KM$: the derivative $\mathsf u$ of $\log\mathsf y$ with respect to $h$ satisfies $\dot{\mathsf u}=1-\mathsf y\mathsf u$, $\mathsf u(0)=0$, and the derivative of $\mathsf y$ with respect to $\xi$ is at most $e^{(R_0+KM)\vartheta}$. So $\hat x_k\approx f_k(r_i,x_i(0),(\zeta_{\hat x_0})_i,\dots,(\zeta_{\hat x_{k-1}})_i)_{i\le S}$, where $f_0=x_i(0)$ and
\[f_{j+1}=\mathsf l_\vartheta\Bigl(f_j,\,r_i+K\chi\bigl(\mathsf Z_j+\gamma\sum_{l<j}b_{jl}f_l\bigr)\Bigr)\]
as functions of $(r_i,x_i(0),\mathsf Z_0,\dots,\mathsf Z_{k-1})$. The function $f_k$ is bounded and $C^1$ with bounded derivatives. As $\mathsf l_\vartheta$ is nondecreasing in both arguments, $\chi'\ge0$, $\gamma\ge0$ and $b_{jl}\ge0$, we have $\partial f_k/\partial\mathsf Z_j\ge0$ by induction.

Let $c_{jl}=\hat x_j\cdot\mathsf e^l$, so $\zeta_{\hat x_j}=\sum_lc_{jl}\theta^l$. By Lemma \ref{lem:emp}(b), as in the proof of Lemma \ref{lem:pair}, and by Gaussian integration by parts, up to an error $\varepsilon\sqrt S$,
\[\theta^l\cdot\hat x_k=\sum_{j<k}c_{jl}b_{kj},\qquad b_{kj}:=\E\,\frac{\partial f_k}{\partial\mathsf Z_j}\ge0,\]
where the expectation is over $\operatorname{emp}(r_i,x_i(0))\otimes N(0,\Sigma)$ with the Gram matrix $\Sigma$ of $\hat x_0,\dots,\hat x_{k-1}$ divided by $S$. The approximation is uniform over bounded coefficients $c_{jl}/\sqrt S$ and $b_{jl}$. Therefore $\mathsf{mem}_{\hat x_k}=\sum_l(\theta^l\cdot\hat x_k)\mathsf e^l\approx\sum_{j<k}b_{kj}\sum_lc_{jl}\mathsf e^l=\sum_{j<k}b_{kj}\hat x_j$. The last claim follows because $\mathsf{mem}$ is linear and $\hat x_j\ge0$.
\end{proof}

\subsection{Proof of Theorem \ref{thm:growth}}

Let $T=C_1(1+\log\Lambda)$ and $\varepsilon\in(0,1]$, and put $\varepsilon_1=1/C_1+\varepsilon$. The numbers $C_1$ and $\varepsilon$ are chosen at the end and depend only on $\gamma,K,a,b,R_0,m_0$. All constants $C$ below are independent of $C_1,\varepsilon,\Lambda$ as well. Take $M,\varpi,\vartheta$ from Lemma \ref{lem:reduction}. The errors in the lemmas of the last subsection are chosen after $\Lambda$ and $M,\varpi,\vartheta$, so small that they contribute at most $\varepsilon$ below. We work on $\mathcal E$, on $\{\|G\|\le3\}$ and on the e.l.\ events of these lemmas, and derive a contradiction for large $C_1$ and small $\varepsilon$. Then $\Pb(\mathcal E)\le Ce^{-cS}$ with constants that depend on $\Lambda$ too.

\emph{The inequality for the time mean.} Let $\mathsf v_i=\log_+(x_i(T)/a)$. We have $\log_+^2(s/a)\le2\log^2(1/a)+\frac12\log^2(e+s^2)$ for $s\ge0$, and $\log^2(e+\cdot)$ is concave on $[0,\infty)$. As $|x(T)|^2\le\Lambda S$, Jensen's inequality gives $|\mathsf v|\le C(1+\log\Lambda)\sqrt S$. We integrate $(\log x_i)^{\cdot}$ over $[0,T]$ and use $x_i(0)\ge a$:
\begin{equation}\label{eq:mean}
 \xi\ge r+KG\xi-\mathsf v/T,\qquad\xi\ge0,\qquad|\mathsf v|/T\le C\varepsilon_1\sqrt S .
\end{equation}
By Lemma \ref{lem:reduction} $|\xi-\hat\xi|\le\varepsilon\sqrt S$. Let $\omega=|\hat\xi|/\sqrt S$. As $0\le r\le\xi+\mathsf v/T-KG\xi$ in each coordinate, $\sqrt{m_0}\le(1+3K)\omega+C\varepsilon_1$. So $\omega\ge c_0:=\sqrt{m_0}/(2+6K)$ if $\varepsilon_1$ is small.

\emph{The test vector.} Let the vectors $p^j$ be the $\hat x(t_m)$, $0\le m<T/\vartheta$, followed by $\mathsf k:=(\zeta_{\hat\xi})_+$, with $R=R_M+\sqrt\Lambda+1$. This is allowed, since $\zeta_{\hat\xi}$ is a function of the data, of the images of the grid vectors under $G$ and of auxiliary variables. (If $|\mathsf k|$ exceeds the bound $R\sqrt S$, which is not the case e.l., replace $\mathsf k$ by 0.) By \eqref{eq:pairlaw}, up to errors of at most $\varepsilon$,
\begin{equation}\label{eq:testn}
 \frac{|\mathsf k|^2}S=\frac{\omega^2}2,\qquad\frac{\mathsf k\cdot\zeta_{\hat\xi}}S=\frac{\omega^2}2,\qquad\frac{r\cdot\mathsf k}S=\frac{\omega}{\sqrt{2\pi}}\cdot\frac1S\sum_ir_i\ge c_1\omega,\quad c_1=\frac{m_0}{\sqrt{2\pi}R_0} .
\end{equation}
Put $\mathsf s=\sqrt2\,\mathsf k\cdot\hat\xi/(\omega^2S)$ and $\psi=\hat\xi\cdot\zeta_{\mathsf k}/(\omega^2S)$. As $\omega\ge c_0$, an error $\varepsilon$ is at most $C\varepsilon\,\omega$, so $0\le\mathsf s\le1+C\varepsilon_1/\omega$. We multiply the first inequality in \eqref{eq:mean} by $\mathsf k\ge0$, replace $\xi$ by $\hat\xi$ and use \eqref{eq:pair} in the form $\mathsf k\cdot G\hat\xi=\mathsf k\cdot\zeta_{\hat\xi}+\gamma\,\hat\xi\cdot\zeta_{\mathsf k}$. After division by $\omega^2S$
\begin{equation}\label{eq:tested}
 \frac{\mathsf s}{\sqrt2}\ge K\Bigl(\frac12+\gamma\psi\Bigr)+\frac{c_1-C\varepsilon_1}{\omega} .
\end{equation}

\emph{The case $\gamma\le0$.} The empirical law of the coordinates of $\zeta_{\mathsf k}$ is close to a centred Gaussian law with variance $|\mathsf k|^2/S=\omega^2/2$, and $\hat\xi\ge0$. So
\[\hat\xi\cdot\zeta_{\mathsf k}\le|\hat\xi|\,|(\zeta_{\mathsf k})_+|\le\omega\sqrt S\cdot\frac{\omega}2\sqrt S+C\varepsilon\,\omega S,\qquad\text{that is,}\quad\psi\le\frac12+\frac{C\varepsilon_1}{\omega}.\]
Only the law of $\zeta_{\mathsf k}$ is used here, not its joint law with $\hat\xi$. As $\gamma\le0$ and $\mathsf s\le1+C\varepsilon_1/\omega$, \eqref{eq:tested} gives
\[\frac1{\sqrt2}\ge\frac{(1+\gamma)K}2+\frac{c_1-C\varepsilon_1}{\omega} .\]
For $K\ge\sqrt2/(1+\gamma)$ the first term on the right is at least $1/\sqrt2$, so this is false if $C\varepsilon_1<c_1$. Choose $C_1$ large and $\varepsilon$ small. This proves the theorem for $\gamma\le0$.

\emph{The case $\gamma>0$.} Let $K>K_+(\gamma)$. We first note a consequence of compactness. There is $\varepsilon_2>0$, depending on $\gamma,K$ only, such that there are no random variables $\mathsf p\ge0,\mathsf g,\mathsf g'$ with $\E\mathsf p^2\le1$ and no $\mathsf s\in[0,1]$ with the following properties, where $\mathsf n,\mathsf n'$ are independent standard normal variables:
\begin{equation}\label{eq:almost}
\begin{gathered}
 W_2\bigl((\mathsf g,\mathsf g'),(\mathsf n,(\mathsf s\mathsf n+\sqrt{1-\mathsf s^2}\,\mathsf n')/\sqrt2)\bigr)\le\varepsilon_2,\qquad\E(K\mathsf g-\mathsf p)_+^2\le\varepsilon_2,\\
 |\E\mathsf p\,\mathsf g_+-\mathsf s/\sqrt2|\le\varepsilon_2,\qquad\E\mathsf p\,\mathsf g_+\ge K\bigl(\tfrac12+\gamma(\E\mathsf p\,\mathsf g')_+\bigr)-\varepsilon_2 .
\end{gathered}
\end{equation}
Otherwise there are such variables for a sequence $\varepsilon_2\to0$. Along a subsequence $\mathsf s$ converges and the law of $(\mathsf p,\mathsf g,\mathsf g')$ converges weakly. If $\mathsf s=1$ in the limit, we enlarge the probability space by an independent $\mathsf n'$. The pairs $(\mathsf g,\mathsf g')$ converge in $W_2$ and $\mathsf p$ is bounded in $L^2$, so the mixed moments converge. In the limit $\mathsf p\ge K\mathsf g_+$, $\E\mathsf p^2\le1$, $\E\mathsf p\,\mathsf g_+=\mathsf s/\sqrt2$ and $\E\mathsf p\,\mathsf g_+\ge K(\frac12+\gamma(\E\mathsf p\,\mathsf g')_+)$. The first two relations give $K\le\sqrt2$. So $K\in\mathfrak F(\gamma)$, against $K>K_+(\gamma)$.

Now let $i$ be uniformly distributed on $\{1,\dots,S\}$, and let $\mathsf p=\hat\xi_i/\omega$, $\mathsf g=(\zeta_{\hat\xi})_i/\omega$, $\mathsf g'=(\zeta_{\mathsf k})_i/\omega$. Then $\E\mathsf p^2=1$, $\E\mathsf p\,\mathsf g_+=\mathsf s/\sqrt2$ and $\E\mathsf p\,\mathsf g'=\psi$. By \eqref{eq:pairlaw} the law of $(\mathsf g,\mathsf g')$ is close to the centred Gaussian law with variances $1$ and $|\mathsf k|^2/(\omega^2S)$, which is close to $\frac12$, and covariance $\hat\xi\cdot\mathsf k/(\omega^2S)=\mathsf s/\sqrt2$. By Lemma \ref{lem:positive} and \eqref{eq:pair} $\psi\omega^2S=\mathsf k\cdot\mathsf{mem}_{\hat\xi}\ge-C\varepsilon\,\omega S$, so $\psi\ge-C\varepsilon_1$. With \eqref{eq:tested} this gives the last relation in \eqref{eq:almost} with an error $C\varepsilon_1$. By \eqref{eq:mean}, \eqref{eq:pair}, Lemma \ref{lem:positive} and $r\ge0$, $\hat\xi\ge K\zeta_{\hat\xi}$ up to a vector of norm $C\varepsilon_1\sqrt S$, so $\E(K\mathsf g-\mathsf p)_+^2\le C\varepsilon_1^2$. If $\mathsf s$ exceeds 1 slightly, replace it by 1. So all relations in \eqref{eq:almost} hold if $\varepsilon_1$ is small enough, depending on $\varepsilon_2$. This is a contradiction. Choose $C_1$ large and $\varepsilon$ small. \qed

\subsection{A time bound that does not depend on the level}

Let $K>K_+(\gamma)$, and let $r\in[0,R_0]^S$, with no lower bound on $|r|$. The lemmas of this section and their proofs do not use $m_0$, so they hold for these $r$ with constants that do not depend on $m_0$. We still let $a\le1$. As long as $x$ exists, let
\[\mathsf X(t)=\int_0^tx\dd s,\qquad\mathsf u(t)=\frac{|\mathsf X(t)|}{\sqrt S},\qquad\mathsf w(t)=\frac1S\sum_i\mathsf X_i(t),\qquad\mathsf v_i(t)=\log_+\frac{x_i(t)}a .\]
Then $\mathsf w\le\mathsf u$ and $\dot{\mathsf w}=S^{-1}\sum_ix_i$. Integration of $(\log x_i)^{\cdot}$ gives
\begin{equation}\label{eq:logX}
 \log\frac{x_i(t)}{x_i(0)}=r_it-\mathsf X_i(t)+K(G\mathsf X(t))_i,\qquad\text{so}\qquad\mathsf X+\mathsf v\ge KG\mathsf X,\quad\mathsf X\ge0 .
\end{equation}

\paragraph{The idea.} In the proof of Theorem \ref{thm:growth} the logarithms were small errors, because $T$ was large. Now we use that they cannot be small in comparison with $\mathsf X$. As $\mathsf v$ is logarithmic in $x=\dot{\mathsf X}$, this gives an inequality $\dot{\mathsf w}\ge a(e^{\kappa\mathsf w}-1)$, whose solutions become infinite before a time that does not depend on $\Lambda$.

\begin{lemma}\label{lem:ratio}
There is $\kappa>0$ that depends only on $\gamma,K$ such that for all $\Lambda,T\ge1$ and $c_4>0$ it is e.l.\ that
\begin{equation}\label{eq:ratio}
 \frac1S\sum_i\mathsf v_i(t)\ge\kappa\,\mathsf u(t)
\end{equation}
for all $t\le T$ such that $x$ exists on $[0,t]$, $|x|^2\le\Lambda S$ on $[0,t]$ and $\mathsf u(t)\ge c_4$.
\end{lemma}

\begin{proof}
\emph{Compactness.} Let $\bar C$ be a constant. There is $\varepsilon_3>0$, depending on $\gamma,K,\bar C$ only, such that there are no random variables $\mathsf p\ge0,\mathsf g,\mathsf g',\mathsf h,\mathsf q,\mathsf q'$ and $\mathsf y\ge0$ with $\E\mathsf p^2\le1$, $\E\mathsf h^2\le\bar C$ and no $\mathsf s\in[0,1]$ with the following properties:
\begin{equation}\label{eq:almost2}
\begin{gathered}
 W_2\bigl((\mathsf g,\mathsf g'),(\mathsf n,(\mathsf s\mathsf n+\sqrt{1-\mathsf s^2}\,\mathsf n')/\sqrt2)\bigr)\le\varepsilon_3,\qquad|\E\mathsf p\,\mathsf g_+-\mathsf s/\sqrt2|\le\varepsilon_3,\qquad\E\mathsf y\le\varepsilon_3,\\
 \mathsf p+\mathsf y\ge K(\mathsf g+\gamma\mathsf h)-\mathsf q,\qquad\E\mathsf q^2\le\varepsilon_3,\qquad|\gamma|\,|\E\mathsf g_+\mathsf h-\E\mathsf p\,\mathsf g'|\le\varepsilon_3,\\
 \text{and, if }\gamma>0,\quad\mathsf h\ge-\mathsf q',\quad\E\mathsf q'^2\le\varepsilon_3 .
\end{gathered}
\end{equation}
Otherwise there are such variables for a sequence $\varepsilon_3\to0$. Along a subsequence $\mathsf s$ converges and the law of $(\mathsf p,\mathsf g,\mathsf g',\mathsf h)$ converges weakly, while $\mathsf y,\mathsf q,\mathsf q'$ tend to 0 in probability. The pairs $(\mathsf g,\mathsf g')$ converge in $W_2$, and $\mathsf p,\mathsf h$ are bounded in $L^2$, so the mixed moments converge. In the limit $\mathsf p\ge K(\mathsf g+\gamma\mathsf h)$, $\mathsf p\ge0$ and $\E\mathsf p^2\le1$. We multiply by $\mathsf g_+$, take expectations and use $\gamma\E\mathsf g_+\mathsf h=\gamma\E\mathsf p\,\mathsf g'$:
\begin{equation}\label{eq:limit2}
 \frac{\mathsf s}{\sqrt2}=\E\mathsf p\,\mathsf g_+\ge K\bigl(\tfrac12+\gamma\,\E\mathsf p\,\mathsf g'\bigr).
\end{equation}
If $\gamma\le0$, then $\E\mathsf p\,\mathsf g'\le(\E\mathsf g_+'^2)^{1/2}=\frac12$, so $1/\sqrt2\ge(1+\gamma)K/2$, against $K>\sqrt2/(1+\gamma)$. If $\gamma>0$, then $\mathsf h\ge0$, so $\mathsf p\ge K\mathsf g_+$ and $\E\mathsf p\,\mathsf g'=\E\mathsf g_+\mathsf h\ge0$. The first of these relations gives $K\le\sqrt2$. With \eqref{eq:limit2}, after an enlargement of the probability space by an independent $\mathsf n'$ if $\mathsf s=1$, we get $K\in\mathfrak F(\gamma)$, against $K>K_+(\gamma)$.

\emph{Reduction.} Call $t$ admissible if $t\le T$, $x$ exists on $[0,t]$ and $|x|^2\le\Lambda S$ on $[0,t]$. The admissible times form an interval that starts at 0. For $\varepsilon>0$ there are $M,\varpi,\vartheta$ such that e.l.\ for all admissible $t$ at once
\begin{equation}\label{eq:reduce2}
 |\mathsf X(t)-\hat{\mathsf X}^m|\le\varepsilon\sqrt S,\qquad\hat{\mathsf X}^m=\vartheta\sum_{0\le j<m}\hat x(t_j),\quad m=\lfloor t/\vartheta\rfloor .
\end{equation}
This follows from the proof of Lemma \ref{lem:reduction}. The system \eqref{eq:aux}, the function $\varkappa$ and the time $\tau$ do not refer to $x$, and the exceptional events there depend on $G$ only. The estimate \eqref{eq:cmp2} is pathwise, and at the time $t$ it uses $|x|^2\le\Lambda S$ on $[0,t]$ only. So e.l.\ it holds for all admissible $t\le\tau$. If $\tau<T$, then e.l.\ $\tau$ is not admissible, since the contradiction in the case $\tau<T$ of that proof uses only that \eqref{eq:cmp2} holds at $\tau$ and $|x|^2\le\Lambda S$ on $[0,\tau]$. So e.l.\ all admissible $t$ lie in $[0,\tau]$, where $\varkappa=1$, and $\int_0^t|\mathsf d|^2\dd s\le2c_2S$. The Cauchy-Schwarz inequality gives $|\mathsf X(t)-\int_0^t\tilde x\dd s|\le(2c_2T)^{1/2}\sqrt S$, and the last integral differs from $\hat{\mathsf X}^m$ by at most $C\vartheta\sqrt S$, where $C$ depends on $M,\varpi,T$.

\emph{Test vectors.} Let the vectors $p^j$ be the $\hat x(t_j)$, $0\le j<T/\vartheta$, followed by $\mathsf k^m=(\zeta_{\hat{\mathsf X}^m})_+$ for $0\le m\le T/\vartheta$, with a large $R$. Each $\mathsf k^m$ is a function of the data, of the images of the grid vectors under $G$ and of auxiliary variables, so this is allowed (as before, replace $\mathsf k^m$ by 0 if its norm exceeds $R\sqrt S$). Their number does not depend on $S$, so e.l.\ Lemmas \ref{lem:pair} and \ref{lem:positive} hold for all of them and for all $\hat{\mathsf X}^m$, with an error that is as small as we like. Let $t$ be admissible with $\mathsf u(t)\ge c_4$, let $m$ be as in \eqref{eq:reduce2}, $\hat{\mathsf X}=\hat{\mathsf X}^m$, $\mathsf k=\mathsf k^m$ and $\omega=|\hat{\mathsf X}|/\sqrt S$. For $\varepsilon\le c_4/2$ we have $\omega\ge\mathsf u(t)/2\ge c_4/2$. Let $i$ be uniformly distributed on $\{1,\dots,S\}$ and
\[\mathsf p=\frac{\hat{\mathsf X}_i}\omega,\quad\mathsf g=\frac{(\zeta_{\hat{\mathsf X}})_i}\omega,\quad\mathsf g'=\frac{(\zeta_{\mathsf k})_i}\omega,\quad\mathsf h=\frac{(\mathsf{mem}_{\hat{\mathsf X}})_i}\omega,\quad\mathsf y=\frac{\mathsf v_i(t)}\omega,\quad\mathsf s=\sqrt2\,\E\mathsf p\,\mathsf g_+ .\]
For $\gamma=0$ put $\mathsf h=0$ instead. Then $\E\mathsf p^2=1$. We check \eqref{eq:almost2}, up to errors that tend to 0 with $\varepsilon$ for fixed $c_4$. By \eqref{eq:pairlaw} the law of $(\mathsf g,\mathsf g')$ is close to the centred Gaussian law with variances $1$ and $\frac12$ and covariance $\hat{\mathsf X}\cdot\mathsf k/(\omega^2S)=\mathsf s/\sqrt2$, and $\mathsf s\ge0$ exceeds 1 at most slightly, in which case we replace it by 1. By \eqref{eq:pair} $\E\mathsf g_+\mathsf h=\mathsf k\cdot\mathsf{mem}_{\hat{\mathsf X}}/(\omega^2S)=\hat{\mathsf X}\cdot\zeta_{\mathsf k}/(\omega^2S)=\E\mathsf p\,\mathsf g'$, and $|\gamma|\,|\mathsf{mem}_{\hat{\mathsf X}}|\le|G\hat{\mathsf X}|+|\zeta_{\hat{\mathsf X}}|+\varepsilon\sqrt S\le5|\hat{\mathsf X}|$, so $\E\mathsf h^2\le\bar C$ with a constant $\bar C$ that depends on $\gamma$ only. The inequality with $\mathsf q$ is \eqref{eq:logX} with $\hat{\mathsf X}$ in place of $\mathsf X$ and with \eqref{eq:pair}. If $\gamma>0$, the inequality with $\mathsf q'$ follows from Lemma \ref{lem:positive}, because $\mathsf{mem}$ is linear and $\hat{\mathsf X}$ is a combination of the grid vectors with nonnegative coefficients.

So for small $\varepsilon$, depending on $c_4$ and $\varepsilon_3$, all relations in \eqref{eq:almost2} hold except possibly $\E\mathsf y\le\varepsilon_3$. Therefore $\E\mathsf y>\varepsilon_3$, that is, $S^{-1}\sum_i\mathsf v_i(t)>\varepsilon_3\omega\ge\frac12\varepsilon_3\mathsf u(t)$. This is \eqref{eq:ratio} with $\kappa=\varepsilon_3/2$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:time}]
We work on $\{\|G\|\le3\}$ and on the event of Lemma \ref{lem:ratio} for $c_4$ and $T$ to be chosen. The function $\mathsf u$ is nondecreasing, since the coordinates of $\mathsf X$ are.

\emph{The start.} We take the mean of the first relation in \eqref{eq:logX} over $i$. As $r\ge0$, it is at least $-\mathsf w-3K\mathsf u\ge-(1+3K)\mathsf u$. By $x(0)\ge a$ and Jensen's inequality $\dot{\mathsf w}(t)\ge ae^{-(1+3K)\mathsf u(t)}$. Let $a_1=ae^{-(1+3K)}\le1$. If $\mathsf u(1)\le1$, then $\dot{\mathsf w}\ge a_1$ on $[0,1]$, so $\mathsf u(1)\ge\mathsf w(1)\ge a_1$. So in each case $\mathsf u(t)\ge a_1$ for $t\ge1$. Let $c_4=a_1$.

\emph{The inequality for $\mathsf w$.} We have $\log_+(s/a)\le\log(1+s/a)$ for $s\ge0$, and $\log(1+\cdot)$ is concave. So \eqref{eq:ratio} and Jensen's inequality give $\kappa\,\mathsf u\le\log(1+\dot{\mathsf w}/a)$, that is,
\begin{equation}\label{eq:explode}
 \dot{\mathsf w}(t)\ge a\bigl(e^{\kappa\,\mathsf u(t)}-1\bigr)\ge a\bigl(e^{\kappa\,\mathsf w(t)}-1\bigr)
\end{equation}
for all $t\in[1,T]$ such that $x$ exists on $[0,t]$ and $|x|^2\le\Lambda S$ on $[0,t]$.

\emph{The end.} Let $a_2=a(e^{\kappa a_1}-1)>0$ and
\[T_0=2+\frac1a\int_{a_2}^\infty\frac{\dd y}{e^{\kappa y}-1}<\infty,\qquad T=T_0+1 .\]
Suppose that $|x|^2\le\Lambda S$ at all times $t<T_0$ at which $x$ exists. Then $x$ exists on $[0,T_0]$, $|x|^2\le\Lambda S$ there, and $\mathsf w(T_0)$ is finite. By \eqref{eq:explode} $\dot{\mathsf w}\ge a_2$ on $[1,2]$, so $\mathsf w(2)\ge a_2$, and separation of variables on $[2,T_0]$ gives
\[T_0-2\le\frac1a\int_{\mathsf w(2)}^{\mathsf w(T_0)}\frac{\dd y}{e^{\kappa y}-1}<\frac1a\int_{a_2}^\infty\frac{\dd y}{e^{\kappa y}-1}=T_0-2,\]
a contradiction. The time $T_0$ depends on $\kappa,a,K$ only.
\end{proof}

\section{Every positive start}\label{sec:every}

In this section and the next $r_i=1$. Until Section \ref{sec:proofevery} $t$ is not the time but a coordinate. Let $q=1+\gamma\in(0,2)$, so $\Kpd=1/\sqrt{2q}$. We write $f_1(s)=\E(g+s)_+=s\Phi(s)+\varphi(s)$ and $F(s)=\E(g+s)_+^2=\Phi(s)+sf_1(s)$, so $F'=2f_1$. Let $u$ be the solution of \eqref{eq:u}, and
\[\alpha=\Phi(u),\qquad z=K\sqrt{F(u)},\qquad X=\frac{(g+u)_+}{uz},\qquad W=\frac{(g+u)_-}u .\]
Then $XW=0$, $\Pb(X>0)=\alpha$, and with $m_1=\E X$, $m_2=\E X^2$
\begin{equation}\label{eq:star}
 m_1=\frac{f_1(u)}{uz},\qquad m_2=\frac{F(u)}{u^2z^2}=\frac1{K^2u^2},\qquad z^2-z+\gamma K^2\alpha=0 .
\end{equation}
$X$ is the limit law of the abundances. Put $\omega=\omega(K)=2qK^2\alpha$. By \eqref{eq:Kloc} $\Kloc$ is defined by $\omega=1$.

\begin{lemma}\label{lem:Kloc}
$\omega$ is strictly increasing in $K\in(0,\sqrt2/q)$, with limits $0$ and $2/q>1$ at the ends. So $\Kloc$ is well defined, and $\Kpd<\Kloc<\min(1/\sqrt q,\sqrt2/q)$.
\end{lemma}

\begin{proof}
By \cite[Lemma 15]{one} $K\mapsto u$ is a decreasing bijection onto $(0,\infty)$. As a function of $u$, $\omega=2q\Phi F/(F+\gamma\Phi)^2$. The logarithmic derivative, multiplied by $F+\gamma\Phi$, is
\[\frac{\varphi F}\Phi+\gamma\varphi+2f_1+\frac{2\gamma\Phi f_1}F-4f_1-2\gamma\varphi=-(2f_1\Phi-\varphi F)\Bigl(\frac1\Phi-\frac\gamma F\Bigr).\]
Here $1/\Phi>|\gamma|/F$ since $F\ge\Phi$, and $2f_1\Phi-\varphi F=f_1(2\Phi-u\varphi)-\varphi\Phi\ge\varphi(\Phi-u\varphi)>0$, as $f_1\ge\varphi$ and $u\varphi<\frac14$. So $\omega$ decreases in $u$. At $u=0$ it is $2q\cdot\frac14/(q/2)^2=2/q$, and it tends to 0 as $u\to\infty$. At $\Kloc$ we have $2qK^2=1/\alpha\in(1,2)$.
\end{proof}

At $\omega=1$, \eqref{eq:u} gives $F^2-2\Phi F+\gamma^2\Phi^2=0$. As $F\ge\Phi$, the value of $u$ at $\Kloc$ is the root of $u^2+u\varphi(u)/\Phi(u)=\sqrt{1-\gamma^2}$, and $\Kloc=(2(1+\gamma)\Phi(u))^{-1/2}$. The values of $\Kloc$ in Table \ref{tab:K} were computed from this.

For the solution $\xs$ of \eqref{eq:fix} and $y\in\R^S$ let
\[Q(y)=|y|^2-K\,y\cdot Gy+w\cdot y .\]
Summing \eqref{eq:Vi} gives $\dot V=-Q(y)$ along \eqref{eq:lv}, with $y=x-\xs\ge-\xs$ coordinatewise.

\begin{theorem}\label{thm:form}
Let $\gamma\in(-1,0]$.
\begin{enumerate}
\item[(a)] For $0<K<\Kloc$ there is $c>0$ such that e.l.\ $Q(y)\ge c|y|^2$ for all $y\ge-\xs$.
\item[(b)] For $0<K\le\Kloc$ and each $\varrho>0$ there is $c(\varrho)>0$ such that, with probability at least $1-C_\varrho e^{-c_\varrho S}$, $Q(y)\ge c(\varrho)|y|^2$ for all $y\ge-\xs$ with $|y|\ge\varrho\sqrt S$.
\end{enumerate}
\end{theorem}

If $K<\Kpd$, the symmetric part of $I-KG$ is at least $cI$, e.l., and both statements follow from $w\cdot y\ge0$. So let $\Kpd\le K\le\Kloc$, that is, $\alpha\le\omega\le1$. The proof takes the rest of this section.

\subsection{Conditioning and comparison}

Let $\cN_\varepsilon$ be the set of $(x,w)$ with $x_iw_i=0$, $w_i>0$ off $A=\supp x$, $||A|/S-\alpha|\le\varepsilon$, for which the empirical law of $(x_i,w_i)$ has $W_2$ distance at most $\varepsilon$ from the law of $(X,W)$.

\begin{lemma}\label{lem:Neps}
For each $\varepsilon>0$, $(\xs,w)\in\cN_\varepsilon$, e.l. Lemma \ref{lem:transfer}(b) holds with ``good'' replaced by ``in $\cN_\varepsilon$'' if $\varepsilon$ is small, depending on $c_1$.
\end{lemma}

\begin{proof}
The statement for $x$ and $|A|$ is \cite[Theorem 3]{one}. Given $A$, $x$ and $v\le0$ in \eqref{eq:KR}, the $w_i$, $i\notin A$, are independent with the law of $(g+u')_-/u'$ given $g+u'<0$, where $u'=\sqrt S/(K|x|)$ is close to $u$. These laws have uniformly Gaussian tails. By the inequalities of Hoeffding and Bernstein the empirical law of the $w_i$ is close in $W_2$ to the law of $W$ given $W>0$, except with conditional probability $e^{-c(\varepsilon)S}$. As in the proof of Lemma \ref{lem:transfer}(a) this gives the first statement. For $(x,w)\in\cN_\varepsilon$ with small $\varepsilon$ the parameters $(k/S,u',a,m)$ are close to their cavity values, and the proof of Lemma \ref{lem:transfer}(b) applies.
\end{proof}

\begin{lemma}\label{lem:Qcond}
Let $x\cdot p=0$, $t\in\R$ and $y=tx+p$. Under $\Pb_{x,w}$, with $\zeta,\Gz$ as in Lemma \ref{lem:cond},
\begin{equation}\label{eq:Qcond}
 Q(y)=|p|^2+t^2\sum_ix_i+w\cdot p+qt\,p\cdot(\mathbf 1+w)-\mathcal Z(p),\qquad\mathcal Z(p)=tK\sqrt{1-\gamma^2}\,\frac{|x|}{\sqrt S}\,\zeta\cdot p+K\,p\cdot\Gz p .
\end{equation}
\end{lemma}

\begin{proof}
Here $KGx=x-\mathbf 1-w$ and $x\cdot w=0$. By \eqref{eq:rep}, $x\cdot KGp=|x|\,d\cdot p=\gamma p\cdot(x-\mathbf 1-w)+K\sqrt{1-\gamma^2}\,|x|S^{-1/2}\zeta\cdot p$. So
\[K\,y\cdot Gy=t\,y\cdot(x-\mathbf 1-w)+t\,x\cdot KGp+K\,p\cdot\Gz p=t^2|x|^2-t^2\sum_ix_i-tq\,p\cdot(\mathbf 1+w)+\mathcal Z(p).\]
Subtract this from $|y|^2+w\cdot y=t^2|x|^2+|p|^2+w\cdot p$.
\end{proof}

\begin{lemma}\label{lem:SF}
Let $\mathcal T\subset\{p:p\cdot x=0,|p|=\rho\sqrt S\}$ be compact and $b\in\R^S$. Let $n$ be a standard Gaussian vector in $\R^S$ and $\kappa_x^2=K^2(1-\gamma^2)t^2|x|^2/S+2qK^2\rho^2$. Under $\Pb_{x,w}$
\[\E\sup_{p\in\mathcal T}\frac{\mathcal Z(p)-b\cdot p}S\le\E\sup_{p\in\mathcal T}\frac{\kappa_x\,n\cdot p-b\cdot p}S ,\]
and the left supremum exceeds its mean by more than $\eta$ with probability at most \[2\exp\Bigl(-\frac{c\,\eta^2S}{\rho^2(t^2|x|^2/S+\rho^2)}\Bigr).\]
\end{lemma}

\begin{proof}
We use the Sudakov-Fernique inequality for processes with a common mean function \cite{vitale}. It remains to compare increments. From $\E(p\cdot\Gz p)(p'\cdot\Gz p')=q(p\cdot p')^2/S$, the increments of $K\,p\cdot\Gz p/S$ have variance
\[\frac{2K^2q}{S^3}\bigl(\rho^4S^2-(p\cdot p')^2\bigr)\le\frac{4K^2q\rho^2}{S^2}(\rho^2S-p\cdot p')=\frac{2qK^2\rho^2|p-p'|^2}{S^2},\]
which is the variance of the increments of $\sqrt{2q}K\rho\,n\cdot p/S$. The linear part is the same in both processes. The supremum is a Lipschitz function of the Gaussian variables with constant at most $C\rho(\rho+|t||x|/\sqrt S)/\sqrt S$, and Gaussian concentration gives the second claim.
\end{proof}

\subsection{Reduction to a function of two variables}

For $l\in\R$, $t\ge-1$, $\rho\ge0$ let $n$ be a standard normal variable independent of $(X,W)$, $\kappa^2=q(2-q)t^2/u^2+2qK^2\rho^2$, and
\begin{equation}\label{eq:Dl}
\begin{aligned}
 2\mathcal D_l(t,\rho)&=\rho^2+2t^2m_1-\E\bigl[(\kappa n-qt+qtlX)^2;X>0\bigr]-\mathrm{off}+\mathrm{loss},\\
 \mathrm{off}&=\E\bigl[(\kappa n-qt-(1+qt)W)_+^2;X=0\bigr],\\
 \mathrm{loss}&=\E\bigl[(\kappa n+qt(1-lX)-(1+t)X)_+^2;X>0\bigr].
\end{aligned}
\end{equation}

\begin{lemma}\label{lem:red}
Let $\Kpd\le K\le\Kloc$. Let $l_1,l_2\in\R$, and suppose that $\mathcal D_{l_1}(t,\rho)>0$ for $t\ge0$ and $\mathcal D_{l_2}(t,\rho)>0$ for $-1\le t\le0$, in both cases for all $\rho\ge0$ with $(t,\rho)\ne(0,0)$. Then Theorem \ref{thm:form}(b) holds for this $K$.
\end{lemma}

\begin{proof}
\emph{Large $y$.} By Lemma \ref{lem:Kloc} $K<1/\sqrt q$. The argument of Lemma \ref{lem:SF} without conditioning, for $v\ge0$ with $|v|=\sqrt S$, gives $\E\sup_vK\,v\cdot Gv/S\le\sqrt{2q}K\,\E|n_+|/\sqrt S\le K\sqrt q<1$. So e.l.\ $v\cdot(I-KG)v\ge c'|v|^2$ for all $v\ge0$. With $v=\xs+y$, $Q(y)\ge c'|v|^2-C\sqrt S|v|-CS\ge\frac{c'}2|y|^2$ for $|y|\ge R\sqrt S$ and some constant $R$.

\emph{The range $\varrho\sqrt S\le|y|\le R\sqrt S$.} By Lemma \ref{lem:Neps} it suffices to bound the probability of failure under $\Pb_{x,w}$ for $(x,w)\in\cN_\varepsilon$ with small $\varepsilon$. Write $y=tx+p$ with $p\cdot x=0$. From $y\ge-x$ we get $x\cdot(y+x)\ge0$, so $t\ge-1$, and $p\ge-(1+t)x$. Thus $(t,|p|/\sqrt S)$ lies in a compact set. Take a mesh $\vartheta>0$ and a grid for $t$ that starts at $-1$ and contains 0, and let $t\in[t_j,t_j+\vartheta]$, $|p|/\sqrt S\in[\rho_j,\rho_j+\vartheta]$. The vector $\hat p=p\,\rho_j\sqrt S/|p|$ (or 0) satisfies $\hat p\ge-(1+t_j+\vartheta)x$, as $\rho_j\sqrt S/|p|\le1$, and $\hat y=t_jx+\hat p$ has distance at most $C\vartheta\sqrt S$ from $y$. As $\|G\|\le C$, e.l., it suffices to show for each of the finitely many $(t_j,\rho_j)$ that e.l.\ $Q(\hat y)\ge c_\varrho S$ for all $\hat p$ in
\[\mathcal T_j=\{p:p\cdot x=0,\ |p|=\rho_j\sqrt S,\ p\ge-(1+t_j+\vartheta)x\},\]
with $c_\varrho$ independent of $\vartheta$, and to take $\vartheta$ small.

Apply Lemma \ref{lem:SF} with $\mathsf b=w+qt_j(\mathbf 1+w)$ in place of $b$. Let $l=l_1$ if $t_j\ge0$ and $l=l_2$ if $t_j<0$. As $p\cdot x=0$ and $|p|^2=\rho_j^2S$ on $\mathcal T_j$,
\[\frac{\kappa_xn\cdot p-\mathsf b\cdot p}S=\frac{\rho_j^2}2+\frac1S\sum_i\Bigl(\mathsf z_ip_i-\frac{p_i^2}2\Bigr),\qquad\mathsf z_i=\kappa_xn_i-\mathsf b_i+qt_jl\,x_i .\]
The term with $l$ is $qt_jl\,x\cdot p=0$; it is the Lagrange multiplier of the constraint $x\cdot p=0$. We drop all constraints on $p$ except $p_i\ge-c_i$ with $c_i=(1+t_j+\vartheta)x_i$, which is 0 off $A$. For $c\ge0$, $\sup_{s\ge-c}(\mathsf zs-s^2/2)=\frac12\mathsf z^2-\frac12(-\mathsf z-c)_+^2$, and this is $\frac12\mathsf z_+^2$ for $c=0$. These functions of $(x_i,w_i)$ are continuous on the two sets $\{x_i>0\}$ and $\{x_i=0\}$, whose shares converge, and grow at most quadratically. So by \eqref{eq:Qcond}, since $|x|^2/S\to m_2=1/(K^2u^2)$ and $\kappa_x\to\kappa$ as $\varepsilon\to0$, we have for each $\eta>0$, if $\varepsilon,\vartheta$ are small, e.l.
\[\frac{Q(\hat y)}S\ge\mathcal D_l(t_j,\rho_j)-\eta\qquad\text{for all }\hat p\in\mathcal T_j .\]
(In ``loss'' we replaced $n$ by $-n$.) $\mathcal D_{l_1}$ and $\mathcal D_{l_2}$ are continuous, so on the compact set of $(t,\rho)$ with $t^2m_2+\rho^2\ge\varrho^2/2$ in question they have a positive minimum. Take $2c_\varrho$ to be this minimum and $\eta=c_\varrho$.
\end{proof}

The value $l=z-1/q$ plays a special role. For $l\in\R$ let
\[b(l)=2m_1-\frac{\alpha q(2-q)}{u^2}-q^2\,\E\bigl[(1-lX)^2;X>0\bigr].\]
Since $\kappa^2\alpha=\omega\rho^2+\alpha q(2-q)t^2/u^2$, \eqref{eq:Dl} reads
\begin{equation}\label{eq:Dl2}
 2\mathcal D_l(t,\rho)=(1-\omega)\rho^2+t^2b(l)-\mathrm{off}+\mathrm{loss}.
\end{equation}

\begin{lemma}\label{lem:M}
For all $\gamma\in(-1,1)$ and $K<\sqrt2/q$
\begin{equation}\label{eq:M}
 M:=b(z-1/q)=\frac{2\alpha q}{u^2}\Bigl(\frac1\omega-1\Bigr)+\frac{q^2\varphi(u)}u .
\end{equation}
In particular $M\ge q^2\varphi(u)/u>0$ for $K\le\Kloc$.
\end{lemma}

\begin{proof}
From $K^2=\omega/(2q\alpha)$ and \eqref{eq:star}, $2qz^2=\omega F/\alpha$ and $2qz^2=2qz+(1-q)\omega$, so $(1-q)/z=2q(z-1)/\omega$. Let $E_0=zm_1=f_1/u=\alpha+\varphi/u$. Then $F=\alpha+u^2E_0$ and
\begin{equation}\label{eq:E0}
 \frac{u^2E_0}\alpha=\frac{2qz^2}\omega-1=q\Bigl(\frac{2z}\omega-1\Bigr),\qquad m_2=\frac{2q\alpha}{\omega u^2}.
\end{equation}
We multiply $b(l)$, $l=z-1/q$, by $u^2/(\alpha q)$. The five terms $2m_1$, $-\alpha q(2-q)/u^2$, $-q^2\alpha$, $2q^2lm_1$ and $-q^2l^2m_2$ become
\begin{gather*}
 \frac4\omega-\frac2z,\qquad-(2-q),\qquad-qu^2,\\
 2\Bigl(q^2-\frac qz\Bigr)\Bigl(\frac{2z}\omega-1\Bigr)=\frac{4q^2z}\omega-2q^2-\frac{4q}\omega+\frac{2q}z,\qquad-\frac2\omega(q^2z^2-2qz+1).
\end{gather*}
Insert $2(1-q)/z=4q(z-1)/\omega$ and $2q^2z^2=q(2qz+(1-q)\omega)$ into the sum. It equals
\[\frac2\omega-2+\frac{2q^2z}\omega-q^2-qu^2=2\Bigl(\frac1\omega-1\Bigr)+qu^2\Bigl(\frac{E_0}\alpha-1\Bigr)=2\Bigl(\frac1\omega-1\Bigr)+\frac{qu\varphi}\alpha .\qedhere\]
\end{proof}

\begin{lemma}\label{lem:small}
Let $\gamma\in(-1,1)$ and $K<\Kloc$. There are $\varrho,c>0$ such that e.l.\ $Q(y)\ge c|y|^2$ for all $y\ge-\xs$ with $|y|\le\varrho\sqrt S$.
\end{lemma}

\begin{proof}
Let $\mathcal Y$ be the cone of all $y$ with $y_i\ge0$ off $A$. For $y\in\mathcal Y$ and $s\ge1$, $w\cdot y\ge0$ gives $Q(y)/|y|^2\ge Q(sy)/|sy|^2$. So it suffices to treat $y\in\mathcal Y$ with $|y|=\varrho\sqrt S$. We argue as in Lemma \ref{lem:red} with $l=z-1/q$, now with $t$ of either sign, $|t|\le C\varrho$, $\rho\le\varrho$, and with no constraint on $p_i$ for $i\in A$. So the term ``loss'' is absent, and the limit of the lower bound for $Q/S$ is $\frac12[(1-\omega)\rho^2+t^2M-\mathrm{off}]$. As $\kappa+|t|\le C\varrho$ and $W$ has a bounded density on $(0,\infty)$,
\[\mathrm{off}\le C\varrho^2\,\E\bigl[(1+|n|)^21\{0<W\le C\varrho(1+|n|)\}\bigr]\le C\varrho^3 .\]
Since $t^2m_2+\rho^2$ is close to $\varrho^2$, $\omega<1$ and $M>0$, the bound is at least $c\varrho^2$ for small $\varrho$.
\end{proof}

\subsection{Positivity for \texorpdfstring{$\gamma\le0$}{nonpositive correlation}}

Let $\gamma\le0$, so $q\le1$, and $\alpha\le\omega\le1$. With $|g+u|=h$, $W=h/u$ on $\{X=0\}$ and $X=h/(uz)$ on $\{X>0\}$. So
\begin{align*}
 \mathrm{off}&=\int_0^\infty\varphi(h+u)\,\E(a_O)_+^2\dd h,&a_O&=\kappa n-qt-(1+qt)\frac hu,\\
 \mathrm{loss}&=\int_0^\infty\varphi(h-u)\,\E(a_L)_+^2\dd h,&a_L&=\kappa n+qt-(qtl+1+t)\frac h{uz}.
\end{align*}

\begin{lemma}\label{lem:facts}
(F1) $z\ge1$. (F2) $qz\le1$. (F3) $u\le1.035$. (F4) $\psi:=f_1(u)/F(u)\ge u/2$.
\end{lemma}

\begin{proof}
(F1) $z^2-z=-\gamma K^2\alpha\ge0$. (F2) $v=qz$ is the positive root of $2v^2-2qv-q(1-q)\omega=0$, and at $v=1$ the left side is at least $(1-q)(2-q)\ge0$. (F3) By \eqref{eq:E0} $u^2+u\varphi/\alpha=u^2E_0/\alpha=2qz/\omega-q$, and $2qz=q+\sqrt{q^2+2q(1-q)\omega}$. With $\xi=1/\omega\in[1,1/\alpha]$ this is $q\xi-q+\sqrt{q^2\xi^2+2q(1-q)\xi}$. It increases in $\xi$, and it increases in $q\in(0,1]$, because $\xi\ge1$ and the radicand has the $q$-derivative $2\xi(q\xi+1-2q)\ge2\xi(1-q)$. So it is at most $2/\alpha-1$. Hence $F(u)=\alpha+u^2\alpha+u\varphi\le2$, while $F(1.035)>2$. (F4) $uF=u\Phi+u^2f_1\le(1+u^2)f_1\le2f_1$ for $u\le1$. For $1<u\le1.035$, $f_1(u)\ge f_1(1)>1.083$ and $uF(u)\le1.035\,F(1.035)<2.08$.
\end{proof}

\begin{lemma}\label{lem:pos}
Let $\gamma\in(-1,0]$ and $\Kpd\le K\le\Kloc$. The assumption of Lemma \ref{lem:red} holds with $l_1=z-1/q$ and $l_2=z-1/q+m_1/m_2$.
\end{lemma}

\begin{proof}
\emph{The case $t\ge0$.} With $l=l_1$, $qtl=qtz-t$, so $a_L=\kappa n+qt-(1/z+qt)h/u\ge a_O$ by (F1). As $\varphi(h-u)\ge\varphi(h+u)$, $\mathrm{loss}\ge\mathrm{off}$ and $2\mathcal D\ge(1-\omega)\rho^2+t^2M$. This is positive for $t>0$. For $t=0$ and $\rho>0$ we have $\kappa>0$ and
\[\mathrm{loss}-\mathrm{off}\ge\int_0^\infty\bigl(\varphi(h-u)-\varphi(h+u)\bigr)\,\E(\kappa n-h/u)_+^2\dd h>0 .\]

For $t=0$ the value of $l$ does not enter \eqref{eq:Dl}, so the case $t=0$ is settled for $l_2$ as well.

\emph{The case $-1\le t<0$.} Let $s=-t$, $s'=qs\in(0,1]$, $l_0=z-1/q\le0$, by (F2), and $\theta=m_1/m_2$. As $b$ is a quadratic polynomial,
\begin{equation}\label{eq:b2}
 b(l_0+\theta)=M+q^2(2\theta m_1-2\theta l_0m_2-\theta^2m_2)\ge M+\frac{q^2m_1^2}{m_2}\ge q^2\Bigl(\frac{\varphi(u)}u+\frac{f_1(u)^2}{F(u)}\Bigr).
\end{equation}
Here $a_O=\kappa n+s'-(1-s')h/u$. Since $s'l_0X=(s'z-s)X$ and $s'\theta X=s'\psi h$,
\[a_L=\kappa n-s'-\Bigl(\frac1z-s'\Bigr)\frac hu+s'\psi h\ge\kappa n-s'-(1-s')\frac hu+s'\psi h .\]
Put $k=\kappa/s'$, $\sigma=(1-s')/(s'u)\ge0$ and $\beta=kn-\sigma h$. Then $a_O=s'(\beta+1)$ and $a_L\ge s'(\beta-1+\psi h)$. With $\varphi(h\pm u)=\varphi(u)e^{-h^2/2}e^{\mp uh}$ we get $\mathrm{off}-\mathrm{loss}\le s'^2\varphi(u)I$, where
\[I=\int_0^\infty e^{-h^2/2}\,\E\bigl[e^{-uh}(\beta+1)_+^2-e^{uh}(\beta-1+\psi h)_+^2\bigr]\dd h .\]
Also $k^2\ge(2-q)/(qu^2)\ge1/u^2$. By Lemma \ref{lem:I} below, \eqref{eq:Dl2} and \eqref{eq:b2}
\[2\mathcal D\ge(1-\omega)\rho^2+s^2q^2\,\mathrm{gap}(u),\qquad\mathrm{gap}(u)=\frac{f_1(u)^2}{F(u)}-\Phi(-u)\Bigl(\frac12+\frac u{3\sqrt{2\pi}}\Bigr).\]
The function $f_1^2/F$ is nondecreasing, because its logarithmic derivative is $2\Phi/f_1-2f_1/F$ and $f_1^2\le\Phi F$ by the Cauchy-Schwarz inequality. The subtracted term is decreasing on $[0,\infty)$: its derivative is $\Phi(-u)/(3\sqrt{2\pi})-\varphi(u)(\frac12+\frac u{3\sqrt{2\pi}})$, and $\Phi(-u)\le\sqrt{\pi/2}\,\varphi(u)$. At $u=0$ the two terms are $1/\pi$ and $\frac14$. So $\mathrm{gap}(u)\ge1/\pi-1/4>0$, and $\mathcal D>0$.
\end{proof}

\begin{lemma}\label{lem:I}
For $u\in(0,1.035]$, $k\ge1/u$, $\sigma\ge0$ and $\psi\ge u/2$
\[I\le\frac1u+\frac{\Phi(-u)}{\varphi(u)}\Bigl(\frac12+\frac u{3\sqrt{2\pi}}\Bigr).\]
\end{lemma}

\begin{proof}
Let $Z$ be the variable in the expectation and $Z_0=4\beta_+-2uh\beta_+^2$. Write $\mathsf y=uh$.

\emph{Step 1:} $Z\le Z_0+e^{-\mathsf y}1\{\beta\ge0\}+e^{-\mathsf y}(1+\beta)_+^21\{\beta<0\}$. For $\beta<0$ drop the second term of $Z$. Let $\beta\ge0$ and $\beta-1+\psi h>0$. With $\mathsf e=1-\psi h$
\[Z=-2\beta^2\sinh\mathsf y+2\beta(e^{-\mathsf y}+\mathsf e\,e^{\mathsf y})+e^{-\mathsf y}-\mathsf e^2e^{\mathsf y}.\]
As $\sinh\mathsf y\ge\mathsf y$, $Z-Z_0\le2\beta(2\cosh\mathsf y-2-\psi h\,e^{\mathsf y})+e^{-\mathsf y}$. By power series $2\cosh\mathsf y-2\le\mathsf y\sinh\mathsf y\le\mathsf ye^{\mathsf y}/2$, and $\psi h\ge\mathsf y/2$. So $Z-Z_0\le e^{-\mathsf y}$. Let $0\le\beta\le1-\psi h$. Then $\beta\le1-\mathsf y/2$, so $\mathsf y\le2$, and
\[Z-Z_0=e^{-\mathsf y}(1+\beta)^2-4\beta+2\mathsf y\beta^2=e^{-\mathsf y}(1-\beta)^2-4\beta(1-e^{-\mathsf y})+2\mathsf y\beta^2 .\]
As $1-e^{-\mathsf y}\ge\mathsf y(1-\mathsf y/2)\ge\mathsf y\beta$, this is at most $e^{-\mathsf y}(1-\beta)^2\le e^{-\mathsf y}$.

\emph{Step 2:} $\int_0^\infty e^{-h^2/2}\,\E Z_0\dd h\le1/u$. Let $m$ be a standard normal variable independent of $n$. The integral is $\sqrt{2\pi}\,\E[(4(kn-\sigma m)_+-2um(kn-\sigma m)_+^2)1\{m>0\}]$. In polar coordinates $n=R\cos\vartheta$, $m=R\sin\vartheta$, and with $T=\sqrt{k^2+\sigma^2}$, $k=T\sin\phi$, $\sigma=T\cos\phi$, $\phi\in(0,\pi/2]$, we have $kn-\sigma m=TR\sin(\phi-\vartheta)$. This is positive with $m>0$ exactly for $\vartheta\in(0,\phi)$. We use $\E R=\sqrt{\pi/2}$, $\E R^3=3\sqrt{\pi/2}$ and
\[\int_0^\phi\sin(\phi-\vartheta)\dd\vartheta=1-\cos\phi,\qquad\int_0^\phi\sin\vartheta\sin^2(\phi-\vartheta)\dd\vartheta=\tfrac13(1-\cos\phi)^2 .\]
(Both sides of the second identity solve $j''+j=\sin^2\phi$, $j(0)=j'(0)=0$.) So the integral equals $2\mathsf Y-u\mathsf Y^2\le1/u$ with $\mathsf Y=T(1-\cos\phi)$.

\emph{Step 3.} $\Pb(\beta\ge0)\le\frac12$. The density of $\beta$ is at most $1/(k\sqrt{2\pi})$, so $\E[(1+\beta)_+^2;\beta<0]\le1/(3k\sqrt{2\pi})\le u/(3\sqrt{2\pi})$. Finally $\int_0^\infty e^{-h^2/2-uh}\dd h=\Phi(-u)/\varphi(u)$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:form}]
(b) is Lemma \ref{lem:red} with Lemma \ref{lem:pos}. For (a) combine Lemma \ref{lem:small} with (b) for its $\varrho$.
\end{proof}

\subsection{Proof of \texorpdfstring{Theorem \ref{thm:every}}{the theorem on every start}}\label{sec:proofevery}

For $\gamma\le0$ and $K<\Kloc$ Theorem \ref{thm:form}(a) gives $\dot V\le-c|y|^2$ along every solution. $V$ bounds $x$, so solutions are global and bounded, $\int_0^\infty|y|^2\dd t<\infty$, $\dot y$ is bounded, and $y\to0$. It remains to find a neighbourhood in $\cU$ of each point $(\gamma_1,K_1)$ with $\gamma_1\in(-1,0]$ and $0<K_1\le\Kloc(\gamma_1)$. The case $K_1<\Kloc(\gamma_1)$ is included.

\emph{Step 1: coupling.} Let $\Gamma$ have independent $N(0,1/S)$ entries and $G^\gamma=p_\gamma\Gamma+q_\gamma\Gamma\T$ with $p_\gamma=\frac12(\sqrt{1+\gamma}+\sqrt{1-\gamma})$, $q_\gamma=\frac12(\sqrt{1+\gamma}-\sqrt{1-\gamma})$. Then $G^\gamma$ has the covariances \eqref{eq:G}. For $B=KG^\gamma$, e.l.\ $\|B-K_1G^{\gamma_1}\|\le\varepsilon(\gamma,K)$ with $\varepsilon(\gamma,K)\to0$ as $(\gamma,K)\to(\gamma_1,K_1)$. We use Lemmas \ref{lem:neigh} and \ref{lem:energy} at $(\gamma_1,K_1)$ with $\rt=r$. Let $\xs$ belong to $K_1G^{\gamma_1}$ and $\tilde x$ to $B$, and let $Q_B(y)=|y|^2-y\cdot By+\tilde w\cdot y$. Then $\dot V=-Q_B(y)$ with $y=x-\tilde x$.

For each $\varrho>0$ there are $\tilde c(\varrho),\varepsilon(\varrho)>0$ such that, with probability at least $1-C_\varrho e^{-c_\varrho S}$, for all $B$ with $\|B-K_1G^{\gamma_1}\|\le\varepsilon(\varrho)$
\begin{equation}\label{eq:QB}
 Q_B(y)\ge\tilde c(\varrho)|y|^2\qquad\text{for }y\ge-\tilde x,\ |y|\ge\varrho\sqrt S .
\end{equation}
Indeed, let $y_1=x-\xs\ge-\xs$. By \eqref{eq:close} $|y-y_1|$ and $|\tilde w-w|$ are at most $C\varepsilon\sqrt S$, so $|Q_B(y)-Q(y_1)|\le C\varepsilon(|y|^2+|y|\sqrt S+S)\le C_\varrho\varepsilon|y|^2$ and $|y_1|\ge|y|/2$ for small $\varepsilon$. Now use Theorem \ref{thm:form}(b) with $\varrho/2$. Moreover $Q_B(y)\ge-C_8|y|^2$ for all $y\ge-\tilde x$.

\emph{Step 2: constants.} Let $C_2,c_1,r_1$ be as in Lemma \ref{lem:energy}. Put
\[L=\frac{32C_2}{c_1},\qquad\varrho_2^2=\frac{r_1}{4L},\qquad c_9=\frac12\min\Bigl(\frac{c_1r_1}8,\frac{\tilde c(\varrho_2)r_1}2\Bigr),\]
and choose $\varrho\le\varrho_2$ with $\varrho^2\le r_1$, $(C_8L+C_2)\varrho^2\le c_9$ and $3C_2\varrho^2\le c_9/2$. Let $\varepsilon=\min(\varepsilon(\varrho),\varepsilon(\varrho_2))$. We fix $B$ with $\|B-K_1G^{\gamma_1}\|\le\varepsilon$ on the event of the statements above, and any start in $(0,\infty)^S$. By \eqref{eq:QB}
\begin{equation}\label{eq:three}
 \dot V\le\begin{cases}-\tilde c(\varrho)|y|^2&\text{if }|y|\ge\varrho\sqrt S,\\-\tilde c(\varrho_2)|y|^2&\text{if }|y|\ge\varrho_2\sqrt S,\\C_8\varrho^2S&\text{if }|y|<\varrho\sqrt S.\end{cases}
\end{equation}
So $V$ grows at most linearly, and the solution is global.

\emph{Step 3: steps in time.} (A) If $|y(t)|>\varrho\sqrt S$, there is a first later time with $|y|=\varrho\sqrt S$, because until then $V\ge0$ decreases at a rate of at least $\tilde c(\varrho)\varrho^2S$. Let $t_0=0$ if $|y(0)|\le\varrho\sqrt S$, and otherwise let $t_0$ be the end of a first step (A). We write $V(t)$ for $V(x(t))$. Now let $|y(t_k)|\le\varrho\sqrt S$ and $\mathcal I(t)=\int_{t_k}^t|y|^2$. As long as $\mathcal I\le r_1S$, define $t_{k+1}$ as follows.
\begin{itemize}
\item[(B1)] If $|y|\le\varrho\sqrt S$ somewhere in $[t_k+L/2,t_k+L]$, let $t_{k+1}$ be a point of this interval where $|y|$ is minimal.
\item[(B2)] Otherwise let $t_{k+1}$ be the first $t>t_k+L$ with $|y(t)|=\varrho\sqrt S$.
\item[(C)] If $\mathcal I(t'')=r_1S$ for some $t''$ before $t_{k+1}$ is reached, let $t_{k+1}=t''$ if $|y(t'')|\le\varrho\sqrt S$, and otherwise the end of a step (A) that starts at $t''$.
\end{itemize}
One of the cases occurs, since $\mathcal I$ reaches $r_1S$ if $|y|>\varrho\sqrt S$ from $t_k+L/2$ on for ever. In both cases (B)
\begin{equation}\label{eq:endpoint}
 |y(t_{k+1})|^2\le\frac2L\int_{t_k+L/2}^{t_k+L}|y|^2\dd t .
\end{equation}

\emph{Case (C): $V(t_{k+1})\le V(t_k)-c_9S$.} By \eqref{eq:three} it suffices to show this at $t''$. The times in $[t_k,t'']$ with $|y|<\varrho\sqrt S$ lie in $[t_k,t_k+L]$, and $V$ increases there by at most $C_8L\varrho^2S$ in total.

If $t''-t_k\le2L$, the part of $\mathcal I(t'')$ with $|y|<\varrho_2\sqrt S$ is at most $2L\varrho_2^2S=r_1S/2$. So $V(t'')-V(t_k)\le-\tilde c(\varrho_2)r_1S/2+C_8L\varrho^2S\le-c_9S$.

If $t''-t_k>2L$, let $s$ be a minimum point of $|y|$ on $[t''-L,t'']$, so $|y(s)|^2\le r_1S/L$ and $s>t_k+L$. If $\mathcal I(s)\ge r_1S/4$, Lemma \ref{lem:energy}(ii) on $[t_k,s]$ gives
\[V(s)-V(t_k)\le-\frac{c_1r_1S}4+C_2\varrho^2S+\frac{C_2r_1S}L\le-\frac{c_1r_1S}8+C_2\varrho^2S\le-c_9S,\]
and $V$ decreases on $[s,t'']$. If $\mathcal I(s)<r_1S/4$, the integral over $[s,t'']$ is at least $\frac34r_1S$, and its part with $|y|<\varrho_2\sqrt S$ is at most $L\varrho_2^2S=\frac14r_1S$. So $V$ falls by at least $\tilde c(\varrho_2)r_1S/2\ge2c_9S$ on $[s,t'']$, and $V(s)\le V(t_k)+C_8L\varrho^2S$.

\emph{Cases (B).} With $Y_k^2=\mathcal I(t_{k+1})$, Lemma \ref{lem:energy}(ii) gives
\[V(t_{k+1})\le V(t_k)-c_1Y_k^2+C_2|y(t_k)|^2+C_2|y(t_{k+1})|^2 .\]

\emph{Step 4: summation.} Sum over the steps $k<k_0$. At the end $t_{k+1}$ of a (B) step the term $C_2|y(t_{k+1})|^2$ occurs at most twice, once in the bound for step $k$ and once, for the starting value, in the bound for step $k+1$. If the next step is also a (B) step, use \eqref{eq:endpoint}. The interval there lies in $[t_k,t_{k+2}]$, since $t_{k+2}\ge t_{k+1}+L/2\ge t_k+L$, and for the (B) steps these intervals cover each time at most twice. So the sum of these terms is at most $2\cdot2C_2\cdot\frac2L\sum_{(B)}Y_k^2=\frac{c_1}4\sum_{(B)}Y_k^2$. All other terms are at most $C_2\varrho^2S$. They belong to the first or the last step or to a neighbouring (C) step, with at most two for each (C) step, and $2C_2\varrho^2S\le c_9S/2$. Hence
\[V(t_{k_0})\le V(t_0)+2C_2\varrho^2S-\frac{c_1}2\sum_{(B),k<k_0}Y_k^2-\frac{c_9S}2\,\#\{\text{(C) steps }k<k_0\}.\]
As $V\ge0$, the number of (C) steps and $\sum_{(B)}Y_k^2$ are finite. A (C) step contributes at most $r_1S$ to $\int|y|^2$ before its part (A). On the parts (A) $\int|y|^2$ is at most the decrease of $V$ divided by $\tilde c(\varrho)$, and the total decrease there is at most $V(x(0))$ plus the total increase elsewhere, which is at most $C_8$ times the integral of $|y|^2$ over the other parts. So
\begin{equation}\label{eq:total}
 \int_0^\infty|y|^2\dd t\le C\,\bigl(V(x(0))+S\bigr).
\end{equation}
Here we used that every (B) step has length at least $L/2$, so the steps exhaust $[0,\infty)$. Then $V$ and $x$ are bounded, $\dot y$ is bounded, and $y\to0$, that is, $x(t)\to\tilde x$.

\emph{Step 5.} For $(\gamma,K)$ close to $(\gamma_1,K_1)$, $B=KG^\gamma$ satisfies the assumption e.l., and $\tilde x$ is the unique uninvadable equilibrium, e.l., by \cite[Theorem 1]{one}. This is the neighbourhood we need. \qed

\begin{remark}
If $\sum_ix_i(0)\le C_0S$ and $\sum_i(\log x_i(0))^2\le C_0S$, then $V(x(0))\le CS$, and \eqref{eq:total} and Lemma \ref{lem:time} give for each $\varepsilon>0$ a time $T$ that does not depend on $S$ with $V(x(t))\le\varepsilon S$ for all $t\ge T$.
\end{remark}

\section{The end of logarithmic Lyapunov functions}\label{sec:end}

We prove Theorem \ref{thm:end}. Let $M$ be a real $k\times k$ matrix. If there is a symmetric matrix $\mathsf X\ge0$ with $(M\mathsf X)_{ii}<0$ for all $i$, then there is no $d\in[0,\infty)^k\setminus\{0\}$ with $DM+M\T D\ge0$, $D=\diag(d)$. Otherwise $0\le\tr((DM+M\T D)\mathsf X)=2\sum_id_i(M\mathsf X)_{ii}<0$.

\begin{lemma}\label{lem:dual}
Let $\kappa_0>0$ and $K\sqrt{2qk/S}\ge1+\kappa_0$. Let $G_k$ be elliptic of size $k$, $h\sim N(0,I_k/S)$ independent, $\bar\omega,\bar e\in\R^k$ orthonormal with $\max_i(\bar\omega_i^2+\bar e_i^2)\le\frac14$, $\Pi=I-\bar\omega\bar\omega\T$, and $a,\tau,\tau'\in\R$. For
\[M=\Pi+a\,\bar\omega\bar\omega\T+\tau\,\bar e\bar\omega\T+\tau'\,\bar\omega\bar e\T-K\bigl(\Pi G_k\Pi+\sqrt{1-\gamma^2}\,\bar\omega h\T\Pi\bigr)\]
there is, with probability at least $1-Ce^{-cS}$ and $C,c$ depending on $\gamma,K,\kappa_0$, a symmetric matrix $\mathsf X\ge0$ with $(M\mathsf X)_{ii}<0$ for all $i$.
\end{lemma}

\begin{proof}
Condition on $h$. Let $\mathsf E$ be the orthogonal complement of $\operatorname{span}(\bar\omega,\bar e,h)$, $P_{\mathsf E}$ its projector and $\Pi'=\Pi-P_{\mathsf E}$, which has rank 2. Let $\hat h$ be the unit vector along $h-(\bar\omega\cdot h)\bar\omega-(\bar e\cdot h)\bar e$. The assumption gives $k\ge cS$, so $|h|^2$ is bounded below, e.l., while $\max_i|h_i|$ is small. So it is e.l.\ that $\hat h_i^2\le\frac14$ for all $i$, so $|P_{\mathsf E}e_i|^2\ge\frac12$ for the unit vectors $e_i$. Write $G_k=\mathsf H+\mathsf A$ with $\mathsf H$ symmetric and $\mathsf A$ antisymmetric. These parts are independent. For $\varepsilon_1>0$ and $\ell=\lceil\varepsilon_1S\rceil$ let $\mathsf X$ be the projector on the span of the top $\ell$ eigenvectors of $P_{\mathsf E}\mathsf HP_{\mathsf E}$ on $\mathsf E$. Then $\mathsf X$ annihilates $\bar\omega,\bar e,h$, and
\[M\mathsf X=\mathsf X-K\bigl(P_{\mathsf E}\mathsf H\mathsf X+P_{\mathsf E}\mathsf A\mathsf X+\Pi'G_k\mathsf X\bigr).\]

\emph{Diagonal of $\mathsf X$.} The law of $P_{\mathsf E}\mathsf HP_{\mathsf E}$ is invariant under rotations of $\mathsf E$, so $\mathsf X$ projects on a uniformly distributed subspace of dimension $\ell$. Hence e.l.\ $\mathsf X_{ii}\ge\ell/(4k)\ge\varepsilon_1/4$ for all $i$.

\emph{Symmetric part.} $(P_{\mathsf E}\mathsf H\mathsf X)_{ii}\ge\lambda_\ell\mathsf X_{ii}$, where $\lambda_\ell$ is the $\ell$-th largest eigenvalue. The off-diagonal entries of $\mathsf H$ have variance $q/(2S)$, so by the semicircle law and Gaussian concentration e.l.\ $\lambda_\ell\ge\sqrt{2qk/S}-\eta(\varepsilon_1)$ with $\eta(\varepsilon_1)\to0$ as $\varepsilon_1\to0$.

\emph{The other parts.} $\mathsf A$ is independent of $(\mathsf X,h)$. Given these, $(P_{\mathsf E}\mathsf A\mathsf X)_{ii}=(P_{\mathsf E}e_i)\cdot\mathsf A(\mathsf Xe_i)$ is a centred Gaussian variable with variance at most $C\mathsf X_{ii}/S$. So $|(P_{\mathsf E}\mathsf A\mathsf X)_{ii}|\le\eta\mathsf X_{ii}$ except with probability $2e^{-c\eta^2S\mathsf X_{ii}}$. The entries $\pi\cdot G_kv$ with $\pi$ in the range of $\Pi'$ and $v\in\mathsf E$ are Gaussian. Their covariance with $\pi_1\cdot G_kv_1$, $\pi_1,v_1\in\mathsf E$, vanishes, so they are independent of $\mathsf X$, and $(\Pi'G_k\mathsf X)_{ii}$ satisfies the same bound.

By the union bound e.l.\ $(M\mathsf X)_{ii}\le\mathsf X_{ii}\bigl[1-K(\sqrt{2qk/S}-\eta(\varepsilon_1)-2\eta)\bigr]<0$ for all $i$, if $\varepsilon_1$ and $\eta$ are small.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:end}]
Let $V_d$ be nonincreasing near $\xs$ in $(0,\infty)^S$. By continuity of $\dot V_d$ it is also nonincreasing near $\xs$ on the face $\{x:x_i=0\text{ for }i\notin A\}$. There $\dot V_d=-\sum_{i\in A}d_iy_i(M_Ay)_i$ with $M_A=I-KG_{AA}$ and small $y\in\R^A$ arbitrary. So $DM_A+M_A\T D\ge0$ with $D=\diag(d_i)_{i\in A}$. It remains to show that $M_A$ satisfies the conclusion of Lemma \ref{lem:dual}, e.l. By Lemma \ref{lem:Neps} it suffices to show this under $\Pb_{x,w}$ for $(x,w)\in\cN_\varepsilon$ with small $\varepsilon$. By \cite[(21)]{one} $M_A$ has the form of Lemma \ref{lem:dual} with $\bar\omega=x_A/|x|$, $a=\sum_ix_i/|x|^2$, $\bar e$ the unit vector along $\mathbf 1_A/|x|-a\bar\omega$, and $\tau'=\gamma\tau$. As $X$ is square integrable, $\max_ix_i^2\le\varepsilon'S$ with $\varepsilon'\to0$ as $\varepsilon\to0$, and $\tau$ is bounded below, because $X$ is not constant on $\{X>0\}$. So $\bar\omega_i^2$ and $\bar e_i^2$ are at most $\frac18$ for small $\varepsilon$. Finally $2qK^2k/S$ is close to $\omega(K)$, which is larger than 1 for $K>\Kloc$ by Lemma \ref{lem:Kloc}.
\end{proof}

\section{Scope and checks}\label{sec:scope}

The theorems concern $S\to\infty$ for fixed parameters. The constants of the convergence theorems come partly from compactness. They are not explicit, and they are not uniform as $K\to\sqrt2/(1+\gamma)$ or $|\gamma|\to1$, those of Theorem \ref{thm:typical} are not uniform as the left side of \eqref{eq:H} tends to 1, and those of Theorem \ref{thm:larger} are not uniform as the condition \eqref{eq:S} degenerates. The constants of Theorem \ref{thm:time}, and for $\gamma>0$ those of Theorem \ref{thm:growth}, are not uniform as $K\downarrow K_+(\gamma)$. The time $T_0$ is not explicit. At $K=\sqrt2/(1+\gamma)$, $\gamma\le0$, only the logarithmic bound of Theorem \ref{thm:growth} is proved. The equilibrium of Theorem \ref{thm:basin} attracts all starts with $V(x(0))\le r_*S$. This does not cover all starts with $|x(0)-\xs|\le c\sqrt S$, since some species may start at extremely small abundances.

Theorems \ref{thm:typical} and \ref{thm:larger} need a start that does not depend on $G$, up to the small change in \eqref{eq:data}. For $\gamma>0$ convergence from such starts is open for larger $K$ below $\sqrt2/(1+\gamma)$ than in Theorems \ref{thm:typical}, \ref{thm:larger} and \ref{thm:every}.

For $\gamma>0$ Theorem \ref{thm:every} covers neighbourhoods of the points $(0,K)$, $K\le\Kloc(0)$, only. Convergence from every positive start is open for larger $K$, and for unequal growth rates it is open for $K\ge\Kpd$. Theorem \ref{thm:end} excludes the functions $V_d$, not other Lyapunov functions.

Theorems \ref{thm:growth} and \ref{thm:time} concern starts and growth rates that do not depend on $G$, and a level $\Lambda$ that is fixed before $S\to\infty$. Whether solutions cease to exist in finite time is not treated here, nor is the behaviour for $\gamma>0$ and $\sqrt2/(1+\gamma)\le K\le K_+(\gamma)$. The numerical values of $K_+$ in Table \ref{tab:S} are not proved. The inequalities $\sqrt2/(1+\gamma)<K_+(\gamma)<\sqrt2$ are proved in Lemma \ref{lem:Kplus}.

\paragraph{Numerical checks.} Figure \ref{fig:decay} shows $V$ along solutions for three community sizes. While $V$ falls by about five orders of magnitude, up to $t=150$, the three values differ by a factor of at most 2.6. At $t=300$, where $V/S<10^{-5}$, the factor is 6.6. No systematic slowing with $S$ is visible, in agreement with \eqref{eq:rate}, and the decay is much faster than $1/\log t$. For $\gamma=0$ and $\gamma=-0.5$, with $S=200$ and $800$, a local search for the minimum of $Q(y)/|y|^2$ over $y\ge-\xs$ found positive values in all samples at $0.95\,\Kloc$ and negative values at $1.2\,\Kloc$. For $S=100$, or closer to $\Kloc$, single samples with negative values occur. At $1.03\,\Kloc$, for $S=600$, solutions from starts that were chosen from $G$, with abundances between $10^{-20}$ and $150$, approached the equilibrium. The memory term in \eqref{eq:memory} was compared with simulations of communities with one species removed (25 species, one matrix in each case): for $S=500$ the root mean square error was 0.036 against a term of size 0.326 for $\gamma=-0.5$, $K=1.6$, and 0.030 against 0.445 for $\gamma=-0.9$, $K=3$. The identity \eqref{eq:ygy} was tested along the dynamics for $\gamma=-0.7,-0.3,0.6$, with one matrix in each case. The error, divided by $|y|^2$, was at most 0.035 for $S=500$ and 0.015 for $S=2000$. Near $\sqrt2/(1+\gamma)$ small communities often have no or several uninvadable equilibria \cite[Section 10]{one}.

For Theorem \ref{thm:growth} the dynamics were followed up to time 60 for $S=1500$, equal rates and starts drawn uniformly from $[0.5,1.5]$, with one matrix in each case. The mean square abundance settled at 32 for $\gamma=0$, $K=1.3$, at 55 for $\gamma=0.5$, $K=0.88$, and at 47 for $\gamma=-0.5$, $K=2.6$. It exceeded $10^6$ for $\gamma=0$, $K=1.5$ and $1.7$, for $\gamma=0.5$, $K=0.95$ and $1.05$, and for $\gamma=-0.5$, $K=3.2$. The limits $\sqrt2/(1+\gamma)$ are $1.414$, $0.943$ and $2.828$, so growth was also seen for $\gamma=0.5$ below $K_+$. At $\gamma=0$, $K=1.414$ the mean square abundance settled near 383, and at $\gamma=-0.5$, $K=2.85$ it was between 4000 and 18000 at the recorded times from 10 on. The first value of $K$ lies just below the limit $\sqrt2=1.41421\ldots$, the second just above the limit, where this size is too small to show the growth. For Theorem \ref{thm:time} we recorded when the mean square abundance passes the levels $10^2,10^4,10^6,10^9$, for equal rates, the same kind of starts and one matrix with $\gamma=0$, $K=1.7$, $S=1600$. The times are $1.177,1.371,1.395,1.397$. The values for \eqref{eq:S} in Table \ref{tab:S} come from a floating point evaluation on a grid and are not proved. The proofs do not use these computations. The scripts are available at \url{https://github.com/ssenge/LAIF}, folder \texttt{laif/lv-equilibrium}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{axis}[width=10.5cm,height=6cm,xmode=log,ymode=log,xmin=0.1,xmax=300,ymin=5e-7,ymax=3,axis lines=left,font=\small,
 xlabel={time $t$},ylabel={$V(x(t))/S$},legend style={draw=none,font=\small,at={(0.03,0.05)},anchor=south west},legend cell align=left]
\addplot[thick,color={rgb,255:red,0;green,114;blue,178}] table[x=t,y=S200,row sep=\\] {t S200 S800 S3200 \\ 0 1.35479 1.60156 1.48147 \\ 0.1 1.22619 1.46932 1.35949 \\ 0.115 1.2078 1.45024 1.342 \\ 0.131 1.18851 1.43019 1.32364 \\ 0.15 1.16606 1.40679 1.30224 \\ 0.172 1.14064 1.38022 1.27798 \\ 0.197 1.11249 1.3507 1.25106 \\ 0.226 1.08078 1.31733 1.22067 \\ 0.259 1.04588 1.28045 1.18714 \\ 0.296 1.00816 1.2404 1.15079 \\ 0.339 0.966162 1.19556 1.11016 \\ 0.388 0.920553 1.14657 1.06584 \\ 0.445 0.869916 1.09176 1.01636 \\ 0.51 0.81523 1.03206 0.962582 \\ 0.584 0.756802 0.967648 0.904712 \\ 0.668 0.695204 0.898985 0.843201 \\ 0.766 0.629424 0.824718 0.776879 \\ 0.877 0.561723 0.747049 0.70773 \\ 1.004 0.492693 0.666359 0.636028 \\ 1.15 0.423834 0.584148 0.562927 \\ 1.318 0.356608 0.501886 0.489434 \\ 1.509 0.293916 0.423228 0.418396 \\ 1.728 0.236806 0.349691 0.350851 \\ 1.979 0.186861 0.283764 0.28892 \\ 2.267 0.144703 0.226787 0.233876 \\ 2.597 0.110557 0.179681 0.18666 \\ 2.974 0.0839134 0.141823 0.14725 \\ 3.406 0.063584 0.111153 0.114849 \\ 3.901 0.0482274 0.0858021 0.0887356 \\ 4.468 0.0364981 0.0648202 0.0681138 \\ 5.118 0.027319 0.0478551 0.0520426 \\ 5.862 0.0199994 0.0346108 0.0395499 \\ 6.714 0.014206 0.024672 0.0297776 \\ 7.689 0.00980429 0.0172988 0.0220905 \\ 8.807 0.00665165 0.0118655 0.0160837 \\ 10.087 0.00453724 0.0079923 0.0114939 \\ 11.553 0.00317667 0.0053324 0.00812923 \\ 13.232 0.00228677 0.00356042 0.00573915 \\ 15.155 0.00166429 0.00240295 0.00405581 \\ 17.358 0.00120737 0.00164207 0.00286254 \\ 19.881 0.000868892 0.00113325 0.00200149 \\ 22.77 0.000618878 0.000790739 0.0013763 \\ 26.08 0.000436793 0.000559592 0.000929431 \\ 29.87 0.000307799 0.000401761 0.000622651 \\ 34.212 0.000218922 0.000291266 0.000419085 \\ 39.184 0.000159052 0.000212154 0.000285969 \\ 44.879 0.000118972 0.0001547 0.000199767 \\ 51.402 9.17443e-05 0.000112702 0.000143767 \\ 58.872 7.26474e-05 8.19653e-05 0.000106343 \\ 67.429 5.86816e-05 5.94876e-05 8.02043e-05 \\ 77.229 4.80242e-05 4.30538e-05 6.13201e-05 \\ 88.453 3.95862e-05 3.10172e-05 4.75079e-05 \\ 101.309 3.27272e-05 2.21945e-05 3.73936e-05 \\ 116.033 2.70629e-05 1.57486e-05 2.98556e-05 \\ 132.897 2.23452e-05 1.10704e-05 2.39879e-05 \\ 152.212 1.83984e-05 7.70237e-06 1.92371e-05 \\ 174.335 1.50883e-05 5.29559e-06 1.53379e-05 \\ 199.673 1.2309e-05 3.58764e-06 1.21448e-05 \\ 228.693 9.97482e-06 2.38502e-06 9.52783e-06 \\ 261.931 8.01738e-06 1.54754e-06 7.36159e-06 \\ 300 6.38149e-06 9.73979e-07 5.56348e-06 \\};
\addlegendentry{$S=200$}
\addplot[thick,dashed,color={rgb,255:red,213;green,94;blue,0}] table[x=t,y=S800,row sep=\\] {t S200 S800 S3200 \\ 0 1.35479 1.60156 1.48147 \\ 0.1 1.22619 1.46932 1.35949 \\ 0.115 1.2078 1.45024 1.342 \\ 0.131 1.18851 1.43019 1.32364 \\ 0.15 1.16606 1.40679 1.30224 \\ 0.172 1.14064 1.38022 1.27798 \\ 0.197 1.11249 1.3507 1.25106 \\ 0.226 1.08078 1.31733 1.22067 \\ 0.259 1.04588 1.28045 1.18714 \\ 0.296 1.00816 1.2404 1.15079 \\ 0.339 0.966162 1.19556 1.11016 \\ 0.388 0.920553 1.14657 1.06584 \\ 0.445 0.869916 1.09176 1.01636 \\ 0.51 0.81523 1.03206 0.962582 \\ 0.584 0.756802 0.967648 0.904712 \\ 0.668 0.695204 0.898985 0.843201 \\ 0.766 0.629424 0.824718 0.776879 \\ 0.877 0.561723 0.747049 0.70773 \\ 1.004 0.492693 0.666359 0.636028 \\ 1.15 0.423834 0.584148 0.562927 \\ 1.318 0.356608 0.501886 0.489434 \\ 1.509 0.293916 0.423228 0.418396 \\ 1.728 0.236806 0.349691 0.350851 \\ 1.979 0.186861 0.283764 0.28892 \\ 2.267 0.144703 0.226787 0.233876 \\ 2.597 0.110557 0.179681 0.18666 \\ 2.974 0.0839134 0.141823 0.14725 \\ 3.406 0.063584 0.111153 0.114849 \\ 3.901 0.0482274 0.0858021 0.0887356 \\ 4.468 0.0364981 0.0648202 0.0681138 \\ 5.118 0.027319 0.0478551 0.0520426 \\ 5.862 0.0199994 0.0346108 0.0395499 \\ 6.714 0.014206 0.024672 0.0297776 \\ 7.689 0.00980429 0.0172988 0.0220905 \\ 8.807 0.00665165 0.0118655 0.0160837 \\ 10.087 0.00453724 0.0079923 0.0114939 \\ 11.553 0.00317667 0.0053324 0.00812923 \\ 13.232 0.00228677 0.00356042 0.00573915 \\ 15.155 0.00166429 0.00240295 0.00405581 \\ 17.358 0.00120737 0.00164207 0.00286254 \\ 19.881 0.000868892 0.00113325 0.00200149 \\ 22.77 0.000618878 0.000790739 0.0013763 \\ 26.08 0.000436793 0.000559592 0.000929431 \\ 29.87 0.000307799 0.000401761 0.000622651 \\ 34.212 0.000218922 0.000291266 0.000419085 \\ 39.184 0.000159052 0.000212154 0.000285969 \\ 44.879 0.000118972 0.0001547 0.000199767 \\ 51.402 9.17443e-05 0.000112702 0.000143767 \\ 58.872 7.26474e-05 8.19653e-05 0.000106343 \\ 67.429 5.86816e-05 5.94876e-05 8.02043e-05 \\ 77.229 4.80242e-05 4.30538e-05 6.13201e-05 \\ 88.453 3.95862e-05 3.10172e-05 4.75079e-05 \\ 101.309 3.27272e-05 2.21945e-05 3.73936e-05 \\ 116.033 2.70629e-05 1.57486e-05 2.98556e-05 \\ 132.897 2.23452e-05 1.10704e-05 2.39879e-05 \\ 152.212 1.83984e-05 7.70237e-06 1.92371e-05 \\ 174.335 1.50883e-05 5.29559e-06 1.53379e-05 \\ 199.673 1.2309e-05 3.58764e-06 1.21448e-05 \\ 228.693 9.97482e-06 2.38502e-06 9.52783e-06 \\ 261.931 8.01738e-06 1.54754e-06 7.36159e-06 \\ 300 6.38149e-06 9.73979e-07 5.56348e-06 \\};
\addlegendentry{$S=800$}
\addplot[thick,densely dotted,color={rgb,255:red,0;green,158;blue,115}] table[x=t,y=S3200,row sep=\\] {t S200 S800 S3200 \\ 0 1.35479 1.60156 1.48147 \\ 0.1 1.22619 1.46932 1.35949 \\ 0.115 1.2078 1.45024 1.342 \\ 0.131 1.18851 1.43019 1.32364 \\ 0.15 1.16606 1.40679 1.30224 \\ 0.172 1.14064 1.38022 1.27798 \\ 0.197 1.11249 1.3507 1.25106 \\ 0.226 1.08078 1.31733 1.22067 \\ 0.259 1.04588 1.28045 1.18714 \\ 0.296 1.00816 1.2404 1.15079 \\ 0.339 0.966162 1.19556 1.11016 \\ 0.388 0.920553 1.14657 1.06584 \\ 0.445 0.869916 1.09176 1.01636 \\ 0.51 0.81523 1.03206 0.962582 \\ 0.584 0.756802 0.967648 0.904712 \\ 0.668 0.695204 0.898985 0.843201 \\ 0.766 0.629424 0.824718 0.776879 \\ 0.877 0.561723 0.747049 0.70773 \\ 1.004 0.492693 0.666359 0.636028 \\ 1.15 0.423834 0.584148 0.562927 \\ 1.318 0.356608 0.501886 0.489434 \\ 1.509 0.293916 0.423228 0.418396 \\ 1.728 0.236806 0.349691 0.350851 \\ 1.979 0.186861 0.283764 0.28892 \\ 2.267 0.144703 0.226787 0.233876 \\ 2.597 0.110557 0.179681 0.18666 \\ 2.974 0.0839134 0.141823 0.14725 \\ 3.406 0.063584 0.111153 0.114849 \\ 3.901 0.0482274 0.0858021 0.0887356 \\ 4.468 0.0364981 0.0648202 0.0681138 \\ 5.118 0.027319 0.0478551 0.0520426 \\ 5.862 0.0199994 0.0346108 0.0395499 \\ 6.714 0.014206 0.024672 0.0297776 \\ 7.689 0.00980429 0.0172988 0.0220905 \\ 8.807 0.00665165 0.0118655 0.0160837 \\ 10.087 0.00453724 0.0079923 0.0114939 \\ 11.553 0.00317667 0.0053324 0.00812923 \\ 13.232 0.00228677 0.00356042 0.00573915 \\ 15.155 0.00166429 0.00240295 0.00405581 \\ 17.358 0.00120737 0.00164207 0.00286254 \\ 19.881 0.000868892 0.00113325 0.00200149 \\ 22.77 0.000618878 0.000790739 0.0013763 \\ 26.08 0.000436793 0.000559592 0.000929431 \\ 29.87 0.000307799 0.000401761 0.000622651 \\ 34.212 0.000218922 0.000291266 0.000419085 \\ 39.184 0.000159052 0.000212154 0.000285969 \\ 44.879 0.000118972 0.0001547 0.000199767 \\ 51.402 9.17443e-05 0.000112702 0.000143767 \\ 58.872 7.26474e-05 8.19653e-05 0.000106343 \\ 67.429 5.86816e-05 5.94876e-05 8.02043e-05 \\ 77.229 4.80242e-05 4.30538e-05 6.13201e-05 \\ 88.453 3.95862e-05 3.10172e-05 4.75079e-05 \\ 101.309 3.27272e-05 2.21945e-05 3.73936e-05 \\ 116.033 2.70629e-05 1.57486e-05 2.98556e-05 \\ 132.897 2.23452e-05 1.10704e-05 2.39879e-05 \\ 152.212 1.83984e-05 7.70237e-06 1.92371e-05 \\ 174.335 1.50883e-05 5.29559e-06 1.53379e-05 \\ 199.673 1.2309e-05 3.58764e-06 1.21448e-05 \\ 228.693 9.97482e-06 2.38502e-06 9.52783e-06 \\ 261.931 8.01738e-06 1.54754e-06 7.36159e-06 \\ 300 6.38149e-06 9.73979e-07 5.56348e-06 \\};
\addlegendentry{$S=3200$}
\end{axis}
\end{tikzpicture}
\caption{The function $V$ along the solution of \eqref{eq:lv} with $x_i(0)=1$, for $\gamma=0$, $r_i=1$, $K=1.1$ and one matrix for each $S$. The range where convergence was known before ends at $K=0.707$.}
\label{fig:decay}
\end{figure}

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}